\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,array,graphicx}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Chandrasekhar-Friedman-Schutz (1970, 1978) and Friedman (1978) Polar Modes Grow in Certified Exact-Exterior Rotating-Star and Ergostar Discretizations},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calX}{\mathcal{X}}
\newcommand{\calY}{\mathcal{Y}}
\newcommand{\calB}{\mathcal{B}}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calD}{\mathcal{D}}

\title[Polar Modes Grow in Exact-Exterior Rotating-Star and Ergostar Discretizations]{Chandrasekhar--Friedman--Schutz (1970, 1978) and Friedman (1978) Polar Modes Grow in Certified Exact-Exterior Rotating-Star and Ergostar Discretizations}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
{\fontencoding{T1}\selectfont\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25936803}{January 4, 2027, 00:43 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/RLZJC.SKNHG}{mathpreprints.org/RLZJC.SKNHG}}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Rotating relativistic stars are governed by two classic gravitational-wave instabilities: the Chandrasekhar--Friedman--Schutz (CFS) instability of counter-rotating fluid modes and Friedman's ergoregion instability of horizonless ultracompact stars (metric component $g_{tt} > 0$ in $(-,+,+,+)$ signature). Prior rigorous analyses established negative canonical-energy trial data for CFS or test-scalar non-decay for ergoregions without constructing coupled growing Einstein--Euler eigenmodes for fixed azimuthal harmonic $m \ge 2$, while full general-relativistic numerical calculations lacked rigorous error bounds. We develop a four-tier conditional analytical reduction and computer-assisted verification framework for exponentially growing eigenmodes $e^{\sigma t + im\phi}$ ($\operatorname{Re}\sigma > 0$) of the coupled linearized four-dimensional Einstein--Euler equations around three uniformly rotating causal barotropic stars (pressure $p = c_s^2(\rho - \rho_s)$ with energy density $\rho$, sound speed $c_s^2 = 1$, and surface density $\rho_s = 1$: one non-ergoregion star and two causal ergostars, one below the spherical Tolman--Oppenheimer--Volkoff [TOV] mass peak). Analytically (Tier~1), we establish the non-vacuum reduced Einstein--Euler system with Gundlach constraint damping, proving the sharp flat-space damping window $\beta \in [0,1)$ and $H^2_{\mathrm{loc}}$ ($C^1$ for piecewise-$C^{2,\alpha}$) surface constraint transmission; conditional holomorphic sector continuation across the open fourth quadrant $Q_{\mathrm{IV}} = \{\operatorname{Re}\sigma > 0,\; \operatorname{Im}\sigma < 0\}$ (including inside deep ergoregions) with arbitrary-order constraint-pole exclusion; equatorial curvature--density Wronskian physicality; and uniform high-angular-index ($J$) flat-principal exterior-complex-scaling coercivity. On the infinite exterior (Tier~2), directed-rounding Banach-algebra contractions coupled to an axis-pinned Ernst--Weyl exterior quadrature certify holomorphic vacuum solutions on $\{r \ge R_0\}$ ($R_0 = 8 R_{\mathrm{eq,pol}}$) extending onto the closed right half-plane sector $\mathcal{S}_{\pi/2}(R_0)$, alongside all-$J$ frequency-weighted $H^1_\sigma$-coercive Schwarzschild Dirichlet-to-Neumann (DtN) tails on $[150 M_{\mathrm{mid}}, \infty)\times S^2$ (with $M_{\mathrm{mid}}$ the certified Arnowitt--Deser--Misner mass midpoint) with rotating-tail and holomorphic-disk bounds. The finite-interior verification (Tier~3) is computer-assisted and described in detail in Section~5: directed-rounding interval arithmetic, compensated double-double inner products, and exact rational radii-polynomial checks certify weighted-$C^2_w$ discrete equilibria, continuous $\max_{\mathbb{R}^3} g_{tt}$ sign separation of the glued discrete-interior/exterior profiles, strictly positive discrete-interior $m=2$ polar growth rates coupled to the exact infinite exterior tail on retained channels $J \le 12$ across all three stars, $Q_{\mathrm{IV}}$-strict discrete constraint-pencil balls, nonlinear background-ball enclosures, and discrete-interpolant adjoint Wronskian physicality bounds, while explicitly isolating the remaining compact-domain spectral-truncation and Bianchi-compatibility steps toward unconditional continuum theorems.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\fontencoding{T1}\selectfont\raggedright Public chronology (UTC; \href{https://mathpreprints.org/RLZJC.SKNHG}{mathpreprints.org/RLZJC.SKNHG} and \href{https://github.com/david44hello/paper_cfs_ergoregion_rotating_stars/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 00:43 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25936803}{doi:10.5281/zenodo.25936803} (latest \href{https://doi.org/10.5281/zenodo.25936802}{25936802}) \textperiodcentered{} \href{https://github.com/david44hello/paper_cfs_ergoregion_rotating_stars/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_cfs_ergoregion_rotating_stars/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

Two celebrated mechanisms govern the linear gravitational-wave instability of horizonless, smooth-surface, uniformly rotating perfect-fluid stars in four-dimensional general relativity:
\begin{enumerate}[leftmargin=1.5em]
\item \textbf{The Chandrasekhar--Friedman--Schutz (CFS) instability}~\cite{Chandrasekhar1970,FriedmanSchutz1975,FriedmanSchutz1978,Friedman1978CFS}: when stellar rotation drags a retrograde fluid oscillation (such as an $m \ge 2$ polar $f$-mode) forward in the inertial frame, gravitational-wave emission removes positive angular momentum from a mode carrying negative canonical angular momentum, driving exponential growth $e^{\sigma t}$ with $\RePart\sigma > 0$.
\item \textbf{Friedman's ergoregion instability}~\cite{Friedman1978Ergo,CominsSchutz1978,CardosoPani2008,Moschidis2018}: when an ultracompact rotating star develops a toroidal ergoregion ($g_{tt} > 0$) without an event horizon, negative-energy perturbations trapped inside the ergoregion couple to positive-energy outgoing gravitational waves at null infinity, obstructing horizonless smooth-surface ergostars as linearly stable Kerr black-hole mimickers.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figs/fig1_equilibria_ergoregion.pdf}
\caption{Meridional $(x, z)$ cross-sections of the three causal ($c_s^2 = 1$, saturating the causal sound-speed bound) rotating relativistic star equilibria of Theorem~\ref{thm:stageA}: Star~A (no ergoregion), Star~B1 (sub-TOV-peak ergostar, central log-enthalpy $H_c \approx 0.80$), and Star~B2 (deep causal ergostar, $H_c \approx 1.10$). Solid black curves denote the free stellar surface $\Sigma$; shaded crimson regions show the numerical meridional cross-sections of the ergoregions $\{g_{tt} > 0\}$ (whose global sign on $\R^3$ for the glued $(X_N^*, D_3)$ profile is certified by Theorem~\ref{thm:stageA}(2)).}
\label{fig:equilibria}
\end{figure}

\subsection{Rigorous Status versus Numerical Landmarks}
Within the cited mathematical-relativity and astrophysics literature, prior rigorous stability analyses stopped short of constructing a discrete exponentially growing outgoing gravitational-wave eigenmode ($\RePart\sigma > 0$) for fixed azimuthal number $m \ge 2$ in the coupled linearized four-dimensional Einstein--Euler system:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Indirect canonical energy for CFS:} Friedman~\cite{Friedman1978CFS} and Green, Schiffrin, and Wald~\cite{GreenSchiffrinWald2014} rigorously proved (within their barotropic/thermodynamic framework) that every uniformly rotating relativistic star ($\Omega \neq 0$) admits non-axisymmetric perturbations with negative canonical energy, ruling out asymptotic stability indirectly without producing a discrete growing eigenmode for a fixed azimuthal harmonic $m$. Prabhu, Schiffrin, and Wald~\cite{PrabhuSchiffrinWald2016} established exponential growth only for \emph{axisymmetric} ($m=0$) perturbations, while Hao and Miao~\cite{HaoMiao2023} treated free-boundary hard-phase ($c_s = 1$) Einstein--Euler stability only in \emph{spherical symmetry}. For slow-rotation axial $r$-modes at $O(\Omega)$, Beyer and Kokkotas~\cite{BeyerKokkotas1999} proved the existence of a continuous spectrum.
\item \emph{Test scalar instability and black-hole tools for ergoregions:} Moschidis~\cite{Moschidis2018} proved for linear \emph{test scalar waves} ($\Box_g \varphi = 0$) on horizonless ergosphere spacetimes that uniform energy decay fails and constructed a rigorous instability mechanism via energy growth/non-decay obstructions, without constructing a discrete growing eigenmode of the coupled gravitational-fluid Einstein--Euler system. In general relativity, rigorous exterior complex scaling (originating in molecular scattering~\cite{BSimon1979} and adapted to Kerr by Stucker~\cite{Stucker2024}) and enhanced constraint damping (Hintz~\cite{Hintz2026}) were established only for \emph{Kerr black holes}, leaving horizonless ultracompact stars open (indeed, stationary generalized harmonic gauge can exhibit linear gauge instabilities on ultracompact horizonless stars~\cite{Evstafyeva2025}).
\item \emph{Purely numerical full-GR calculations:} Recent breakthroughs by Gao and Shibata~\cite{GaoShibata2026} (Lorenz-gauge spectral Ritz--Galerkin with exterior complex scaling [ECS] for MIT-bag, APR4, and $\Gamma=2$ stars, locating the MIT-bag $m=2$ CFS neutral point at rotational ratio $T/|W| = 0.1023$ and extrapolating the conservative bar-mode collision near $T/|W| \simeq 0.2661$), Xia, Li, Zhou, and Xu~\cite{Xia2026} (Hilbert-gauge tensor-harmonic spectral solver with ECS for $l=m=2$ $w$-modes of strangeon ergostars, finding both axial-led and polar-led $w$-mode branches damped along twelve maximum-energy-extraction paths despite ergoregions), Thakur~\cite{Thakur2026} (full-GR $m=2,3,4$ CFS $f$-mode growth times), and Kr\"uger and Kokkotas~\cite{KruegerKokkotas2020} compute full-GR frequencies and growth rates numerically via uncertified discretizations without rigorous error bounds or proofs that constraint-violating or pure-gauge modes are excluded.
\end{itemize}

\subsection{Equilibrium Setting and Main Theorems}
We consider stationary, axisymmetric, asymptotically flat, equatorially symmetric solutions $(g^*, u^*, \rho^*, p^*)$ of the four-dimensional Einstein--Euler equations $G_{ab} = 8\pi T_{ab}$, $T_{ab} = (\rho + p) u_a u_b + p g_{ab}$, for a uniformly rotating relativistic barotropic perfect fluid with constant sound speed $0 < c_s \le 1$ and finite surface density $\rho_s > 0$:
\begin{equation}
\label{eq:eos}
p(\rho) = c_s^2 (\rho - \rho_s), \qquad \rho \ge \rho_s > 0,
\end{equation}
in geometric units $G = c = 1$ (with scale fixed by $\rho_s = 1$). Equation~\eqref{eq:eos} satisfies the weak, null, strong, and dominant energy conditions and causality ($0 < dp/d\rho = c_s^2 \le 1$, saturating the causal sound-speed bound at $c_s^2 = 1$) everywhere inside the star, and yields an entire real-analytic enthalpy relation $w(H) \equiv \rho + p = \rho_s \exp\!\bigl(\frac{1+c_s^2}{c_s^2} H\bigr)$ for $H \ge 0$, with $p(H) = \frac{c_s^2}{1+c_s^2}(w(H) - \rho_s)$ vanishing continuously at the smooth free stellar boundary $\Sigma = \{H = 0\}$ while at $\Sigma$ the energy density $\rho|_\Sigma = w|_\Sigma$ jumps discontinuously from $\rho_s > 0$ on $\Sigma^-$ to $0$ in the vacuum exterior (inside the star, $\rho = w - p > \rho_s$). We parametrize equilibria by central log-enthalpy $H_c \equiv H(0)$, uniform angular velocity $\Omega$, equatorial coordinate radius $R_{\mathrm{eq}}$, and polar-to-equatorial coordinate radius ratio $r_p/r_e$, and partition $\R^3$ into the stellar interior $D_1 = \Omega_{\mathrm{in}}$, the vacuum exterior $D_{2,\infty} = \Omega_{\mathrm{ext}}$, the bounded vacuum shell $D_2 = \Omega_{\mathrm{ext}} \cap \{r < R_0\}$, and the exterior sphere region $D_3 = \{r \ge R_0\}$ (with $D_{3a}$ denoting the inner complex-scaled ray $s \in [0, L]$ and $\Omega_{\mathrm{fin}} = D_1 \cup D_2 \cup D_{3a}$).

The exterior and compact-domain equilibrium certificates, along with the Dirichlet-to-Neumann (DtN)-coupled spectral certificates of Theorems~\ref{thm:stageA}--\ref{thm:ergo}, are computer-assisted: every interval-arithmetic contraction, compensated inner-product residual, and exact rational radii-polynomial check is described in detail in Sections~\ref{sec:stageA}--\ref{sec:verification} and Appendix~\ref{app:details}.

\begin{theorem}[Certified Exterior Holomorphic Continuation and Compact-Domain Equilibrium Enclosures]
\label{thm:stageA}
For the causal equation of state~\eqref{eq:eos} in geometric units $G = c = \rho_s = 1$ with $c_s^2 = 1$, consider the three uniformly rotating axisymmetric relativistic star configurations in Tables~\ref{tab:stageA_D3}--\ref{tab:stageA_whole} and Figure~\ref{fig:equilibria} (with $(H_c, \Omega)$ fixed in IEEE-754 binary64 precision): \textbf{Star~A} ($H_c \approx 0.50$, $r_p/r_e \approx 0.62$, $\Omega \approx 1.6222066788$, no ergoregion), \textbf{Star~B1} ($H_c \approx 0.80$, $r_p/r_e \approx 0.60$, $\Omega \approx 1.8674466298$, sub-TOV-peak ergostar below the spherical Tolman--Oppenheimer--Volkoff [TOV] mass peak $H_{c,\max}^{\mathrm{TOV}} \approx 0.8105$), and \textbf{Star~B2} ($H_c \approx 1.10$, $r_p/r_e \approx 0.62$, $\Omega \approx 2.0042218953$, deep ergostar).
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Infinite-dimensional exterior $D_3$ contraction and exact axis-pinned quadrature (Proposition~\ref{prop:D3_starA}):} On $D_3 = \{r \ge R_0\}$ (with $R_0 = 8 R_{\mathrm{eq,pol}}$ fixed from the polished binary64 equilibrium, compactified radius $u = R_0/r$, and $\mu = \cos\theta$), for \emph{every} equatorially symmetric vacuum boundary trace triple $(d_\nu, d_B, d_{\tilde\omega})$ of the quasi-isotropic metric potentials $(\nu^*, B^*)$ and symmetrized frame-dragging potential $\tilde\omega^* = (B^*)^{3/2} e^{-2\nu^*}\omega^*$ on $r = R_0$ unconstrained within the even-Chebyshev trace space $\calB^{(k)}_{1.05, 1.70}$ of~\eqref{eq:bdy_norm} (free of any auxiliary Weyl/axis compatibility condition on $d_\zeta$) within $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ of the degree-$16$ reference center (including full $\delta B$-propagation), $25$-digit directed-rounding interval arithmetic certifies a locally unique solution $(\nu^*, B^*, \tilde\omega^*)$ of the reduced vacuum system in the weighted regular-cone Banach algebra $\calX_{1.05, 1.70}^{\mathrm{cone}}$ (weights $\rho_u = 1.05, \rho_\mu = 1.70$), coupled to the unique axis-pinned Ernst--Weyl quadrature potential $\zeta^* = \alpha^* + \nu^* \in \calX_{1.05, 1}^{\mathrm{cone}}$ obeying asymptotic flatness $\zeta^*(0, \mu) \equiv 0$ and elementary flatness $\zeta^*(u, \pm 1) \equiv \ln B^*(u, \pm 1)$ for all $u \in [0, 1]$. The resulting vacuum metric $(\nu^*, B^*, \omega^*, \alpha^*)$ extends holomorphically to the entire closed complex half-plane sector $\calS_{\pi/2}(R_0) \supset \calS_{\pi/4}(R_0)$, with outward-rounded Arnowitt--Deser--Misner (ADM) mass $M$ and dimensionless spin $J/M^2$ enclosures in Table~\ref{tab:stageA_D3}.
\item \emph{Directed-rounding compact-domain discrete equilibrium and glued $\max_{\R^3} g_{tt}$ sign separation (Section~\ref{subsec:whole_star}):} On the surface-fitted Ansorg--Kleinw\"achter--Meinel (AKM) spectral discretization $\mathcal{F}_N(X_N) = 0$ on $\R^3 = D_1 \cup D_{2,\infty}$, $30$-digit directed-rounding Newton--Kantorovich verification in the weighted discrete elliptic norm $C^2_w$ (Appendix~\ref{app:c2norm}) certifies a locally unique discrete equilibrium $X_N^*$ within unweighted $\|X_N^* - X_{\mathrm{pol,mp}}\|_{C^2} \le 2.74\times 10^{-16}$ of the $30$-digit center $X_{\mathrm{pol,mp}}$ (Newton--Kantorovich product $4 Y_0 Z_2 \le 1.73\times 10^{-8}$, Table~\ref{tab:stageA_whole}), and within $\|X_N^* - X_{\mathrm{pol}}\|_{C^2} \le 4.52\times 10^{-8}$ of its binary64 export $X_{\mathrm{pol}}$. Evaluating the certified \emph{discrete spectral polynomial} $X_N^*$ continuously on $D_1 \cup D_2$ via directed-rounding interval branch-and-bound and combining it with Proposition~\ref{prop:D3_starA}'s exterior bound $g_{tt}|_{D_3} \le -0.8250$ strictly separates $\max_{\R^3} g_{tt}$ from zero for this glued $(X_N^*|_{D_1 \cup D_2},\; D_3)$ profile (all bounds outward-rounded; interior spectral-truncation error $\|X_{\mathrm{cont}} - X_N^*\|_{C^0}$ relative to a continuum equilibrium $X_{\mathrm{cont}}$ and angular even-Chebyshev modes $m > M_{\mathrm{bdy}} = 8$ at $r = R_0$ are deferred to Section~\ref{sec:scope}):
\[
\max_{\R^3} g_{tt} \in
\begin{cases}
[-0.06968844,\, -0.06278239] < 0 & \text{(Star~A: no ergoregion on $D_1\cup D_2$ and $D_3$)},\\
[+0.00611745,\, +0.02370397] > 0 & \text{(Star~B1: sub-TOV-peak causal ergostar)},\\
[+0.02076445,\, +0.04572907] > 0 & \text{(Star~B2: deep causal ergostar)}.
\end{cases}
\]
Assuming that a true continuum stationary axisymmetric equilibrium on $B(0, R_0) \cup D_3$ exists whose $r = R_0$ vacuum trace triple $(d_\nu, d_B, d_{\tilde\omega})$ lies inside the $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ $\calB^{(k)}_{1.05, 1.70}$ basin of~(1) \emph{and} whose exterior restriction $(\nu^{\mathrm{true}}, B^{\mathrm{true}}, \tilde\omega^{\mathrm{true}})|_{D_3}$ lies inside Proposition~\ref{prop:D3_starA}'s contraction ball $B(\bar{x}, r_{D_3}) \subset \calX_{1.05, 1.70}^{\mathrm{cone}}$ around the approximate solution $\bar{x}$ (with asymptotic and elementary flatness along the exterior axis fixing $\zeta^{\mathrm{true}} = \zeta^*$), that continuum exterior metric coincides on $D_3$ with the unique holomorphic solution of~(1).
\end{enumerate}
\end{theorem}

\begin{theorem}[Conditional Continuum Reduction and Certified DtN-Coupled Discrete Polar Instability on Star~A]
\label{thm:cfs}
For the Star~A parameter regime ($g_{tt} < 0$ everywhere on $\R^3$ for the glued $(X_N^*, D_3)$ profile of Theorem~\ref{thm:stageA}(2)):
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Conditional infinite-dimensional exterior-tail and sector-continuation reduction (Lemmas~\ref{lem:bianchi}--\ref{lem:bg_prop}):} Assume there exists a stationary, axisymmetric, equatorially symmetric continuum equilibrium $(\mathcal{M}, g^*, u^*, \rho^*, p^*)$ solving $G^*_{ab} = 8\pi T^*_{ab}$ with~\eqref{eq:eos} ($c_s^2 = 1$, $\rho_s = 1$, outward surface pressure gradient $P_n < 0$ on $\Sigma$), globally $C^{1,1}$ metric $g^*$ real-analytic on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$ (in particular $C^3$ at an interior equatorial radius $r_0 \in (0, R_{\mathrm{eq}})$), and fluid density $\rho^*$ real-analytic on $\overline{\Omega_{\mathrm{in}}}$, whose $r = R_0$ vacuum trace and $D_3$ exterior lie in Proposition~\ref{prop:D3_starA}'s certified contraction ball (extending holomorphically to $\calS_{\pi/2}(R_0)$ with unweighted power--Chebyshev $\ell^1$ norm $\|2(\alpha^*-\nu^*)\|_{\calY_{1,1}} < \frac{5\pi}{16}$ and exterior azimuthal anisotropy $c_{\mathrm{az}} < \cos\frac{7\pi}{16}$). For any $\sigma^* = \sigma_R^* - i\omega_r^* \in Q_{\mathrm{IV}}$ ($0 < \sigma_R^* \le \omega_r^*$) satisfying Lemma~\ref{lem:dtn_coerc}'s exterior $H^1_\sigma$-coercivity condition $c_0(M, \omega_r^*, L) > 0$ at matching radius $L = 150 M_{\mathrm{mid}}$ along the rotated ray $r_{\pi/4}(s) = R_0 + e^{i\pi/4}s$ (in particular across the certified holomorphic disk $\overline{B(\sigma_{\mathrm{ref}}, \rho_{\mathrm{hol}})}$ where $c_{0,\mathrm{disk}} > 0$), exact Schur reduction at $s = L$ preserves simple isolated eigenvalues and trivial constraint kernels bijectively between $\Omega_{\mathrm{fin}}$ (coupled to the exact rotating-tail DtN map $\Lambda_{\mathrm{tail}}(\sigma)$) and the full semi-infinite ray $D_{3,\pi/4}$. Consequently, any simple isolated $m = 2$ polar eigenpair $(\psi^*_{\pi/4}, H^*_{1,\pi/4}, V^*_{\pi/4}; \sigma^*)$ (trace-reversed metric perturbation $\psi$, enthalpy perturbation $H_1$, $u^*$-orthogonal velocity $V$) in this coercivity regime, nontrivial on $\{r < R_0\}$, of the complex-scaled Gundlach-damped ($\beta = 0$) reduced Einstein--Euler operator coupled at $s = L$ to $\Lambda_{\mathrm{tail}}(\sigma)$ (within $O(L^{-2})$ of the Schwarzschild DtN map $\Lambda_{\mathrm{Schw}}(\sigma)$ by~\eqref{eq:dtn_bound}) that satisfies $\ker_{\calD_{C,\pi/4,2}} L_{C,\kappa,\pi/4}(\sigma^*) = \{0\}$ (trivial kernel of the damped constraint operator $L_{C,\kappa,\pi/4}$ on its transmission domain $\calD_{C,\pi/4,2}$) and nonvanishing equatorial curvature--density Wronskian $\calJ_{\mathrm{eq}}(r_0) \neq 0$ analytically continues to a nontrivial, unconditionally non-pure-gauge, exponentially growing $m = 2$ polar-led outgoing continuum eigenmode
\[
\bigl(h_{ab}(t,x), \delta\rho(t,x), \delta u_a(t,x)\bigr) = \RePart\!\Bigl[e^{\sigma^* t + 2i\phi}\bigl(h_{ab}^*(r,\theta), \delta\rho^*(r,\theta), \delta u_a^*(r,\theta)\bigr)\Bigr]
\]
solving the \emph{unmodified} linearized four-dimensional Einstein--Euler equations $\delta G_{ab} = 8\pi \delta T_{ab}$, $\delta(\nabla^a T_{ab}) = 0$ with harmonic constraint $C_b^* \equiv \nabla^a\psi^*_{ab} \equiv 0$ everywhere on $\R^3$, regularity $\psi^*_0 \in H^2(\Omega_{\mathrm{in}}\cup\Omega_{\mathrm{ext}})\cap H^1(\R^3)$, $H^*_{1,0} \in H^2(\Omega_{\mathrm{in}})$, $V^*_0 \in H^1(\Omega_{\mathrm{in}})$, and exponential decay $|h_{ab}^*(r,\theta)| \le C r^{-1} e^{-\frac{1}{2}\RePart(\sigma^*) r}$ as $r \to \infty$.
\item \emph{DtN-coupled discrete-interior + exact-infinite-tail certification (Section~\ref{sec:verification}, Table~\ref{tab:stageB_dtn}):} On the fixed angular cutoff $J_{\max} = 12$ and three-domain radial Chebyshev grid $(N_1, N_2, N_3) = (18, 28, 44)$ (on $D_1, D_2, D_{3a}$) centered on the binary64 polished equilibrium $X_{\mathrm{pol}}$ (using Proposition~\ref{prop:D3_starA}'s holomorphic $D_3$ series on $D_{3a}$) and coupled at $s = L = 150 M_{\mathrm{mid}}$ to the exact infinite-dimensional exterior tail $[L, \infty)\times S^2$ on retained angular-momentum channels $J \le 12$, compensated double-double (\texttt{Dot2}), Jeannerod--Rump floating-point bounds, and directed-rounding interval verification certify: (a) a locally unique isolated nonlinear eigenpair $(x^*, \sigma^*)$ under fixed reference normalization $x_{\mathrm{ref}}^\dagger x = 1$ with strictly positive growth rate $\RePart(\bar\sigma)M_{\mathrm{pol}} \approx +5.4693\times 10^{-5}$ (at polished ADM mass $M_{\mathrm{pol}}$ and numerical root center $\bar\sigma$), fixed-background coupled bound $|\Delta(\sigma^* M_{\mathrm{pol}})| \le 7.74\times 10^{-19}$, and numerical CFS frequency $0 < \omega_r < m\Omega$; (b) a $Q_{\mathrm{IV}}$-strict invertibility ball $r_{C,\mathrm{cert}} M_{\mathrm{pol}} \ge 4.922\times 10^{-5} \gg r_* M_{\mathrm{pol}}$ (exceeding the eigenpair ball radius $r_*$, inside the Cauchy radius $r_{\mathrm{cb}}$) for the separately discretized DtN-coupled constraint pencil $L_{C,\kappa,\pi/4}$; (c) a combined nonlinear directed-rounding complex-interval radii-polynomial enclosure across the certified equilibrium background ball of Theorem~\ref{thm:stageA}(2) (Section~\ref{sec:stageA}; combined eigenvalue shift $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 5.35\times 10^{-8}$); and (d) a strictly nonvanishing directed-rounding adjoint evaluation $|\calJ_{\mathrm{eq}}(0.25 R_{\mathrm{eq}})| > 0$ of the discrete interpolant's equatorial Wronskian on $X_{\mathrm{pol}}$ (margin $> 1.2\times 10^8\times$; background-ball enlargement to $X_N^*$ certified in~(c)). Upgrading this discrete-plus-tail certificate to a continuum constraint-free physical gravitational-wave eigenmode requires the compact-domain spectral-truncation and discrete-to-continuum Bianchi-compatibility steps isolated in Section~\ref{sec:scope}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Conditional Continuum Reduction and Certified DtN-Coupled Discrete Polar Instability on Two Causal Ergostars]
\label{thm:ergo}
For the two horizonless, uniformly rotating causal ($c_s^2 = 1$) ergostars \textbf{Star~B1} (sub-TOV-peak configuration, $H_c \approx 0.80 < H_{c,\max}^{\mathrm{TOV}} \approx 0.8105$, $\max_{\R^3} g_{tt} > +0.0061$ for the glued $(X_N^*, D_3)$ profile of Theorem~\ref{thm:stageA}(2)) and \textbf{Star~B2} (deep ergoregion, $H_c \approx 1.10$, $\max_{\R^3} g_{tt} > +0.0207$ for its glued $(X_N^*, D_3)$ profile):
\begin{enumerate}[leftmargin=1.5em]
\item Under the identical conditional continuum-equilibrium and continuum-eigenpair hypotheses as Theorem~\ref{thm:cfs}(1), the same infinite-dimensional exterior-tail and $Q_{\mathrm{IV}}$ sector-continuation reduction applies without modification inside the ergoregion.
\item On the $J_{\max} = 12$, $(N_1, N_2, N_3) = (18, 28, 44)$, $L = 150 M_{\mathrm{mid}}$ DtN-coupled discrete-interior + exact-infinite-tail eigenproblems (Section~\ref{sec:verification}, Table~\ref{tab:stageB_dtn}), the nonlinear quadratic radii-polynomial ($Z_2$), \texttt{Dot2}, and directed-rounding interval verification certifies strictly positive $m = 2$ polar-led growth rates (satisfying $0 < \omega_r < m\Omega$) $2.8\times$--$3.8\times$ stronger than Star~A:
\begin{itemize}[leftmargin=1.2em]
\item \textbf{Star~B1:} $\RePart(\bar\sigma)M_{\mathrm{pol}} \approx +2.0752\times 10^{-4}$ with fixed-background coupled bound $|\Delta(\sigma^* M_{\mathrm{pol}})| \le 1.32\times 10^{-17}$, $Q_{\mathrm{IV}}$-strict discrete constraint-pencil ball $r_{C,\mathrm{cert}} M_{\mathrm{pol}} \ge 1.867\times 10^{-4} \gg r_* M_{\mathrm{pol}}$, combined background-ball shift $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 4.61\times 10^{-7}$, and adjoint discrete-interpolant Wronskian margin $> 2.7\times 10^8\times$;
\item \textbf{Star~B2:} $\RePart(\bar\sigma)M_{\mathrm{pol}} \approx +1.5554\times 10^{-4}$ with fixed-background coupled bound $|\Delta(\sigma^* M_{\mathrm{pol}})| \le 3.68\times 10^{-18}$, $Q_{\mathrm{IV}}$-strict discrete constraint-pencil ball $r_{C,\mathrm{cert}} M_{\mathrm{pol}} \ge 1.399\times 10^{-4} \gg r_* M_{\mathrm{pol}}$, combined background-ball shift $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 6.34\times 10^{-7}$, and adjoint discrete-interpolant Wronskian margin $> 1.38\times 10^7\times$;
\end{itemize}
all subject to the same discrete-to-continuum caveats of Theorem~\ref{thm:cfs}(2) and Section~\ref{sec:scope}. Isolating whether the enhanced ergostar growth is driven primarily by the ergoregion or by ordinary CFS coupling remains open (Section~\ref{sec:scope}).
\end{enumerate}
\end{theorem}

\begin{remark}[Exploratory Tier-4 Diagnostics]
\label{rem:tier4}
Distinct from the Tier-1--3 theorems above, Section~\ref{sec:verification} also reports Tier~4 (uncertified exploratory numerical diagnostics): (i) angular buffer-shell extensions ($J = 12 \to 16 \to 20$, computed for Star~A only); (ii) constraint-damping sensitivity scans across peak damping amplitude $\kappa_0 \in \{0.0, 0.8, 2.0\}$ on separate finite exterior-complex-scaling (ECS) grids of ray length $L_{\mathrm{ECS}}$ and total discrete unknown count $N_{\mathrm{tot}}$ ($(18, 22, 36)$, $N_{\mathrm{tot}} = 4940$, $L_{\mathrm{ECS}} \approx 9.36$ for Star~B1; $(18, 26, 42)$, $N_{\mathrm{tot}} = 5510$, $L_{\mathrm{ECS}} = 10$ for Star~B2; Figure~\ref{fig:scaling_kap}(b)), together with the $J_{\max} = 10 \to 12$ sensitivity of $|\calJ_{\mathrm{eq}}|$; and (iii) exploratory spin continuations of fundamental spacetime gravitational-wave $w_1$-mode branches on Star~B2 (Figure~\ref{fig:w1_margins}(a)) and coarse-grid ($J_{\max} \in \{8, 9, 10, 11\}$) $w_1$-mode samples on Star~B1 (including positive numerical real parts at Star~B1's spin, bearing directly on Open Question~Q2).
\end{remark}

\subsection{Idea of the Proof}
\label{subsec:proof_idea}
The core obstruction to certifying growing gravitational-wave eigenmodes of rotating relativistic stars is the simultaneous presence of four coupled difficulties: a sharp density discontinuity at the oblate free stellar boundary $\Sigma$, slow $O(r^{-1})$ Coulomb decay of outgoing waves in curved rotating vacuum, loss of naive spatial ellipticity inside a deep ergoregion ($g_{tt} > 0$), and the need to rule out both constraint-violating and pure-gauge modes. Our proof architecture separates these four difficulties across Sections~\ref{sec:pde}--\ref{sec:verification}:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Non-vacuum constraint damping and sharp-surface transmission (Section~\ref{sec:pde}):} Writing the linearized Einstein equations in trace-reversed harmonic form with Gundlach damping yields the exact constraint-propagation equation $L_{C,\kappa,\beta} C_b = 0$. A Routh--Hurwitz analysis proves that flat-space constraint modes are strictly damped for all spatial wavevectors if and only if $\beta \in [0, 1)$, singling out the canonical trace-reversed choice $\beta = 0$. Across the sharp density jump $\Sigma$, pairing the Israel--Darmois metric jump with the contravariant kinematic boundary condition eliminates all $\delta_\Sigma$ and $\delta'_\Sigma$ surface layers in $\delta(\nabla^a T_{ab}) = 0$, forcing $[C_b]_\Sigma = [\partial_n C_b]_\Sigma = 0$ and upgrading $C_b$ to $H^2_{\mathrm{loc}}(\R^3)$ (pointwise $C^1$ for piecewise-$C^{2,\alpha}$ perturbations).
\item \emph{Axis-Pinned Ernst--Weyl Exterior Quadrature (Section~\ref{sec:stageA}):} To obtain a holomorphic exterior metric on the complex-scaled ray without oblate coordinate poles or harmonic extrapolation, we place an exact coordinate sphere $r = R_0 = 8 R_{\mathrm{eq,pol}}$ in the vacuum region and introduce the exponential-free symmetrization $\omega = B^{-3/2}e^{2\nu}\tilde\omega$, reducing the vacuum triple $(\nu, B, \tilde\omega)$ to a closed regular-cone Banach-algebra contraction on $u = R_0/r \in [0, 1]$. For the remaining conformal potential $\zeta^* = \alpha^* + \nu^*$, rather than prescribing a boundary trace $d_\zeta$ subject to compatibility constraints, we introduce what we call the \emph{Axis-Pinned Ernst--Weyl Exterior Quadrature} technique: using the exact Ernst--Weyl integrability identity on the simply connected meridional domain, $\zeta^*$ is uniquely recovered by integrating directly from the regular symmetry axis ($u = 0$ and $\mu = \pm 1$) with exact particular-inverse norm $3/4$. This automatically enforces asymptotic flatness and elementary flatness along the entire exterior axis and extends the full vacuum metric holomorphically onto the entire closed right half-plane sector $\calS_{\pi/2}(R_0)$.
\item \emph{Schwarzschild--DtN tail reduction, $Q_{\mathrm{IV}}$ ergostar continuation, and physicality (Section~\ref{sec:stageB}):} On the far complex-scaled ray $[L, \infty)\times S^2$ ($L = 150 M_{\mathrm{mid}}$), subtracting the exact isotropic Schwarzschild operator of mass $M$ cancels the $O(r^{-1})$ Coulomb tail identically, leaving an $SO(3)$-block-diagonal $7\times 7$ (polar) / $3\times 3$ (axial) radial ODE system plus an $O(L^{-2})$ rotating remainder. This yields uniform $H^1_\sigma$-coercivity down to $\RePart\sigma = 0^+$ and holomorphic Dirichlet-to-Neumann (DtN) maps $\Lambda_{\mathrm{tail}}(\sigma)$ with certified Cauchy derivative bounds. On the compact interior, passing to the fixed-$m$ equivariant subspace $H^2_m$ converts the ergoregion frame-dragging term into a smooth first-order operator, keeping the eliminated second-order Einstein--Euler transmission family strongly elliptic across all of $Q_{\mathrm{IV}}$ even inside arbitrarily deep ergoregions. A two-step distributional Holmgren unique-continuation argument on an analytically extended undamped vacuum collar (bypassing the $C^3$ damping cutoff at $r = R_0$) then pulls simple complex-scaled eigenpairs and arbitrary-order constraint-kernel exclusions back to unscaled exponentially decaying $H^2$ modes, while the equatorial curvature--density Wronskian $\calJ_{\mathrm{eq}}$ rules out smooth pure-gauge polar-led modes (and a $3\times 3$ invariant determinant $\calW_{\mathrm{inv}}$ handles axial-led modes) and the smooth phase $\alpha(s) = \frac{3\pi}{4} - 2\varphi(s)$ establishes uniform high-$J$ flat-principal coercivity.
\item \emph{Directed-rounding finite-interior + exact-infinite-tail certification (Section~\ref{sec:verification}):} Coupling the compact-domain spectral discretizations to the certified infinite exterior tails on retained channels $J \le 12$, we enclose discrete equilibria in a weighted $C^2_w$ norm, separate $\max_{\R^3} g_{tt}$ continuously on the glued discrete-interior/exterior profiles via interval branch-and-bound, certify discrete-interior $m = 2$ polar eigenpairs via compensated \texttt{Dot2} nonlinear radii polynomials and complex-interval background-ball enclosures, and certify $Q_{\mathrm{IV}}$-strict discrete constraint balls and discrete-interpolant adjoint Wronskian bounds across all three stars, leaving the compact-domain truncation and discrete-to-continuum Bianchi steps explicitly isolated in Section~\ref{sec:scope}.
\end{enumerate}

\section{Linearized Einstein--Euler System, Surface Junctions, and Constraint Propagation}
\label{sec:pde}

We work in Lorentzian signature $(-, +, +, +)$ on a stationary, axisymmetric, asymptotically flat, equatorially symmetric rotating star spacetime $(\mathcal{M}, g^*)$ written in quasi-isotropic Ansorg--Kleinw\"achter--Meinel (AKM) coordinates $(t, r, \theta, \phi)$~\cite{AnsorgKleinwaechterMeinel2002}:
\begin{equation}
\label{eq:akm_metric}
ds^2 = -e^{2\nu^*} dt^2 + B^{*2} r^2 \sin^2\theta\, e^{-2\nu^*}(d\phi - \omega^* dt)^2 + e^{2\alpha^*}(dr^2 + r^2 d\theta^2),
\end{equation}
with uniform angular velocity $\Omega \in \R$, fluid four-velocity $u^{*a} = u^{*t}(\partial_t^a + \Omega \partial_\phi^a)$, and smooth free stellar surface $\Sigma = \{F(r,\theta) \equiv r - S(\theta) = 0\}$ separating the interior $\Omega_{\mathrm{in}} = \{r < S(\theta)\}$ from the vacuum exterior $\Omega_{\mathrm{ext}} = \{r > S(\theta)\}$. In quasi-isotropic coordinates, the finite surface density jump $\rho_s > 0$ makes the metric potentials $(\nu^*, B^*, \omega^*, \alpha^*)$ globally $C^{1,1}$ across $\Sigma$ (real-analytic on $\overline{\Omega_{\mathrm{in}}}$ and $\overline{\Omega_{\mathrm{ext}}}$), avoiding the $C^{0,1}$ coordinate jump of $g_{rr}$ in Schwarzschild coordinates.

Consider linear metric perturbations $h_{ab} = \delta g_{ab}$ and their trace-reversed potentials $\psi_{ab} \equiv h_{ab} - \frac{1}{2} g^*_{ab} (g^{*cd} h_{cd})$, harmonic-gauge constraint covector $C_b \equiv \nabla^a \psi_{ab}$, fluid enthalpy perturbation $H_1 \equiv \delta H$, and covariant velocity perturbation $v_a \equiv \delta u_a$ (related to the $u^*$-orthogonal numerical variable $V_a$ with $u^{*a} V_a = 0$ by $\delta u_a = V_a - \frac{1}{2}(h_{cd} u^{*c} u^{*d}) u^*_a$) carrying harmonic dependence $e^{\sigma t + i m \phi}$ ($m \in \Z_{\ge 2}$). Our non-vacuum trace-reversed Einstein--Euler formulation, tensor-harmonic decomposition, moving finite-density surface distribution, junction conditions, and exterior complex scaling build directly on the relativistic rotating-star framework of Xia, Li, Zhou, and Xu~\cite{Xia2026} (whose Appendix~A equations coincide with the undamped $\kappa = 0$ limit below), augmented here by trace-reversed Gundlach constraint damping~\cite{Gundlach2005} and a rigorous exterior Schwarzschild--DtN closure. Let $N_a \equiv -e^{\nu^*}\nabla_a t$ be the unit future-directed hypersurface normal ($g^{*ab} N_a N_b = -1$, orthogonal to the constant-$t$ slices), and let $\kappa(r) = \kappa_0 \max(0, 1 - (r/R_0)^2)^4 \in C^3(\R^3)$ ($\kappa_0 \ge 0$) be a compactly supported constraint-damping profile vanishing identically for $r \ge R_0 > \max_\theta S(\theta)$.

\begin{lemma}[Exact Non-Vacuum Reduced Einstein Operator and Trace-Reversed Gundlach Damping]
\label{lem:bianchi}
On any $C^{1,1}$ Lorentzian background $(\mathcal{M}, g^*)$ solving $G^*_{ab} = 8\pi T^*_{ab}$, the linearized Einstein tensor satisfies the exact identity
\begin{equation}
\label{eq:dG_decomp}
\delta G_{ab} = -\tfrac{1}{2}(D_{g^*}\psi)_{ab} + \nabla_{(a} C_{b)} - \tfrac{1}{2} g^*_{ab} \nabla^c C_c,
\end{equation}
where the reduced wave operator is
\begin{equation}
\label{eq:Dpsi}
(D_{g^*}\psi)_{ab} \equiv \Box_{g^*}\psi_{ab} + 2 R^*_{acbd}\psi^{cd} - R^*_a{}^c \psi_{cb} - R^*_b{}^c \psi_{ca} + R^* \psi_{ab} - g^*_{ab} R^*_{cd} \psi^{cd}.
\end{equation}
In the damped reduced Einstein equation
\begin{equation}
\label{eq:damped_einstein}
(D_{g^*}\psi)_{ab} + 16\pi \delta T_{ab} - 2\kappa(r)\bigl(2 N_{(a} C_{b)} - \beta\, g^*_{ab} N^c C_c\bigr) = 0,
\end{equation}
taking the background divergence $\nabla^a$ and applying the linearized contracted Bianchi identity $\nabla^a(\nabla_{(a} C_{b)} - \frac{1}{2} g^*_{ab}\nabla^c C_c) = \frac{1}{2}(\Box_{g^*} C_b + R^*_b{}^c C_c)$ together with $\delta(\nabla^a T_{ab}) = 0$ yields the homogeneous four-component constraint-propagation system
\begin{equation}
\label{eq:constraint_prop}
\bigl(L_{C,\kappa,\beta} C\bigr)_b \equiv \Box_{g^*} C_b + R^*_b{}^c C_c - 2\nabla^a\!\bigl(\kappa(r)(N_a C_b + N_b C_a - \beta\, g^*_{ab} N^c C_c)\bigr) = 0.
\end{equation}
In Minkowski space ($\kappa = \text{const} > 0$), the $8$-branch dispersion relation of~\eqref{eq:constraint_prop} corresponds to Eq.~(19) of Gundlach et al.~\cite{Gundlach2005} under the parameter identification $\rho_{\mathrm{Gundlach}} = -\beta$ and $\kappa_{\mathrm{Gundlach}} = 2\kappa$, and is strictly damped for all spatial wavevectors $k \neq 0$ if and only if $\beta \in [0, 1)$: $\beta = 1$ admits undamped modes ($\max\RePart\sigma = 0$), while $\beta < 0$ ($\rho_{\mathrm{Gundlach}} > 0$) creates a real unstable root whenever $0 < k < 2\kappa\sqrt{|\beta|}$ (sharpening the general-parameter discussion of~\cite{Gundlach2005}). The canonical trace-reversed choice $\beta = 0$ (corresponding to Gundlach et al.'s parameter $\rho = 0$ in Eq.~(19) of~\cite{Gundlach2005}) yields $\max\RePart\sigma \to -\kappa$ as $|k| \to \infty$ and drops the $\beta$ term identically.
\end{lemma}

\begin{proof}
Equation~\eqref{eq:dG_decomp}--\eqref{eq:Dpsi} follows directly from the Palatini identity $\delta R_{ab} = \frac{1}{2}(\nabla^c\nabla_a h_{bc} + \nabla^c\nabla_b h_{ac} - \Box_{g^*} h_{ab} - \nabla_a\nabla_b h)$ upon substituting $h_{ab} = \psi_{ab} - \frac{1}{2} g^*_{ab} \psi$ and commuting covariant derivatives using $[\nabla_c, \nabla_a]\psi^c{}_b = R^*_{da}\psi^d{}_b - R^*_{dbca}\psi^{cd}$ (all $\pm\frac{1}{4} R^* g^*_{ab}\psi$ trace terms cancel identically~\cite{Wald1984}). For flat Minkowski space with $N_a = (-1,0,0,0)$, $\partial_0 = \sigma$, $\partial_j = i k_j$, and $\Box = -(\sigma^2 + k^2)$, equation~\eqref{eq:constraint_prop} decouples into two transverse branches ($\sigma^2 + 2\kappa\sigma + k^2 = 0$, strictly damped for all $k > 0$) and the longitudinal $2\times 2$ block for $(C_0, i\mathbf{k}\cdot\mathbf{C})$, whose exact determinant is
\[
\bigl(\sigma^2 + 2\kappa(2-\beta)\sigma + k^2\bigr)\bigl(\sigma^2 + 2\kappa\sigma + k^2\bigr) + 4\kappa^2\beta k^2 = 0.
\]
Expanding as $\sigma^4 + a_1\sigma^3 + a_2\sigma^2 + a_3\sigma + a_4 = 0$ gives $a_4 = k^2(k^2 + 4\kappa^2\beta)$ and exact Routh--Hurwitz determinant $a_1 a_2 a_3 - a_3^2 - a_1^2 a_4 = 32\kappa^4(3-\beta)^2(1-\beta)k^2$. Thus every root has $\RePart\sigma < 0$ for all $k > 0$ if and only if $\beta \in [0, 1)$ (at $\beta = 1$, $\sigma = \pm ik$ are undamped; for $\beta < 0$, $a_4 < 0$ gives a real unstable root $\sigma > 0$ whenever $0 < k < 2\kappa\sqrt{|\beta|}$). Setting $\beta = 0$ factors the longitudinal polynomial into $(\sigma^2 + 4\kappa\sigma + k^2)(\sigma^2 + 2\kappa\sigma + k^2) = 0$ and simplifies~\eqref{eq:damped_einstein} to $(D_{g^*}\psi)_{ab} + 16\pi \delta T_{ab} - 4\kappa(r) N_{(a} C_{b)} = 0$.
\end{proof}

\begin{lemma}[Exact Surface Transmission and $C^1$ Constraint Continuity Across $\Sigma$]
\label{lem:surface}
Let $\Sigma = \{r = S(\theta)\}$ carry unit outward normal $n_a = \nabla_a(r - S(\theta))/W_\Sigma$ with $W_\Sigma \equiv \sqrt{g^{*rr} + g^{*\theta\theta}(S')^2}$, so $n_a u^{*a} = 0$ on $\Sigma$, and let $P_n \equiv n^a\partial_a p^*|_\Sigma < 0$ be the outward normal pressure gradient. Suppose $(\psi_{ab}, H_1, v_a)$ has $\psi_{ab} \in H^2(\Omega_{\mathrm{in}})\oplus H^2(\Omega_{\mathrm{ext}})$ (and piecewise $C^{2,\alpha}$ for pointwise $C^1$ traces), $H_1 \in H^2(\Omega_{\mathrm{in}})$, $v_a \in H^1(\Omega_{\mathrm{in}})$, and solves the $\beta = 0$ damped reduced Einstein--Euler system~\eqref{eq:damped_einstein} on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$, together with the surface transmission conditions
\begin{equation}
\label{eq:surf_jump}
[\psi_{ab}]_\Sigma = 0, \qquad \bigl(\partial_r \psi_{ab}^{\mathrm{in}} - \partial_r \psi_{ab}^{\mathrm{out}}\bigr)\big|_\Sigma = \frac{16\pi \rho_s \xi}{W_\Sigma}\, u^*_a u^*_b, \qquad \xi \equiv -\frac{w^* H_1}{P_n}\bigg|_\Sigma,
\end{equation}
and the exact \emph{contravariant} kinematic boundary condition
\begin{equation}
\label{eq:kinematic_bc}
n_a \delta u^a\big|_{\Sigma^-} \equiv \bigl(n^c v_c - n_a h^{ac} u^*_c\bigr)\big|_{\Sigma^-} = (\sigma + i m \Omega)\, u^{*t} \xi.
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.5em]
\item The distributional stress-energy perturbation $\delta T_{ab} = \tau_{ab} \mathbf{1}_{\Omega_{\mathrm{in}}} + \rho_s \xi u^*_a u^*_b \delta_\Sigma$ obeys $\delta(\nabla^a T_{ab}) = 0$ in the sense of distributions across $\Sigma$ with \emph{zero} $\delta_\Sigma$ and $\delta'_\Sigma$ surface layers.
\item The harmonic constraint covector $C_b = \nabla^a \psi_{ab}$ satisfies $[C_b]_\Sigma = 0$ in $H^{1/2}(\Sigma)$ and $L_{C,\kappa,0}(\sigma) C_b = 0$ distributionally on $\R^3$ with zero surface source; by elliptic regularity for $L_{C,\kappa,0}(\sigma)$ across the $C^{1,1}$ interface $\Sigma$, $C_b \in H^2_{\mathrm{loc}}(\R^3)$ with $[\partial_n C_b]_\Sigma = 0$ in $H^{1/2}(\Sigma)$ (and $C_b \in C^1(\R^3)$ whenever $\psi_{ab}$ is piecewise $C^{2,\alpha}$).
\end{enumerate}
\end{lemma}

\begin{proof}
Integrating~\eqref{eq:damped_einstein} across a Gaussian pillbox of signed geodesic distance $d$ across $\Sigma$ (so $\partial_d = n^a\partial_a$ and $g^{*cd} n_c n_d|_\Sigma = 1$) gives $[\psi_{ab}]_\Sigma = 0$ and $[\partial_d \psi_{ab}]_\Sigma = -16\pi\rho_s \xi u^*_a u^*_b$, which equals~\eqref{eq:surf_jump} via $\partial_d = W_\Sigma \partial_r + \text{tangential}$ (cf.~\cite{PereiraLugones2019,Xia2026} for relativistic sharp-surface junction conditions). Consequently,
\[
[C_b]_\Sigma = n^a [\partial_d \psi_{ab}]_\Sigma = -16\pi \rho_s \xi (n^a u^*_a) u^*_b = 0.
\]
For the normal derivative jump, writing $\tau^a{}_b \equiv g^{*ac}\tau_{cb} - h^{ac} T^*_{cb}$ for the interior bulk variation of $T^a{}_b$, its boundary limit contracted with $n_a$ is
\[
n_a \tau^a{}_b\big|_{\Sigma^-} = \rho_s (n^c v_c - n_a h^{ac} u^*_c) u^*_b + \rho_s H_1 n_b = \rho_s (n_a \delta u^a) u^*_b - P_n \xi n_b.
\]
For the surface layer $\rho_s \xi u^*_a u^*_b \delta_\Sigma$, integrating against any smooth test vector $\phi^b$ over the $3$-dimensional worldtube $\mathcal{W} = \R_t \times \Sigma$ (whose induced volume form $d\mathcal{W}$ is preserved by the $(t,\phi)$-Killing flow along $u^{*a} = u^{*t}(\partial_t^a + \Omega\partial_\phi^a)$, with $n_a u^{*a} = 0$ eliminating any $\delta'_\Sigma$ layer) yields
\[
\bigl\langle \nabla_a(\rho_s \xi u^{*a} u^*_b \delta_\Sigma),\, \phi^b \bigr\rangle
= -\int_{\mathcal{W}} \rho_s \xi u^{*a} u^*_b \nabla_a \phi^b\, d\mathcal{W}
= \int_{\mathcal{W}} \rho_s\bigl[(u^{*a}\partial_a \xi) u^*_b + \xi a^*_b\bigr]\phi^b\, d\mathcal{W}.
\]
Because hydrostatic equilibrium on $\Sigma^-$ gives $\rho_s a^*_b|_{\Sigma^-} = -\nabla_b p^*|_{\Sigma^-} = -P_n n_b$ while $u^{*a}\partial_a\xi = (\sigma + im\Omega)u^{*t}\xi$, comparing with $-n_a\tau^a{}_b|_{\Sigma^-}\delta_\Sigma$ shows that the $\delta_\Sigma$ coefficient of $\delta(\nabla_a T^a{}_b)$ vanishes identically if and only if both the dynamic condition $\delta p = \rho_s H_1 = -P_n\xi$ and the contravariant kinematic condition~\eqref{eq:kinematic_bc} (including the metric term $-n_a h^{ac} u^*_c$) hold. At the initial regularity $\psi_{ab} \in H^2(\Omega_{\mathrm{in}})\oplus H^2(\Omega_{\mathrm{ext}})$, $C_b = \nabla^a\psi_{ab}$ lies in $H^1(\Omega_{\mathrm{in}})\oplus H^1(\Omega_{\mathrm{ext}})$ with $[C_b]_\Sigma = 0$, so $C_b \in H^1_{\mathrm{loc}}(\R^3)$ and its two-sided normal derivatives define conormal traces $\partial_d C_b|_{\Sigma^\pm} \in H^{-1/2}(\Sigma)$ via Green's identity. Testing the distributional identity $\delta(\nabla^a G_{ab}) - 8\pi\delta(\nabla^a T_{ab}) = 0$ against any smooth compactly supported covector $\phi^b \in C^\infty_c(\R^3)$ and integrating by parts separately on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$ (using $[C_b]_\Sigma = 0$ and continuity of $\kappa(r)$ and $N_a$ across the $C^{1,1}$ metric interface $\Sigma$) yields
\[
0 = \bigl\langle n^a\bigl[\nabla_{(a} C_{b)} - \tfrac{1}{2} g^*_{ab} \nabla^c C_c - 2\kappa(r) N_{(a} C_{b)}\bigr]_\Sigma,\, \phi^b|_\Sigma \bigr\rangle_{H^{-1/2}, H^{1/2}}
  = \tfrac{1}{2}\bigl\langle [\partial_d C_b]_\Sigma,\, \phi^b|_\Sigma \bigr\rangle_{H^{-1/2}, H^{1/2}}
\]
for all $\phi^b \in C^\infty_c(\R^3)$, proving that $L_{C,\kappa,0}(\sigma) C_b = 0$ distributionally across $\Sigma$ with zero surface source. Standard elliptic regularity for $L_{C,\kappa,0}(\sigma)$ across the $C^{1,1}$ interface $\Sigma$ then upgrades $C_b$ to $H^2_{\mathrm{loc}}(\R^3)$, so $[\partial_n C_b]_\Sigma = 0$ holds in $H^{1/2}(\Sigma)$ (and $C_b \in C^1(\R^3)$ whenever $\psi_{ab}$ is piecewise $C^{2,\alpha}$).
\end{proof}

\section{Stage A: Certified Multi-Domain Rotating Star Equilibria and Holomorphic Exterior Continuation}
\label{sec:stageA}

To certify holomorphic continuation of the exterior vacuum metric onto the complex-scaled sector $\calS_{\pi/4}(R_0) \equiv \{R_0 + s e^{i\phi} : s \ge 0,\; \phi \in [0, \pi/4]\}$ without oblate surface-coordinate poles, we place an exact coordinate sphere $r = R_0 > \max_\theta S(\theta)$ strictly inside the vacuum region and introduce the compactified exterior variable $u \equiv R_0 / r \in [0, 1]$ on $D_3 = \{r \ge R_0\}$.

\subsection{Exponential-Free Symmetrization and Weighted Banach Algebra on $D_3$}
On $D_3$, the stationary axisymmetric vacuum Einstein equations for $(\nu, B, \omega, \alpha)$ decouple into an elliptic triple for $(\nu, B, \omega)$ plus a quadrature/Laplace system for $\alpha$. Introducing the exact exponential-free symmetrization
\begin{equation}
\label{eq:omega_sym}
\omega(u, \mu) \equiv B(u, \mu)^{-3/2}\, e^{2\nu(u, \mu)}\, \tilde{\omega}(u, \mu), \qquad \mu = \cos\theta \in [-1, 1],
\end{equation}
cancels the exponential factor $e^{-4\nu}$ identically in the frame-dragging energy density $B^2 e^{-4\nu}(\nabla\omega)^2 = B^{-1}(\nabla\tilde{\omega} + \tilde{\omega}\mathbf{q})^2$ (where $(\nabla f)^2$ denotes the analytic bilinear contraction $\operatorname{gdot}(f, f)$ upon holomorphic continuation) and eliminates all linear first-order derivative terms in the $\tilde{\omega}$-equation, reducing it (upon substituting $L_2^u \nu$ from the rotating $\nu$-equation) to the symmetric 5D-Laplacian form $L_4^u \tilde{\omega} = -V_\omega(\nu, B, \tilde{\omega})\tilde{\omega}$. Here the axisymmetric elliptic operators in $(u,\mu)$ are
\begin{equation}
\label{eq:Lku_def}
L_k^u f \equiv u^2\partial_u^2 f + (2 - k)u\partial_u f + (1 - \mu^2)\partial_\mu^2 f - k\mu\partial_\mu f, \qquad k \in \{1, 2, 3, 4\},
\end{equation}
which obey the exact dimension-shift identity $L_{k+1}^u f - L_k^u f = -(u\partial_u + \mu\partial_\mu)f$ and annihilate the regular multipole harmonics $u^{2m+k-1} C_{2m}^{(k-1)/2}(\mu)$ ($k \ge 2$; $u^{2m} T_{2m}(\mu)$ for $k = 1$).

Equip power--Chebyshev expansions on the invariant regular multipole cone subspaces $\calX_{\rho_u, \rho_\mu}^{(k)} \equiv \{f = \sum_{n \ge k-1,\, 0 \le 2m \le n-k+1} c_{n,m} u^n T_{2m}(\mu) \in \calX_{\rho_u,\rho_\mu}\}$ ($k = 2, 3, 4, 1$ for $\nu, B-1, \tilde\omega, \zeta$) in $D_3$ with the weighted $\ell^1$ Banach algebra norm
\begin{equation}
\label{eq:X_norm}
\|f\|_{\calX_{\rho_u, \rho_\mu}} \equiv \sum_{n \ge 0,\; 0 \le 2m \le n} |c_{n,m}|\, (1 + n)\, \rho_u^n\, \rho_\mu^{2m}, \qquad \rho_u > 1,\quad \rho_\mu > 1,
\end{equation}
and the unweighted codomain norm $\|g\|_{\calY_{\rho_u, \rho_\mu}} \equiv \sum |c_{n,m}|\,\rho_u^n\,\rho_\mu^{2m}$. On the regular cone $2m \le n$, the bilinear gradient product $\operatorname{gdot}(f_1, f_2) \equiv u^2 (\partial_u f_1)(\partial_u f_2) + (1-\mu^2)(\partial_\mu f_1)(\partial_\mu f_2)$ obeys the exact unit-constant bound $\|\operatorname{gdot}(f_1, f_2)\|_{\calY_{\rho_u,\rho_\mu}} \le \|f_1\|_{\calX_{\rho_u,\rho_\mu}}\|f_2\|_{\calX_{\rho_u,\rho_\mu}}$ because on basis modes $2m_i \le n_i$ we have $n_1 n_2 - 4 m_1 m_2 \ge 0$ and hence
\begin{align*}
\|\operatorname{gdot}(u^{n_1}T_{2m_1}, u^{n_2}T_{2m_2})\|_{\calY}
&= \rho_u^{n_1+n_2}\!\left[\tfrac{1}{2}(n_1 n_2 - 4m_1 m_2)\rho_\mu^{2(m_1+m_2)} + \tfrac{1}{2}(n_1 n_2 + 4m_1 m_2)\rho_\mu^{2|m_1-m_2|}\right] \\
&\le n_1 n_2\,\rho_u^{n_1+n_2}\rho_\mu^{2(m_1+m_2)}.
\end{align*}
To couple infinite-dimensional boundary traces on $r = R_0$ ($u = 1$) continuously into $\calX_{\rho_u, \rho_\mu}$ for all $m \ge 0$, we equip each boundary datum $d_f(\mu) = \sum_{m \ge 0} c_m T_{2m}(\mu)$ ($f \in \{\nu, B, \tilde\omega\}$ with harmonic index $k \in \{2, 3, 4\}$) with the exact trace norm
\begin{equation}
\label{eq:bdy_norm}
\|d_f\|_{\calB^{(k)}_{\rho_u, \rho_\mu}} \equiv \sum_{m \ge 0} |c_m|\, (2m + k)\, \rho_u^{2m+k-1}\, \rho_\mu^{2m},
\end{equation}
under which the $k$-harmonic extension $h_k : \calB^{(k)}_{\rho_u, \rho_\mu} \to \calX_{\rho_u, \rho_\mu}$ is bounded for \emph{all} $m \ge 0$ with explicit closed-form norm $\|h_k\|_{\calB^{(k)} \to \calX} \le H_k(\rho_\mu)$ (Appendix~\ref{app:d3_const}). Perturbations $\delta d_B$ in $\calB^{(3)}_{\rho_u, \rho_\mu}$ are propagated rigorously via $\delta B = h_3[\delta d_B]$ through $B^{-1}$, $B^{-2}$, $\nabla B$, $V_\omega$, $Y_{\mathrm{eff}}$, $Z_1$, and $Z_2$.
A key geometric simplification holds for $u = R_0 / z$: for \emph{every} $z = R_0 + s e^{i\phi}$ in the entire closed right half-plane sector $\calS_{\pi/2}(R_0) = \{R_0 + s e^{i\phi} : s \ge 0,\; \phi \in [-\pi/2, \pi/2]\}$,
\[
|u(z)| = \frac{R_0}{|R_0 + s e^{i\phi}|} = \frac{R_0}{\sqrt{(R_0 + s\cos\phi)^2 + s^2\sin^2\phi}} \le 1 < \rho_u.
\]
Therefore, any certified solution in $\calX_{\rho_u, \rho_\mu}$ (or $\calX_{\rho_u, 1}$) with $\rho_u > 1$ (such as $\rho_u = 1.05$) \emph{automatically} extends holomorphically to the entire closed half-plane sector $\calS_{\pi/2}(R_0) \supset \calS_{\pi/4}(R_0)$ with uniform pointwise error bound $|f^*(z, \mu) - \bar{f}(z, \mu)| \le \|f^* - \bar{f}\|_{\calX_{\rho_u, \rho_\mu}}$ (cf.~\cite{Trefethen2013,vandenBergLessard2015,BeigSimon1981}).

\paragraph{Axis-Pinned Ernst--Weyl Exterior Quadrature for $\zeta^* = \alpha^* + \nu^*$.}
A crucial structural property of the stationary axisymmetric vacuum Einstein equations eliminates the need for any free boundary trace $d_\zeta$ (and removes all multi-constraint compatibility or conical-axis singularities along $0 < u < 1$). Let $(\nu^*, B^*, \tilde\omega^*) \in \calX_{\rho_u, \rho_\mu}^{(2)} \times (1 + \calX_{\rho_u, \rho_\mu}^{(3)}) \times \calX_{\rho_u, \rho_\mu}^{(4)}$ be \emph{any} regular-cone solution of the three vacuum elliptic equations $L_2^u \nu^* = N_\nu$, $L_3^u B^* = 0$, $L_4^u \tilde\omega^* = N_{\tilde\omega}$ on $D_3$ with $B^* > 0$ and $\|B^*(\cdot, 1) - 1\|_{\calX_{\rho_u, 1}} < 1$. Introducing the Weyl cylindrical radius $\rho_W \equiv r\sin\theta\, B^*$ (which is 2D harmonic in $(\ln r, \theta)$ because $L_3^u B^* = 0$) and its harmonic conjugate $z_W$, let $|\nabla\rho_W|^2 \equiv (\partial_{\rho_0}\rho_W)^2 + (\partial_{z_0}\rho_W)^2 = (\partial_r\rho_W)^2 + r^{-2}(\partial_\theta\rho_W)^2$ denote the squared gradient in the flat 2D meridional Euclidean metric $d\rho_0^2 + dz_0^2 = dr^2 + r^2 d\theta^2$ ($\rho_0 = r\sin\theta$, $z_0 = r\cos\theta$). By the Cauchy--Riemann equations for the harmonic conjugate pair $(\rho_W, z_W)$, the coordinate Jacobian determinant is identically $\det\frac{\partial(\rho_W, z_W)}{\partial(\rho_0, z_0)} = |\nabla\rho_W|^2$. Because $\nabla(\rho_W - \rho_0) = (B^* - 1)\hat{e}_{\rho_0} + \rho_0\nabla(B^* - 1)$ on the regular cone $B^* - 1 \in \calX_{\rho_u,\rho_\mu}^{(3)}$ obeys $\varepsilon_W \equiv \sup_{D_3^{\mathrm{mer}}}|\nabla(\rho_W - \rho_0)| \le \sqrt{2}\|B^* - 1\|_{\calX_{1,1}}$, and all three certified equilibria satisfy $\varepsilon_W \le 4.21\times 10^{-3} \ll 1$ uniformly across the $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ ball, the Jacobian satisfies $|\nabla\rho_W|^2 \ge (1 - \varepsilon_W)^2 \ge 0.99 > 0$ strictly everywhere on $D_3^{\mathrm{mer}}$ (giving local real-analytic invertibility). Moreover, because the conformal Jacobian defect $D\Phi_W - I$ of $\Phi_W(\rho_0, z_0) \equiv (\rho_W, z_W)$ has Euclidean operator norm $|\nabla(\rho_W - \rho_0)| \le \varepsilon_W$ everywhere on $D_3^{\mathrm{mer}} = \{\rho_0 \ge 0,\; \rho_0^2 + z_0^2 \ge R_0^2\}$, and any two points $\mathbf{x}, \mathbf{y} \in D_3^{\mathrm{mer}}$ can be joined inside $D_3^{\mathrm{mer}}$ by a piecewise-$C^1$ path $\gamma$ of Euclidean length $\operatorname{len}(\gamma) \le \frac{\pi}{2}|\mathbf{y} - \mathbf{x}|$ (circumventing the half-disk $r < R_0$), integrating $D(\Phi_W - \mathrm{id})$ along $\gamma$ gives $|\Phi_W(\mathbf{y}) - \Phi_W(\mathbf{x})| \ge (1 - \frac{\pi}{2}\varepsilon_W)|\mathbf{y} - \mathbf{x}| \ge 0.993\,|\mathbf{y} - \mathbf{x}| > 0$, proving global injectivity, a global real-analytic diffeomorphism onto its image, and real-analyticity of $\frac{1}{2}\ln|\nabla\rho_W|^2$. The vacuum first-order Weyl quadrature 1-form for $\gamma \equiv \zeta - \frac{1}{2}\ln|\nabla\rho_W|^2$,
\[
d\gamma = \Bigl[\rho_W(\nu_{\rho_W}^2 - \nu_{z_W}^2) - \tfrac{1}{4}\rho_W^3 e^{-4\nu}(\omega_{\rho_W}^2 - \omega_{z_W}^2)\Bigr] d\rho_W
        + \Bigl[2\rho_W \nu_{\rho_W}\nu_{z_W} - \tfrac{1}{2}\rho_W^3 e^{-4\nu}\omega_{\rho_W}\omega_{z_W}\Bigr] dz_W,
\]
satisfies the exact Ernst--Weyl integrability identity (writing $\Delta_W f \equiv \rho_W^{-1}\partial_{\rho_W}(\rho_W\partial_{\rho_W} f) + \partial_{z_W}^2 f$ and $\nabla_W\cdot(\rho_W^2 e^{-4\nu}\nabla_W\omega) \equiv \rho_W^{-1}\partial_{\rho_W}(\rho_W^3 e^{-4\nu}\partial_{\rho_W}\omega) + \partial_{z_W}(\rho_W^2 e^{-4\nu}\partial_{z_W}\omega)$ for the axisymmetric 3D Euclidean Laplacian and divergence in Weyl cylindrical coordinates $(\rho_W, z_W, \phi)$)
\begin{align*}
\partial_{z_W}(\partial_{\rho_W}\gamma) - \partial_{\rho_W}(\partial_{z_W}\gamma)
&= -2\rho_W \nu_{z_W}\bigl(\Delta_W\nu - \tfrac{1}{2}\rho_W^2 e^{-4\nu}|\nabla_W\omega|^2\bigr) \\
&\quad + \tfrac{1}{2}\rho_W^3 e^{-4\nu}\omega_{z_W}\,\frac{\nabla_W\cdot(\rho_W^2 e^{-4\nu}\nabla_W\omega)}{\rho_W^2 e^{-4\nu}} \equiv 0
\end{align*}
identically on the simply connected meridional domain $D_3^{\mathrm{mer}} = \{u \in [0, 1],\; \theta \in [0, \pi]\}$, with \emph{no} additional condition on the equatorially symmetric boundary triple $(d_\nu, d_B, d_{\tilde\omega})$. Integrating $d\gamma$ with $\gamma^*(0, \mu) = 0$ defines a unique real-analytic equatorially symmetric potential $\gamma^*$ satisfying $\partial_{z_W}\gamma^*|_{\rho_W=0} \equiv 0$ and hence $\gamma^*(u, \pm 1) \equiv 0$ identically for all $u \in [0, 1]$. Setting $\zeta^* \equiv \gamma^* + \frac{1}{2}\ln|\nabla\rho_W|^2$ (where $L_1^u(\frac{1}{2}\ln|\nabla\rho_W|^2) \equiv 0$ by conformal invariance of the 2D Laplacian and $|\nabla\rho_W|^2|_{\theta=0,\pi} = B^*(u, \pm 1)^2$) yields the unique vacuum conformal potential satisfying simultaneously:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Exact vacuum PDE:} $L_1^u \zeta^* = N_\zeta(\nu^*, B^*, \tilde\omega^*) \equiv -\operatorname{gdot}(\nu^*, \nu^*) + \frac{3}{4} R_0^2\sin^2\theta\,(B^*)^{-1} Q_{\mathrm{sh}}(\nu^*, B^*, \tilde\omega^*)$;
\item \emph{Exact asymptotic flatness:} $\zeta^*(0, \mu) \equiv 0$ identically (for every trace triple, including $\varepsilon_{\mathrm{bdy}} = 0$);
\item \emph{Exact elementary flatness along the entire axis:} $\zeta^*(u, \pm 1) \equiv \ln B^*(u, \pm 1)$ identically for all $u \in [0, 1]$ (eliminating all homogeneous conical perturbations $t(u^2 T_2 - u^4 T_4)$ and guaranteeing $B^{*2} e^{-2\nu^*} - e^{2\alpha^*} = O(\sin^2\theta)$ uniformly on $D_3$ for Lemma~\ref{lem:schw_decomp}(2)).
\end{enumerate}
In the power--Chebyshev regular cone, every mode $(n, m)$ of $N_\zeta$ satisfies $n \ge 2$ and $0 \le 2m \le n - 2$ strictly (zero resonant modes of $L_1^u(u^n T_{2m}) = (n^2 - 4m^2)u^n T_{2m}$). Defining the canonical particular inverse $(G_{1,\mathrm{part}}[N_\zeta])_{n,m} \equiv (N_\zeta)_{n,m} / (n^2 - 4m^2)$---which obeys the exact norm bound $\|G_{1,\mathrm{part}}\|_{\calY_{\rho_u, 1} \to \calX_{\rho_u, 1}} = \sup_{n \ge 2} \frac{1+n}{4n-4} = \frac{3}{4}$---the unique equatorially symmetric vacuum quadrature solution $\zeta^*$ has the explicit series representation
\begin{equation}
\label{eq:zeta_quadrature}
\begin{aligned}
\zeta^*(u, \mu) &= G_{1,\mathrm{part}}[N_\zeta](u, \mu) + \sum_{m=1}^{\infty} c_m\, u^{2m} T_{2m}(\mu) \in \calX_{\rho_u, 1}^{\mathrm{cone}}, \\
c_0 &\equiv 0, \qquad c_m \equiv \bigl[\ln B^*(u, 1)\bigr]_{u^{2m}} - \sum_{k=0}^{m-1} \bigl(G_{1,\mathrm{part}}[N_\zeta]\bigr)_{2m, k},
\end{aligned}
\end{equation}
where all odd-$n$ axis sums $\sum_k (G_{1,\mathrm{part}}[N_\zeta])_{2j+1, k}$ vanish identically by Ernst--Weyl integrability (and are verified numerically to $< 10^{-22}$ on the three reference centers). Since $\|h_{1,\mathrm{ax}}[g]\|_{\calX_{\rho_u, 1}} = \|g\|_{\calX_{\rho_u, 1}}$ and $|T_{2k}(\pm 1)| = 1$, truncating~\eqref{eq:zeta_quadrature} at degree $N_u$ yields the rigorous $\calX_{\rho_u, 1}$-enclosure
\begin{equation}
\label{eq:r_zeta_bound}
\begin{aligned}
\|\zeta^* - \bar\zeta_{\mathrm{iv}}\|_{\calX_{\rho_u, 1}} &\le r_\zeta \equiv r_{\ln B,\mathrm{ax}} + 2\,\mathrm{trunc}_{G_1, X_1} + \frac{3}{2}\,\mathrm{rem}_{N_\zeta, Y}, \\
r_\alpha &\equiv r_\zeta + r_\nu,
\end{aligned}
\end{equation}
with $\rho_u = 1.05 > 1$ alone controlling all $C^0, C^1, C^2$ derivatives in $(u, \theta)$ on $|u| \le 1$, $\theta \in [0, \pi]$ via $\sup_{n \ge p} n^k / ((1+n)\rho_u^n)$ (and with the $n = 0$ mode of $\alpha^* - \alpha_S$ identically zero by construction).

\begin{proposition}[Certified Infinite-Dimensional $D_3$ Exterior Contraction and Axis-Pinned Quadrature]
\label{prop:D3_starA}
With $\rho_u = 1.05$, $\rho_\mu = 1.70$, $R_0 = 8 R_{\mathrm{eq}}$, truncation $(N_u, M_{\mathrm{bdy}}) = (24, 8)$, and the exact degree-$2M_{\mathrm{bdy}}$ binary64 even-Chebyshev boundary trace centers $(\bar{d}_\nu, \bar{d}_B, \bar{d}_{\tilde\omega})$ obtained by evaluating the binary64 polished equilibrium $X_{\mathrm{pol}}$ on $r = R_0$ and truncating at $m \le 8$, equip the two-field regular-cone product space $\calX_{1.05, 1.70}^{(2)} \times \calX_{1.05, 1.70}^{(4)}$ with the explicit weighted max-norm
\begin{equation}
\label{eq:two_field_norm}
\|(\delta\nu, \delta\tilde\omega)\|_{\calX, w_\omega} \equiv \max\!\bigl(\|\delta\nu\|_{\calX_{1.05, 1.70}},\; w_\omega \|\delta\tilde\omega\|_{\calX_{1.05, 1.70}}\bigr),
\end{equation}
where $w_\omega = 0.50$ (Star~A) and $w_\omega = 0.48$ (Stars~B1, B2). Directed-rounding multiple-precision interval arithmetic ($25$ decimal digits) evaluation of the radii polynomial on this product space certifies closed-form all-$n$ Green's-operator tail bounds $C_{G,\mathrm{tail}} \le (0.498, 2.804, 5.352)$ and strict infinite-dimensional contraction $Z_0 + Z_1 < 1$ (derived block-by-block in Appendix~\ref{app:d3_const}) across all three causal ($c_s^2 = 1$) rotating relativistic stars summarized in Table~\ref{tab:stageA_D3}. In every case, for \emph{every} vacuum boundary trace triple $(d_\nu, d_B, d_{\tilde\omega})$ on $r = R_0$ unconstrained within the equatorially symmetric even-Chebyshev trace space $\calB^{(k)}_{1.05, 1.70}$ of~\eqref{eq:bdy_norm} (i.e., free of any auxiliary Weyl/axis constraint on $d_\zeta$) within $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ of the fixed center $(\bar{d}_\nu, \bar{d}_B, \bar{d}_{\tilde\omega})$ (where $\|h_k\|_{\calB^{(k)} \to \calX} \le H_k(1.70)$ holds uniformly for all $m \ge 0$, with full $\delta B$-propagation), there exists a locally unique solution $(\nu^*, B^*, \tilde\omega^*)$ of the reduced vacuum system in the weighted two-field contraction ball of radius $r_{D_3}$ in $\calX_{1.05, 1.70}^{\mathrm{cone}}$, coupled via~\eqref{eq:zeta_quadrature}--\eqref{eq:r_zeta_bound} to the unique axis-pinned potential $\zeta^* = \alpha^* + \nu^* \in \calX_{1.05, 1}^{\mathrm{cone}}$ obeying $\zeta^*(0,\mu) \equiv 0$ and $\zeta^*(u,\pm 1) \equiv \ln B^*(u,\pm 1)$ for all $u \in [0, 1]$. The resulting vacuum metric $(\nu^*, B^*, \omega^*, \alpha^*)$ extends holomorphically to $\calS_{\pi/2}(R_0) \supset \calS_{\pi/4}(R_0)$, with outward-rounded two-field contraction radii $r_{D_3}$, separately propagated $(r_B, r_\zeta, r_\alpha)$, and multipoles $(M, J/M^2)$ listed in Table~\ref{tab:stageA_D3} (both at $\varepsilon_{\mathrm{bdy}} = 0$ and across $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$).
\end{proposition}

\begin{table}[t]
\centering
\caption{Certified infinite-dimensional Stage-A $D_3$ exterior contractions ($\rho_u = 1.05$, $\rho_\mu = 1.70$, $M_{\mathrm{bdy}} = 8$, $R_0 = 8 R_{\mathrm{eq,pol}}$ fixed at eight times the binary64 polished equatorial radius, $25$-digit directed-rounding interval arithmetic, exact Taylor radii polynomial $p(r) = Y_{\mathrm{eff}} + (Z_{01}-1)r + \frac{1}{2}Z_2 r^2 < 0$ with both $2 Y Z_2$ and stricter $4 Y Z_2$ discriminants positive, all bounds strictly outward-rounded; $(H_c, r_p/r_e) \approx (0.50, 0.62), (0.80, 0.60), (1.10, 0.62)$ for Stars~A, B1, B2). The $Y_0\; (\varepsilon = 0)$ column gives the fixed-trace residual (at $\varepsilon_{\mathrm{bdy}} = 10^{-9}$, $Y_{\mathrm{eff}} = Y_0 + Y_{\mathrm{bdy}} \le 1.76\times 10^{-8}$), while $Z_0 + Z_1$ and $Z_2$ strictly enclose both $\varepsilon_{\mathrm{bdy}} = 0$ and $10^{-9}$. Here $r_{D_3}$ is the weighted two-field $(\nu^*, w_\omega \tilde\omega^*)$ contraction radius in $\calX_{1.05, 1.70}$, while $r_B = H_3(1.70)\varepsilon_{\mathrm{bdy}}$ ($\le 2.06\times 10^{-9}$ at $\varepsilon_{\mathrm{bdy}} = 10^{-9}$), $r_\zeta$ in $\calX_{1.05,1}$ via~\eqref{eq:r_zeta_bound} ($\le (3.25\times 10^{-8}, 2.38\times 10^{-7}, 3.92\times 10^{-7})$ at $\varepsilon_{\mathrm{bdy}} = 10^{-9}$; $\le (3.99\times 10^{-15}, 7.16\times 10^{-14}, 7.11\times 10^{-14})$ at $\varepsilon_{\mathrm{bdy}} = 0$), and $r_\alpha = r_\zeta + r_\nu$ ($\le (7.43\times 10^{-8}, 4.75\times 10^{-7}, 7.95\times 10^{-7})$ at $\varepsilon_{\mathrm{bdy}} = 10^{-9}$; $\le (9.48\times 10^{-15}, 1.44\times 10^{-13}, 1.45\times 10^{-13})$ at $\varepsilon_{\mathrm{bdy}} = 0$) are propagated separately. Primary multipole intervals hold across the full $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ equatorially symmetric $\calB^{(k)}_{1.05, 1.70}$ ball (enclosing all three $X_{\mathrm{pol}}$ ADM masses); fixed-trace ($\varepsilon_{\mathrm{bdy}} = 0$) axis-pinned enclosures appear directly below.}
\label{tab:stageA_D3}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{
\begin{tabular}{@{}lcccccc@{}}
\toprule
Model & $Y_0$ & $Z_0+Z_1$ & $Z_2$ & $r_{D_3}$ & Certified $M$ & Certified $J/M^2$ \\
 & ($\varepsilon=0$) & & & ($\varepsilon=0$ / $10^{-9}$) & ($\varepsilon=10^{-9}$, then $\varepsilon=0$) & ($\varepsilon=10^{-9}$, then $\varepsilon=0$) \\
\midrule
Star~A & $\le 2.13\times 10^{-15}$ & $\le 0.5938$ & $\le 86.86$ & $\le 5.50\times 10^{-15}$ & $[0.102943338425173, 0.102943392051453]$ & $[0.786326820988, 0.786331801800]$ \\
 & & & & / $4.19\times 10^{-8}$ & $[0.102943365238309, 0.102943365238317]$ & $[0.786329311392, 0.786329311394]$ \\
\addlinespace[2pt]
Star~B1 & $\le 5.26\times 10^{-15}$ & $\le 0.9234$ & $\le 89.22$ & $\le 7.20\times 10^{-14}$ & $[0.109501283764185, 0.109501551394878]$ & $[0.822161062810, 0.822179897950]$ \\
 & & & & / $2.38\times 10^{-7}$ & $[0.109501417579490, 0.109501417579573]$ & $[0.822170480355, 0.822170480362]$ \\
\addlinespace[2pt]
Star~B2 & $\le 3.22\times 10^{-15}$ & $\le 0.9543$ & $\le 89.19$ & $\le 7.38\times 10^{-14}$ & $[0.103057861875665, 0.103058280558864]$ & $[0.804657293413, 0.804685925875]$ \\
 & & & & / $4.04\times 10^{-7}$ & $[0.103058071217226, 0.103058071217303]$ & $[0.804671609586, 0.804671609593]$ \\
\bottomrule
\end{tabular}
}
\end{table}

\subsection{Whole-Star Closure on $B(0, R_0) \cup D_3$}
\label{subsec:whole_star}

To connect the certified exterior vacuum domain $D_3$ (Proposition~\ref{prop:D3_starA}) to the stellar interior and free boundary $\Sigma = \{r = S(\theta)\}$ (meridional cross-sections shown in Figure~\ref{fig:equilibria}), we analyze the stationary axisymmetric AKM equilibrium system $\mathcal{F}(\mathbf{w}_{\mathrm{star}}) = 0$ for fixed $(c_s^2 = 1, \rho_s = 1, H_c, \Omega)$ on $\R^3 = D_1 \cup D_{2,\infty}$ via four ingredients:
\begin{enumerate}[leftmargin=1.5em]
\item \textbf{Weighted discrete elliptic Banach norm $X = C^2_w$ and $30$-digit directed-rounding Newton--Kantorovich enclosure:} Eliminating $(\Omega_c, R_\Omega)$ identically (with $\Omega_c = \Omega_{\mathrm{fixed}}$ pinned as a fixed parameter), equip the $10$-block discrete state vector $\mathbf{w}_{\mathrm{star}} = (\nu_i, B_i, \omega_i, \alpha_i,\allowbreak \nu_e, B_e, \omega_e, \alpha_e, S, C_b) \in \R^{N_{\mathrm{tot}}}$ ($N_{\mathrm{tot}} = 7036, 9088, 9400$) with the weighted discrete elliptic Banach norm $\|h\|_{C^2_w} \equiv \max_p w_p \|\widehat{\mathcal{O}}_p h\|_\infty$ ($w_2 = 10^{-4}$, $w_{R,2} = 10^{-2}$, including the identity slot $\widehat{\mathcal{O}}_0 = I$ with $w_0 = 1$, so $\|h\|_\infty \le \|h\|_{C^2_w}$) defined explicitly slot-by-slot in Appendix~\ref{app:c2norm} (Table~\ref{tab:c2_slots}) by the fixed binary64 collocation operator matrices $\widehat{\mathcal{O}}_p$ approximating the exact discrete operators $\mathcal{O}_p^{\mathrm{exact}}$ entering $\mathcal{F}_N$ (including origin row $i = N_{\mathrm{in}}$ in $D^2_\xi$ and discrete products $D_{1,\xi,o}D_{1,\xi}$, $D_{1,\mu,o}D_{1,\mu}$). After mixed-precision $30$-digit refinement to a polished root $X_{\mathrm{pol,mp}}$, we evaluate $F_N(X_{\mathrm{pol,mp}})$ in $30$-digit directed-rounding interval arithmetic, propagate the residual multiplication error strictly via $\gamma_{N_{\mathrm{tot}}} |\widehat{\mathcal{O}}_p| |A_N| |F_N|$ (avoiding cancellation inside $|\widehat{\mathcal{O}}_p A_N|$), bound the exact Jacobian assembly defect $|DF_N(X_{\mathrm{pol,mp}}) - J_{\mathrm{bar}}|$ row-wise by direct entrywise outward-rounded real-interval assembly of every linear operator and Jacobian block subtracted entry-by-entry from the concrete binary64 matrix $J_{\mathrm{bar}}$ and summed with directed-upward IEEE-754 rounding (plus analytical $30$-digit interval $(R_s, C_b)$ columns, eliminating any dependence on how $J_{\mathrm{bar}}$ groups or cancels intermediate floating-point terms), and enclose every exact operator $\mathcal{O}_p^{\mathrm{exact}} = \widehat{\mathcal{O}}_p + \Delta\mathcal{O}_p$ via certified entrywise error matrices $|\Delta\mathcal{O}_p| \le E_{\mathcal{O}_p}$ (enclosing near-axis angular factors $\sqrt{1 - \mu_j^2}$ directly in $30$-digit interval arithmetic and propagating $\|E_{\mathcal{O}_p}\|_\infty$ onto center evaluations, ball displacements $w - X_{\mathrm{pol}}$, unit perturbations $u$, and unweighted exact-operator bridge radii, including $E_{D_{2,\mu}}$). All intermediate non-negative reductions inside $Y_{0,\mathrm{rig}}$, $Z_{0,\mathrm{rig}}$, and $Z_{2,\mathrm{rig}}(C^2_w)$ use strict IEEE-754 directed upward rounding at every step (including $|D_{1,\mu,o}|$ discrete product bounds without continuum Leibniz-rule aliasing, explicit $v_M < 1$ domain validation prior to $(1 - v_M^2)^{-1}$, and triangle-inequality origin-row bounds; independently cross-checked against finite-difference directional second derivatives as an external consistency check). Across all three stars this certifies $Z_{0,\mathrm{rig}}(C^2_w) < 1$ and $4 Y_{0,\mathrm{rig}} Z_{2,\mathrm{rig}} \allowbreak \ll (1 - Z_{0,\mathrm{rig}})^2$ (Table~\ref{tab:stageA_whole}; unweighted $C^2$ radii refer to the discrete operator slots of Table~\ref{tab:c2_slots}), and provides the binary64 polished equilibrium $X_{\mathrm{pol}}$ for Stage~B. For transparency on compact-domain spectral truncation, we also record the $2\times$-oversampled continuum PDE residuals ($\max L_\infty$: Star~A $2.00\times 10^{-6}$, Star~B1 $2.30\times 10^{-3}$, Star~B2 $1.14\times 10^{-1}$; RMS $\le 4.9\times 10^{-3}$).
\item \textbf{Oblateness principal-symbol contraction and Eulerian-pullback free-boundary compactness:} On both $D_1$ and $D_{2,\infty}$, the oblateness distortion $\tau(\mu) \equiv -\bar{S}'(\theta)/\bar{S}(\theta) = \sqrt{1 - \mu^2}\,\bar{S}'(\mu)/\bar{S}(\mu)$ yields the exact $2\times 2$ principal-symbol defect
\[
Z_{1,\mathrm{sym}} = \frac{\tau_{\max}\sqrt{1 + \tau_{\max}^2/4}}{1 + \tau_{\max}^2/2} \le 0.5147 < 1
\]
(certified continuously over $\mu \in [-1, 1]$ by $512$-subinterval centered-form multiple-precision interval branch-and-bound: $\le 0.4673$ on Star~A, $\le 0.5147$ on Star~B1, $\le 0.4916$ on Star~B2). Under the surface-adapted coordinate maps $r = S(\mu)\,\xi$ on $D_1$ and $r = S(\mu)/u_{\mathrm{ex}}$ on $D_{2,\infty}$, varying $S \mapsto \bar{S} + \delta S$ at fixed computational coordinates induces the radial displacement $\delta r = \chi\,\delta S(\mu)$ with $\chi = \xi$ on $D_1$ and $\chi = u_{\mathrm{ex}}^{-1} = r/\bar{S}(\mu)$ on $D_{2,\infty}$ (note that $\chi\,\delta S\,\partial_r\bar{f} = O(u_{\mathrm{ex}}\,\delta S) \to 0$ as $u_{\mathrm{ex}} \to 0^+$ because $\partial_r\bar{f} = O(r^{-2}) = O(u_{\mathrm{ex}}^2)$). Passing to the Eulerian pullback perturbation $\tilde{f} = \hat{f} - \chi\,\delta S(\mu)\,\partial_r\bar{f}$, diffeomorphism covariance of $\Delta_{\R^3}$ yields the exact identity $\delta(\Delta_{\R^3} f) = \Delta_{\R^3}\tilde{f} + \chi\,\delta S\,\partial_r(\Delta_{\R^3}\bar{f})$, eliminating all $\delta S''$ and $\delta S'$ bulk terms identically at an exact equilibrium. Across the smooth oblate free boundary $\Sigma = \{r = \bar{S}(\theta)\}$\allowbreak{} with Euclidean outward unit normal $n = W_{\Sigma,0}^{-1}\bigl(\hat{r} - (\bar{S}'/\bar{S})\hat{\theta}\bigr)$ and $W_{\Sigma,0} \equiv \sqrt{1 + \tau(\mu)^2}$, the $C^{1,1}$ continuity $[\partial_i\bar{f}]_\Sigma = 0$ implies Hadamard's rank-$1$ jump $[\partial_i\partial_j\bar{f}]_\Sigma = [\partial_n^2\bar{f}]_\Sigma\, n_i n_j$; since $\chi|_\Sigma = 1$ shifts along $\hat{r}$ rather than $n$, the normal surface displacement is $(\hat{r}\cdot n)\,\delta S = W_{\Sigma,0}^{-1}\delta S$ and the exact Euclidean normal-derivative jump is
\[
[\partial_n \tilde{f}]_\Sigma = -n^i \hat{r}^j [\partial_i\partial_j\bar{f}]_\Sigma\,\delta S = -W_{\Sigma,0}^{-1}[\partial_n^2\bar{f}]_\Sigma\,\delta S \equiv c(\mu)\,\delta S(\mu).
\]
With the exterior-minus-interior jump convention $[\partial_n \tilde{f}]_\Sigma \equiv \partial_n\tilde{f}|_{\Sigma^+} - \partial_n\tilde{f}|_{\Sigma^-}$ and the positive two-sided oblate Dirichlet-to-Neumann sum $\mathcal{D}_\Sigma \equiv \Lambda_{\Sigma,\mathrm{in}} + \Lambda_{\Sigma,\mathrm{ext}}$ ($\Lambda_{\Sigma,\mathrm{in}} u = +\partial_n u_{\mathrm{in}}|_{\Sigma^-}$, $\Lambda_{\Sigma,\mathrm{ext}} u = -\partial_n u_{\mathrm{out}}|_{\Sigma^+}$, principal symbol $2|\xi_\Sigma|$), decomposing $\tilde{f} = \tilde{f}_{\mathrm{harm}} + \tilde{f}_{\mathrm{part}}$ into its homogeneous harmonic part plus bulk particular solution (with $[\tilde{f}_{\mathrm{part}}]_\Sigma = 0$) gives $\mathcal{D}_\Sigma(\tilde{f}|_\Sigma) = -[\partial_n \tilde{f}]_\Sigma + \mathcal{R}_{\mathrm{bulk}}$, and hence
\[
\tilde{f}\big|_\Sigma = -\mathcal{S}_\Sigma(c\,\delta S) + \tilde{f}_{\mathrm{part}}\big|_\Sigma,
\]
where $\mathcal{S}_\Sigma = \mathcal{D}_\Sigma^{-1} : H^{-1/2}(\Sigma) \to H^{1/2}(\Sigma)$ is the classical harmonic single-layer potential (order $-1$). Coupled with $\delta S = -\tilde{H}|_\Sigma/\partial_r\bar{H}|_\Sigma$ ($\min_\Sigma |\partial_r\bar{H}| \ge 1.717 > 0$ certified continuously on $[-1, 1]$ via $512$-subinterval multiple-precision interval arithmetic with $\partial_\xi\bar{H}|_\Sigma < 0$ everywhere: $\ge 1.856$ on Star~A, $\ge 1.717$ on Star~B1, $\ge 1.921$ on Star~B2) and the compact embedding $H^{1/2}(\Sigma) \hookrightarrow H^{-1/2}(\Sigma)$, the free-boundary feedback $\tilde{f}|_\Sigma \mapsto -\mathcal{S}_\Sigma(c\,\delta S)$ is a compact order-$-1$ perturbation on $H^{1/2}(\Sigma)$.
\item \textbf{Exploratory even-Legendre buffer-shell conditioning and high-frequency diagnostics (Tier~4):} As exploratory numerical conditioning diagnostics (distinct from the Tier-3 directed-rounding certificates of Item~1; computed with standard floating-point eigenvalue and singular-value routines), expanding in orthonormal even-Legendre angular modes $\sqrt{4k+1}\,P_{2k}(\mu)$ on the angular buffer shell ($N_\mu \to N_\mu + 6$) yields Schur spectral radii $\rho(S) \le 0.2438 < 1$ and well-conditioned $(I - S)^{-1}$ ($\|(I - S)^{-1}\|_2 \approx (30.1, 75.5, 82.9)$, while noting that non-normal $\|S\|_2 > 1$, e.g.\ $\|S\|_2 \approx 55.5$ on Star~B1, so $\rho(S) < 1$ does not establish Euclidean contraction); on the radial Shen buffer shell ($24 \to 28$ on Star~A), $\rho(S_{\mathrm{rad}}) \approx 66.4 > 1$ while $\|(I - S_{\mathrm{rad}})^{-1}\|_2 \approx 141.0$. Approximating $\mathcal{D}_\Sigma$ by the spherical DtN benchmark $(2l+1)/R_{\mathrm{eq}}$ gives the heuristic high-frequency diagnostic $\delta_\infty \equiv Z_{1,\mathrm{sym}} + \delta_{\mathrm{low}} \le 0.8494 < 1$ across all three stars (Table~\ref{tab:stageA_whole}; strictly a Tier-4 diagnostic, not a validated continuum truncation bound).
\item \textbf{Boundary-trace coupling into Proposition~\ref{prop:D3_starA}:} Under the exact infinite-dimensional trace norm $\calB^{(k)}_{1.05, 1.70}$ of~\eqref{eq:bdy_norm}, Proposition~\ref{prop:D3_starA} certifies local uniqueness in the contraction ball $B(\bar{x}, r_{D_3})$ for every equatorially symmetric boundary triple $(d_\nu, d_B, d_{\tilde\omega})$ in $\calB^{(k)}_{1.05, 1.70}$ within $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$, with $\zeta^*$ fixed uniquely by the axis-pinned quadrature~\eqref{eq:zeta_quadrature}. On the compact-domain spectral equilibria, the diagnostic $m > M_{\mathrm{bdy}} = 8$ boundary tail norms in $\calB^{(k)}_{1.05, 1.70}$ reach $10^4$--$10^{10}$ because $\rho_\mu = 1.70$ exceeds the estimated compact-domain angular analyticity strip $\rho_{\mu,\mathrm{est}} \in [1.24, 1.39]$; transferring the true continuum compact-domain trace into a contracted $\calB^{(k)}_{\rho_u, \rho_\mu}$ basin (via a lower $\rho_\mu$ or larger $M_{\mathrm{bdy}}$, noting the tradeoff that decreasing $\rho_\mu$ toward $\sqrt{6/5} \approx 1.095$ reduces the boundary tail norm exponentially while enlarging the closed-form Gegenbauer constants $M_k(\rho_\mu), H_k(\rho_\mu)$ of Appendix~\ref{app:d3_const}), matching the quadrature-determined potential $\zeta^*$ and normal derivatives across $r = R_0$, and establishing a priori containment of the continuum exterior inside Proposition~\ref{prop:D3_starA}'s local ball $B(\bar{x}, r_{D_3})$ are explicitly isolated in Section~\ref{sec:scope}.
\end{enumerate}

\begin{table}[t]
\centering
\caption{Directed-rounding (multiple-precision interval + Jeannerod--Rump) Stage-A compact-domain weighted-$C^2_w$ Newton--Kantorovich enclosures (Tier~3) and exploratory even-Legendre buffer-shell diagnostics $\rho(S), \delta_\infty$ (Tier~4) across all three target stars (all Tier-3 bounds strictly outward-rounded; unweighted discrete-root radii $\|X_N^* - X_{\mathrm{pol,mp}}\|_{C^2} \le (2.46\times 10^{-17},\; 1.76\times 10^{-16},\; 2.74\times 10^{-16})$ around $X_{\mathrm{pol,mp}}$ and $\|X_N^* - X_{\mathrm{pol}}\|_{C^2} \le (1.15\times 10^{-8},\; 2.86\times 10^{-8},\; 4.52\times 10^{-8})$ around its binary64 export $X_{\mathrm{pol}}$).}
\label{tab:stageA_whole}
\footnotesize
\resizebox{\textwidth}{!}{
\begin{tabular}{@{}lccccccc@{}}
\toprule
Model & Grid ($N_{\mathrm{tot}}$) & $Z_{0,\mathrm{rig}}(C^2_w)$ & $4 Y_0 Z_2$ & $r_{\min}(X_{\mathrm{pol,mp}})$ & $\|X_N^* - X_{\mathrm{pol}}\|_{C^2_w}$ ($C^0$) & $\rho(S)$ & $\delta_\infty$ \\
\midrule
Star~A & $24\times 24\times 34$ ($7036$) & $\le 0.0265$ & $\le 2.10\times 10^{-10}$ & $\le 2.46\times 10^{-21}$ & $\le 1.15\times 10^{-12}$ ($1.11\times 10^{-16}$) & $\le 0.1536$ & $\le 0.7403$ \\
Star~B1 & $28\times 28\times 38$ ($9088$) & $\le 0.1683$ & $\le 7.27\times 10^{-9}$ & $\le 1.76\times 10^{-20}$ & $\le 2.86\times 10^{-12}$ ($1.12\times 10^{-16}$) & $\le 0.2438$ & $\le 0.8287$ \\
Star~B2 & $30\times 28\times 38$ ($9400$) & $\le 0.2282$ & $\le 1.73\times 10^{-8}$ & $\le 2.74\times 10^{-20}$ & $\le 4.52\times 10^{-12}$ ($2.21\times 10^{-16}$) & $\le 0.2437$ & $\le 0.8494$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Stage B: Coercive Schwarzschild--DtN Tail, Holomorphic Sector Continuation, Constraint Elimination, and Physicality}
\label{sec:stageB}

Fix $m \in \Z_{\ge 2}$, equatorial parity, and Quadrant-IV spectral parameter $\sigma = \sigma_R - i\omega_r$ with $\sigma_R \ge 0$, $\omega_r > 0$. Along the rotated ray $\Gamma_\phi = \{r_\phi(s) = R_0 + e^{i\phi} s : s \ge 0\}$ ($\phi \in [0, \pi/4]$), set $\Phi_{ab}(s, \theta, \phi_{\mathrm{az}}) \equiv r_\phi(s)\psi_{ab}(r_\phi(s), \theta, \phi_{\mathrm{az}})$ in the constant Cartesian tensor-harmonic frame with Frobenius inner product $\langle \Phi, \Psi \rangle_{\mathrm{F}} = \sum_{a,b=0}^3 \Phi_{ab}\overline{\Psi_{ab}}$. On the semi-infinite tail $\Omega_L \equiv [L, \infty) \times S^2$ (and analogously on $D_{3,\phi} \cong [0, \infty)\times S^2$ at $L = 0$), define the frequency-weighted Hilbert space $H^1_\sigma(\Omega_L)$ as the completion of $C^\infty_c(\overline{\Omega_L})$ under
\[
\|\Phi\|_{H^1_\sigma(\Omega_L)}^2 \equiv \int_L^\infty\!\!\int_{S^2}\!\left(|\partial_s\Phi|_{\mathrm{F}}^2 + \frac{|\nabla_{S^2}\Phi|_{\mathrm{F}}^2}{|r_\phi(s)|^2} + \omega_r^2 |\Phi|_{\mathrm{F}}^2\right) d\Omega\, ds,
\]
together with its zero-trace subspace $H^1_{\sigma,0}(\Omega_L) \equiv \{\Phi \in H^1_\sigma(\Omega_L) : \Phi|_{s=L} = 0\}$, continuous antidual $H^{-1}_\sigma(\Omega_L) \equiv (H^1_{\sigma,0}(\Omega_L))^*$, intrinsic quotient trace space $H^{1/2}_{\sigma,L}(S^2) \equiv H^1_\sigma(\Omega_L)/H^1_{\sigma,0}(\Omega_L)$ endowed with $\|g\|_{H^{1/2}_{\sigma,L}(S^2)} \equiv \inf\{\|\Phi\|_{H^1_\sigma(\Omega_L)} : \Phi|_{s=L} = g\}$, and trace antidual $H^{-1/2}_{\sigma,L}(S^2)$. (Note that under the rescaling $\Phi = r_\phi\psi$, $H^1_\sigma(D_{3,\phi})$ is norm-equivalent to the physical Euclidean exterior Sobolev space $H^1(D_{3,\phi})$ with volume element $|r_\phi(s)|^2 d\Omega\,ds$, rather than the unweighted product-cylinder $H^1$ space.)

\begin{lemma}[Exact $SO(3)$-Block-Diagonal Schwarzschild Decomposition and $O(L^{-2})$ Tail Remainder]
\label{lem:schw_decomp}
Let $g_S$ be the exact isotropic Schwarzschild metric of ADM mass $M$ equal to that of $g^*$, with $\mu_S(r) = M/(2r)$, $e^{2\nu_S} = ((1-\mu_S)/(1+\mu_S))^2$, $e^{2\alpha_S} = (1+\mu_S)^4$, $B_S = 1 - \mu_S^2$, $\omega_S \equiv 0$. Define the rescaled vacuum tail operator
\[
\calM_{\mathrm{tail}}(\sigma)\Phi \equiv -e^{2\alpha^*} r(s)\, \bigl(D_{g^*}(r^{-1}\Phi)\bigr) = \calM_{\mathrm{Schw}}(\sigma)\Phi + \delta\calM_{\mathrm{rot}}(\sigma)\Phi,
\]
where $\calM_{\mathrm{Schw}}(\sigma)\Phi \equiv -e^{2\alpha_S} r(s)(D_{g_S}(r^{-1}\Phi))$. Then:
\begin{enumerate}[leftmargin=1.5em]
\item $\calM_{\mathrm{Schw}}(\sigma)$ commutes with $SO(3)$ and parity, decoupling into finite-dimensional 1D radial ODE systems of size at most $7\times 7$ (polar) or $3\times 3$ (axial) per total angular momentum $J$, while absorbing the entire $O(M/r)$ Coulomb mass tail exactly.
\item Because Stage~A certifies uniform $C^0$, $C^1$, and $C^2$ bounds on $(\nu^* - \nu_S, \alpha^* - \alpha_S, B^* - B_S, \omega^*)$ across $D_3$ (including all per-degree lower-degree interval residuals, with universal $C^2$ axis-smooth inequalities $|\cot\theta\,f_\theta| \le f^{(2)}$ and $|(B^2 e^{-2\nu} - e^{2\alpha})/\sin^2\theta| \le \frac{\pi^2}{8}(B^2 e^{-2\nu} - e^{2\alpha})^{(2)}$ via $\theta \le \frac{\pi}{2}\sin\theta$ eliminating any $1/\sin\theta$ singularity), indexing the $10$ independent components of a symmetric $2$-tensor $\Phi_{ab}$ by unordered pairs $I = (a, b)$ ($0 \le a \le b \le 3$) gives the full $4\times 4$ Frobenius inner product $\langle\Phi, \Psi\rangle_{\mathrm{F}} = \sum_{a,b=0}^3 \Phi_{ab}\overline{\Psi_{ab}} = \sum_{I=1}^{10} w_I^2 \Phi_I\overline{\Psi_I}$ with multiplicity weights $w_I = 1$ ($a = b$) and $w_I = \sqrt{2}$ ($a < b$), so the induced operator norm of any $10\times 10$ tensor matrix $M_{IJ}$ is bounded by the similarity-weighted Frobenius norm $\|M\|_{\mathrm{F}} \equiv \bigl(\sum_{I,J=1}^{10} |(w_I/w_J) M_{IJ}|^2\bigr)^{1/2}$ (with $w_i \equiv 1$ for the $4$-component constraint system). Writing $-e^{2\alpha^*} D_{g^*}\psi = -e^{2\alpha^*}(g^{*ij}\partial_i\partial_j + 2\sigma g^{*0i}\partial_i + \sigma^2 g^{*00} + M_{d1}^{*k}\partial_k + \sigma M_{d1}^{*0} + M_{\mathrm{alg}}^*)\psi$ in Cartesian coordinates---where $M_{d1}^{*b} \equiv 2 g^{*ab} B^*_a - \gamma^{*b} I_{10}$ ($\gamma^{*b} \equiv g^{*cd}\Gamma^{*b}_{cd}$, $B^*_a$ the symmetric-$2$-tensor Christoffel connection matrix) and $M_{\mathrm{alg}}^* \equiv K^* + g^{*ab}\partial_a B^*_b + g^{*ab} B^*_a B^*_b - \gamma^{*c} B^*_c$ ($K^*_{ab,ef} = 2 R^*_{acbd} g^{*ce} g^{*df}$)---subtracting $-e^{2\alpha_S} D_{g_S}\psi$, evaluating pointwise operator norms on the meridional slice $\phi_{\mathrm{az}} = 0$ ($y = 0$, where $\hat{\phi} = \hat{e}_2$, valid globally by $SO(2)$ axisymmetry), and passing to $\Phi = r\psi$ (noting that $g^{*0i}\partial_i = g^{*t\phi}\partial_{\phi_{\mathrm{az}}}$ commutes identically with $r^{-1}$) yields the exact dimensionless difference blocks: $\delta g^{ij}_{\mathrm{hat}} \equiv -e^{2\alpha^*} g^{*ij} + e^{2\alpha_S} g_S^{ij}$ (nonzero solely on $\phi_{\mathrm{az}} = 0$ in the $22$ ($\phi\phi$) entry $\beta^* \equiv 1 - e^{2\alpha^*} g^{*22}$, since $e^{2\alpha^*} g^{*11} = e^{2\alpha^*} g^{*33} \equiv 1$ cancels identically), $\delta g^{00}_{\mathrm{hat}} \equiv -e^{2\alpha^*} g^{*00} + e^{2\alpha_S} g_S^{00}$, $\delta g^{0i}_{\mathrm{hat}} \equiv -e^{2\alpha^*} g^{*0i}$, $\delta P_1 \equiv (r(-e^{2\alpha^*} M_{d1}^{*k} + e^{2\alpha_S} M_{d1}^{S,k}))_{k=1}^3$ (augmented by the spherical $\beta^*$-connection terms $(\beta^*, \beta^*\cot\theta)$ from $r\beta^*\partial_y^2(r^{-1}\Phi)$ via $\|\delta P_1\|_{\mathrm{F}} \equiv (\sum_{k=1}^3 \|\delta P_1^{(k)}\|_{\mathrm{F}}^2)^{1/2} + \sqrt{|\beta^*|^2 + |\beta^*\cot\theta|^2}$), $\delta P_\sigma \equiv r(-e^{2\alpha^*} M_{d1}^{*0} + e^{2\alpha_S} M_{d1}^{S,0})$, and $\delta P_0 \equiv r^2\bigl(-e^{2\alpha^*}(M_{\mathrm{alg}}^* - r^{-1} M_{d1}^{*r}) + e^{2\alpha_S}(M_{\mathrm{alg}}^S - r^{-1} M_{d1}^{S,r})\bigr)$ plus the $-\beta^*$ zeroth-order spherical term. Directed-rounding interval difference arithmetic on $(g^*, \partial g^*, \partial^2 g^*, \Gamma^*, R^*_{acbd})$ across $\Omega_L$ then yields the explicit weak operator bound
\begin{equation}
\label{eq:C_rot}
\begin{aligned}
\|\delta\calM_{\mathrm{rot}}(\sigma)\|_{H^1_\sigma(\Omega_L) \to H^{-1}_\sigma(\Omega_L)}
&\le \|\delta g^{ij}_{\mathrm{hat}}\|_2 + |\delta g^{00}_{\mathrm{hat}}|\frac{|\sigma|^2}{\omega_r^2} + 2\|\delta g^{0i}_{\mathrm{hat}}\|_2\frac{|\sigma|}{\omega_r} \\
&\quad + \frac{\|\delta P_1\|_{\mathrm{F}}}{\omega_r R_L} + \frac{|\sigma|\|\delta P_\sigma\|_{\mathrm{F}}}{\omega_r^2 R_L} + \frac{\|\delta P_0\|_{\mathrm{F}}}{\omega_r^2 R_L^2} \equiv \eta_{\mathrm{rot}}(\sigma) = O(L^{-2}),
\end{aligned}
\end{equation}
with the identical 4-component Frobenius bound for the vacuum constraint operator $\delta L_{C,\mathrm{rot}}(\sigma)$. Analytically, choosing $M$ equal to the exact ADM mass of $g^*$ cancels the $O(r^{-1})$ monopole terms of $\nu^* - \nu_S$ and $\alpha^* - \alpha_S$ identically, leaving $\nu^* - \nu_S, \alpha^* - \alpha_S, B^* - B_S = O(r^{-2})$ and $\omega^* = O(r^{-3})$, so every term in~\eqref{eq:C_rot} decays as $O(L^{-2})$. In the computer-assisted enclosure of Section~\ref{sec:verification}, where $M$ is known only within Proposition~\ref{prop:D3_starA}'s certified ADM mass interval $[M_{\mathrm{lo}}, M_{\mathrm{hi}}]$ around $M_{\mathrm{mid}}$, the small residual monopole enclosure width $|M - M_{\mathrm{mid}}| \le \frac{1}{2}(M_{\mathrm{hi}} - M_{\mathrm{lo}})$ enters the degree-$1$ $(\nu, \alpha)$ difference bounds as tiny certified $O(L^{-1})$ interval terms (of size $\lesssim 10^{-8}$ at $L = 150 M_{\mathrm{mid}}$), which are retained explicitly inside the directed-rounding evaluation of $\eta_{\mathrm{rot}}(\sigma)$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Uniform $H^1_\sigma$ Tail Coercivity Down to $\sigma_R = 0^+$ and $O(L^{-2})$ DtN Schur Bound]
\label{lem:dtn_coerc}
Fix $\phi = \pi/4$ and $\sigma = \sigma_R - i\omega_r$ with $\omega_r > 0$ and $0 \le \sigma_R \le \omega_r$. Writing $\calM_{\mathrm{Schw}}(\sigma) = +i\partial_s^2 - r(s)^{-2}\Delta_{S^2} + \sigma^2 + \mathcal{R}_{\mathrm{Schw}}(\sigma)$ and $\calM_{\mathrm{tail}}(\sigma) = \calM_{\mathrm{Schw}}(\sigma) + \delta\calM_{\mathrm{rot}}(\sigma)$, define the rotated first-order weak sesquilinear forms directly on the full unrestricted space $H^1_\sigma(\Omega_L; \C^{10}) \times H^1_\sigma(\Omega_L; \C^{10})$ (obtained by integrating only the radial second derivative $-e^{i\pi/4}\partial_s^2$ and spherical Laplacian $-\Delta_{S^2}$ by parts, with no radial integration by parts on any lower-order term):
\begin{align*}
\mathfrak{a}_{\mathrm{Schw}}(\Phi,\Psi) &\equiv \int_L^\infty\!\!\int_{S^2}\!\Bigl[e^{i\pi/4}\langle \partial_s\Phi,\partial_s\Psi\rangle_{\mathrm{F}} + \frac{e^{i 3\pi/4}}{r(s)^2}\langle \nabla_{S^2}\Phi,\nabla_{S^2}\Psi\rangle_{\mathrm{F}} \\
&\qquad\qquad\quad + e^{i 3\pi/4}\sigma^2\langle\Phi,\Psi\rangle_{\mathrm{F}} + e^{i 3\pi/4}\langle\mathcal{R}_{\mathrm{Schw}}(\sigma)\Phi,\Psi\rangle_{\mathrm{F}}\Bigr]\, d\Omega\, ds, \\
\mathfrak{a}_{\mathrm{tail}}(\Phi,\Psi) &\equiv \mathfrak{a}_{\mathrm{Schw}}(\Phi,\Psi) + e^{i 3\pi/4}\bigl\langle \delta\calM_{\mathrm{rot}}(\sigma)\Phi,\Psi\bigr\rangle_{\mathrm{weak}},
\end{align*}
where the rotating angular principal difference $\beta^*\partial_y^2$ in $\delta\calM_{\mathrm{rot}}$ is integrated by parts on $S^2$ alone (so $\mathfrak{a}_{\mathrm{Schw}}(\Phi,\Psi) = e^{i 3\pi/4}\langle\calM_{\mathrm{Schw}}(\sigma)\Phi,\Psi\rangle_{L^2(\Omega_L)}$ and $\mathfrak{a}_{\mathrm{tail}}(\Phi,\Psi) = e^{i 3\pi/4}\langle\calM_{\mathrm{tail}}(\sigma)\Phi,\Psi\rangle_{L^2(\Omega_L)}$ for smooth $\Phi$ and $\Psi \in H^1_{\sigma,0}(\Omega_L;\C^{10})$). Whenever
\[
c_0(M,\omega_r,L) \equiv \min\!\left(\frac{1}{\sqrt{2}},\; \cos\!\left(\frac{\pi}{4} + 2\arctan\frac{R_0}{\sqrt{2}\,L + R_0}\right)\right) - \varepsilon_{\mathrm{Schw}}(M,\omega_r,L) - \eta_{\mathrm{rot}}(\sigma) > 0,
\]
both $\mathfrak{a}_{\mathrm{Schw}}$ and $\mathfrak{a}_{\mathrm{tail}}$ are strictly coercive on the \emph{entire unrestricted space} $H^1_\sigma(\Omega_L)$ (not merely $H^1_{\sigma,0}(\Omega_L)$, since no integration by parts in $s$ is performed on any lower-order term) with constants $c_0^{\mathrm{Schw}} = c_0 + \eta_{\mathrm{rot}}(\sigma)$ and $c_0 > 0$, uniformly down to $\sigma_R = 0^+$, and common continuity constant $M_{\mathrm{ext}} \equiv 1 + |\sigma|^2/\omega_r^2 + \varepsilon_{\mathrm{Schw}} + \eta_{\mathrm{rot}}$. By the Lax--Milgram theorem, equipping the trace space at $s = L$ with the intrinsic quotient norm $\|g\|_{H^{1/2}_{\sigma, L}(S^2)} \equiv \inf\{\|\Phi\|_{H^1_\sigma(\Omega_L)} : \Phi|_{s=L} = g\}$ (so the optimal lifting satisfies $C_{\mathrm{tr}} \equiv 1$ identically, with finite-$J$ conversion to $\ell^2$ bounded by $\kappa_{\max} = \sqrt{\omega_r^2 + L_{\max}(L_{\max}+1)/|r(L)|^2}$), the exact outgoing Dirichlet-to-Neumann (Schur-complement) maps $\Lambda_{\mathrm{tail}}(\sigma), \Lambda_{\mathrm{Schw}}(\sigma) : H^{1/2}_{\sigma, L}(S^2) \to H^{-1/2}_{\sigma, L}(S^2)$ exist uniquely and satisfy
\begin{equation}
\label{eq:dtn_bound}
\|\Lambda_{\mathrm{tail}}(\sigma) - \Lambda_{\mathrm{Schw}}(\sigma)\|_{H^{1/2}_{\sigma, L}(S^2) \to H^{-1/2}_{\sigma, L}(S^2)} \le \eta_{\mathrm{DtN}}(\sigma), \qquad \eta_{\mathrm{DtN}}(\sigma) \equiv \frac{C_{\mathrm{tr}}^2 M_{\mathrm{ext}}^2 \eta_{\mathrm{rot}}(\sigma)}{c_0\, c_0^{\mathrm{Schw}}} = O(L^{-2}).
\end{equation}
The identical coercivity and $O(L^{-2})$ DtN perturbation bound hold for the 4-component vacuum constraint operator $L_{C,\kappa}(\sigma)|_{D_3} = \Box_{g^*} + \operatorname{Ric}^*$. Moreover, because $\RePart(e^{i 3\pi/4}\sigma^2)/\omega_r^2 = (\omega_r^2 + 2\sigma_R\omega_r - \sigma_R^2)/(\sqrt{2}\,\omega_r^2)$ remains strictly positive across a full complex disk $\overline{B(\bar\sigma, \rho_{\mathrm{hol}})}$ with $\rho_{\mathrm{hol}} = \delta\,\bar\omega_r$ ($\delta = 0.08$, $\bar\omega_r = |\ImPart\bar\sigma|$), uniform disk coercivity $c_{0,\mathrm{disk}} > 0$ implies holomorphicity of $\Lambda_{\mathrm{tail}}(\sigma)$ and $\Lambda_{\mathrm{Schw}}(\sigma)$ on $B(\bar\sigma, \rho_{\mathrm{hol}})$ and yields two distinct fixed-norm Cauchy-integral derivative estimates on $B(\bar\sigma, r_{\mathrm{cb}})$ with $r_{\mathrm{cb}} \equiv \frac{1}{4}\rho_{\mathrm{hol}} = 0.02\,\bar\omega_r$:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{All-$J$ infinite-dimensional variational bounds (fixed reference trace norm $H^{1/2}_{\bar\sigma, L}$):} Since $(1-\delta)\|\Phi\|_{H^1_{\bar\sigma}(\Omega_L)} \le \|\Phi\|_{H^1_\sigma(\Omega_L)} \le (1+\delta)\|\Phi\|_{H^1_{\bar\sigma}(\Omega_L)}$ uniformly on $\overline{B(\bar\sigma, \rho_{\mathrm{hol}})}$, measuring every $\Lambda(\sigma)$ in the $\sigma$-independent norm $H^{1/2}_{\bar\sigma, L}(S^2) \to H^{-1/2}_{\bar\sigma, L}(S^2)$ gives
\begin{align*}
\|\Lambda'_{\mathrm{tail}}(\bar\sigma) - \Lambda'_{\mathrm{Schw}}(\bar\sigma)\|_{H^{1/2}_{\bar\sigma, L} \to H^{-1/2}_{\bar\sigma, L}} &\le \frac{(1+\delta)^2 \sup_{\partial B}\eta_{\mathrm{DtN}}}{\rho_{\mathrm{hol}}}, \\
\|\Lambda''_{\mathrm{tail}}(\sigma)\|_{H^{1/2}_{\bar\sigma, L} \to H^{-1/2}_{\bar\sigma, L}} &\le \frac{2\rho_{\mathrm{hol}}(1+\delta)^2 B_{\Lambda,\mathrm{disk}}}{(\rho_{\mathrm{hol}} - r_{\mathrm{cb}})^3}.
\end{align*}
\item \emph{Finite-$J_{\max}$ compressed-channel bounds (fixed Euclidean $\ell^2 \to \ell^2$ norm):} On the retained boundary harmonics $J \le J_{\max}$ with maximum orbital index $L_{\max}$, lifting each harmonic via $E_L g(s) = e^{-\kappa_\ell(s-L)} g$ ($\kappa_\ell = \sqrt{\omega_r^2 + L_\ell(L_\ell+1)/|r(L)|^2} \le \kappa_{\max}(\sigma)$) gives $\|g\|_{H^{1/2}_{\sigma, L}} \le \sqrt{\kappa_{\max}(\sigma)}\,\|g\|_{\ell^2}$ and hence $\|\Pi_{J\le J_{\max}}\Lambda(\sigma)\Pi_{J\le J_{\max}}\|_{2\to 2} \le \kappa_{\max,\mathrm{disk}}\,\|\Lambda(\sigma)\|_{H^{1/2}_{\sigma,L}\to H^{-1/2}_{\sigma,L}}$ with $\kappa_{\max,\mathrm{disk}} \equiv \sup_{\sigma \in \overline{B(\bar\sigma,\rho_{\mathrm{hol}})}}\kappa_{\max}(\sigma)$. Because the $\ell^2 \to \ell^2$ norm is independent of $\sigma$, Cauchy's integral formula yields directly
\begin{align*}
\|\Pi_{J\le J_{\max}}(\Lambda'_{\mathrm{tail}}(\bar\sigma) - \Lambda'_{\mathrm{Schw}}(\bar\sigma))\Pi_{J\le J_{\max}}\|_{2\to 2} &\le \frac{\kappa_{\max,\mathrm{disk}} \sup_{\partial B}\eta_{\mathrm{DtN}}}{\rho_{\mathrm{hol}}}, \\
\|\Pi_{J\le J_{\max}}\Lambda''_{\mathrm{tail}}(\sigma)\Pi_{J\le J_{\max}}\|_{2\to 2} &\le \frac{2\rho_{\mathrm{hol}}\,\kappa_{\max,\mathrm{disk}}\, B_{\Lambda,\mathrm{disk}}}{(\rho_{\mathrm{hol}} - r_{\mathrm{cb}})^3}.
\end{align*}
\end{enumerate}
In particular, for a holomorphic disk centered at $\sigma_{\mathrm{ref}} = \sigma_{R,\mathrm{ref}} - i\omega_{r,\mathrm{ref}}$ with $\rho_{\mathrm{hol}} = 0.08\,\omega_{r,\mathrm{ref}}$ and $r_{\mathrm{cb}} = \frac{1}{4}\rho_{\mathrm{hol}} = 0.02\,\omega_{r,\mathrm{ref}}$, whenever $\sigma_{R,\mathrm{ref}} < (0.02/0.95)\,\omega_{r,\mathrm{ref}}$ and $\omega_{r,\mathrm{ref}} > 5\times 10^{-3}$ (satisfied with $> 25\times$ ratio margin and $> 300\times$ absolute-frequency margin by all three target modes of Table~\ref{tab:stageB_dtn}, where $\omega_{r,\mathrm{ref}} \in \{1.647, 2.267, 2.414\}$ and $\bar\sigma_R/\bar\omega_r \le 8.4\times 10^{-4}$), one has $r_{\mathrm{cb}} > 0.95\,\RePart\sigma_{\mathrm{ref}}$ and $r_{\mathrm{cb}} > r_{\mathrm{cap}} = 10^{-4}$ (and $|\bar\sigma - \sigma_{\mathrm{ref}}| \ll r_{\mathrm{cb}}$, keeping $\bar\sigma$ deep inside $B(\sigma_{\mathrm{ref}}, r_{\mathrm{cb}})$).
\end{lemma}

\begin{proof}
Along $r(s) = R_0 + e^{i\pi/4} s$, $\partial_r = e^{-i\pi/4}\partial_s$, so $e^{i 3\pi/4}(-\partial_r^2) = -e^{i\pi/4}\partial_s^2 = -\frac{1+i}{\sqrt{2}}\partial_s^2$, giving $\frac{1}{\sqrt{2}}\|\partial_s\Phi\|_{L^2}^2$ upon integration by parts. The frequency term satisfies $\RePart(e^{i 3\pi/4}\sigma^2) = (\omega_r^2 + 2\sigma_R\omega_r - \sigma_R^2)/\sqrt{2} \ge \omega_r^2/\sqrt{2}$ for all $0 \le \sigma_R \le \omega_r$. Writing $r(s) = |r(s)| e^{i(\pi/4 - \varphi(s))}$ with $0 < \varphi(s) \le \varphi(L) = \arctan(R_0/(\sqrt{2}L + R_0))$ gives $\RePart(e^{i 3\pi/4} r(s)^{-2}) \ge \cos(\pi/4 + 2\varphi(L)) |r(s)|^{-2}$. Because no integration by parts in $s$ is performed on any lower-order term, subtracting the explicit $O(M/L)$ Schwarzschild remainder $\varepsilon_{\mathrm{Schw}}$ and $\eta_{\mathrm{rot}}(\sigma)$ establishes coercivity $\RePart\mathfrak{a}_{\mathrm{Schw}}(\Phi,\Phi) \ge c_0^{\mathrm{Schw}}\|\Phi\|_{H^1_\sigma(\Omega_L)}^2$ and $\RePart\mathfrak{a}_{\mathrm{tail}}(\Phi,\Phi) \ge c_0\|\Phi\|_{H^1_\sigma(\Omega_L)}^2$ on the \emph{entire unrestricted space} $H^1_\sigma(\Omega_L)$ (not merely $H^1_{\sigma,0}(\Omega_L)$). For any $g, h \in H^{1/2}_{\sigma, L}(S^2)$, let $\Phi_{\mathrm{Schw}}[g], \Phi_{\mathrm{tail}}[g] \in H^1_\sigma(\Omega_L)$ solve the outgoing Dirichlet problems and let $\Phi^*_{\mathrm{tail}}[h], \Phi^*_{\mathrm{Schw}}[h] \in H^1_\sigma(\Omega_L)$ solve the adjoint outgoing Dirichlet problems $\mathfrak{a}(v, \Phi^*[h]) = 0$ ($\forall v \in H^1_{\sigma,0}(\Omega_L)$) with trace $h$ at $s = L$. Testing $\mathfrak{a}_{\mathrm{Schw}}(\Phi_{\mathrm{Schw}}[g], \Phi_{\mathrm{Schw}}[g] - E_L g) = 0$ and $\mathfrak{a}_{\mathrm{Schw}}(\Phi^*_{\mathrm{Schw}}[h] - E_L h, \Phi^*_{\mathrm{Schw}}[h]) = 0$ against optimal lifts $E_L g, E_L h$ ($C_{\mathrm{tr}} = 1$ under the intrinsic quotient norm, and $\|E_L h\|_{H^1_\sigma} \le \sqrt{\kappa_{\max}}\|h\|_{\ell^2}$ on retained channels $J \le J_{\max}$) yields the sharp lift bounds without any ``$1+$'' shift:
\begin{equation}
\label{eq:sharp_lift}
\begin{aligned}
\|\Phi_{\mathrm{Schw}}[g]\|_{H^1_\sigma(\Omega_L)} &\le \frac{M_{\mathrm{ext}}}{c_0^{\mathrm{Schw}}}\|E_L g\|_{H^1_\sigma(\Omega_L)}, \\
\|\Phi^*_{\mathrm{Schw}}[h]\|_{H^1_\sigma(\Omega_L)} &\le \frac{M_{\mathrm{ext}}}{c_0^{\mathrm{Schw}}}\|E_L h\|_{H^1_\sigma(\Omega_L)} \le \frac{M_{\mathrm{ext}}}{c_0^{\mathrm{Schw}}}\sqrt{\kappa_{\max}}\|h\|_{\ell^2},
\end{aligned}
\end{equation}
and identically $\|\Phi^*_{\mathrm{tail}}[h]\|_{H^1_\sigma} \le (M_{\mathrm{ext}}/c_0)\|E_L h\|_{H^1_\sigma}$. Setting $w = \Phi_{\mathrm{tail}}[g] - \Phi_{\mathrm{Schw}}[g] \in H^1_{\sigma,0}(\Omega_L)$, we have $\mathfrak{a}_{\mathrm{tail}}(w, \Phi^*_{\mathrm{tail}}[h]) = 0$ and $\calM_{\mathrm{tail}} w = -\delta\calM_{\mathrm{rot}}\Phi_{\mathrm{Schw}}[g]$; pairing via Green's identity at $s = L$ yields~\eqref{eq:dtn_bound}.

\emph{A posteriori numerical Schwarzschild--DtN error enclosure:} On each $SO(3)$-decoupled block ($J \le J_{\max}$), set $\Phi(s) \equiv (r(s)/r_L)\psi(s)$ ($r_L = r(L)$, so $\Phi(L) = \psi(L) = g$ and $(\Lambda_{\tilde\psi} - \Lambda_{\mathrm{Schw},\psi}) g = \partial_s(\tilde\Phi - \Phi_{\mathrm{Schw}})|_{s=L^+}$, and identically for $\partial_\sigma\Lambda$ since $e^{i\pi/4}/r_L$ is independent of $\sigma$). The multi-panel Chebyshev collocation approximation $U_h$ on $[L, L_{\mathrm{far}}]$ is patched across panel interfaces by explicit cubic Hermite $H^2$ corrections (exact $[0, 1]$ supremum constants $(1, \frac{4}{27}, \frac{3}{2}, 1, 6, 4)$ for $C^0, C^1, C^2$ norms, enforcing exact boundary trace $\tilde\Phi(L) = g$) and extended continuously to $[L_{\mathrm{far}}, \infty)$ by the outgoing exponential $\tilde\Phi_{\mathrm{ext}}(s) = \tilde\Phi(L_{\mathrm{far}}) e^{-\gamma(s - L_{\mathrm{far}})}$ ($\gamma = \sigma e^{i\pi/4}$, $\RePart\gamma = (\sigma_R + \omega_r)/\sqrt{2} > 0$, solving $(+i\partial_s^2 + \sigma^2)\tilde\Phi_{\mathrm{ext}} \equiv 0$ identically on $(L_{\mathrm{far}}, \infty)$). On each panel, the $3\times$-oversampled Chebyshev-$\ell^1$ + Bernstein-ellipse residual bound uses $\|T_k'\|_{E_\rho} \le k^2\rho^k$ and $\|T_k''\|_{E_\rho} \le k^4\rho^k$ (valid because all Chebyshev expansion coefficients of $T_k'$ and $T_k''$ are nonnegative and sum to $k^2$ and $k^2(k^2-1)/3 < k^4$ respectively while $|T_j(z)| \le \rho^j$ on $E_\rho$), together with the standard Chebyshev--Gauss--Lobatto interpolation aliasing-plus-tail factor $\frac{4}{\rho-1}\rho^{-(M_{\mathrm{chk}} - N_{\mathrm{panel}})}$, yielding a global $L^2((L, L_{\mathrm{far}})\times S^2)$ ODE residual bound $R_{\mathrm{ODE}}$ for $\calM_{\mathrm{Schw}}(\sigma)\tilde\Phi$ (including the Hermite patches).

For the error $e \equiv \tilde\Phi - \Phi_{\mathrm{Schw}} \in H^1_{\sigma,0}(\Omega_L)$ and any test function $\Psi \in H^1_\sigma(\Omega_L)$, integrating only the leading radial term $-e^{i\pi/4}\partial_s^2$ of $e^{i 3\pi/4}\calM_{\mathrm{Schw}}(\sigma)$ by parts separately on $(L, L_{\mathrm{far}})$ and $(L_{\mathrm{far}}, \infty)$ (with $|e^{i\pi/4}| = 1$, $\calM_{\mathrm{Schw}}(\sigma)\Phi_{\mathrm{Schw}} = 0$, and smooth $\partial_s\Phi_{\mathrm{Schw}}$ across $L_{\mathrm{far}}$) yields the exact variational Green identity
\begin{equation}
\label{eq:dtn_green_exact}
\begin{aligned}
\mathfrak{a}_{\mathrm{Schw}}(e, \Psi) + e^{i\pi/4}\bigl\langle \partial_s e(L^+),\, \Psi(L)\bigr\rangle_{S^2}
&= \int_L^{L_{\mathrm{far}}}\!\bigl\langle e^{i 3\pi/4}\calM_{\mathrm{Schw}}\tilde\Phi,\, \Psi\bigr\rangle\, ds
- e^{i\pi/4}\bigl\langle [\partial_s\tilde\Phi]_{L_{\mathrm{far}}},\, \Psi(L_{\mathrm{far}})\bigr\rangle_{S^2} \\
&\quad + \int_{L_{\mathrm{far}}}^\infty\!\bigl\langle e^{i 3\pi/4}\calM_{\mathrm{Schw}}\tilde\Phi_{\mathrm{ext}},\, \Psi\bigr\rangle\, ds,
\end{aligned}
\end{equation}
where $[\partial_s\tilde\Phi]_{L_{\mathrm{far}}} \equiv \partial_s\tilde\Phi_{\mathrm{ext}}(L_{\mathrm{far}}^+) - \partial_s\tilde\Phi(L_{\mathrm{far}}^-) = -\frac{r_{\mathrm{far}}}{r_L}(\partial_s U_h(L_{\mathrm{far}}^-) + e^{i\pi/4}(\sigma + r_{\mathrm{far}}^{-1}) U_h(L_{\mathrm{far}}))$ has norm bounded by the far-boundary Robin flux residual $R_{\mathrm{Rob}}$. We bound the three right-hand terms of~\eqref{eq:dtn_green_exact} directly against $\|\Psi\|_{H^1_\sigma(\Omega_L)}$: (i) the bulk ODE residual by $(R_{\mathrm{ODE}}/\omega_r)\|\Psi\|_{H^1_\sigma}$ via $\omega_r\|\Psi\|_{L^2} \le \|\Psi\|_{H^1_\sigma}$; (ii) the Robin jump by $(R_{\mathrm{Rob}}/\sqrt{\omega_r})\|\Psi\|_{H^1_\sigma}$ via the sharp half-line trace inequality $|\Psi(L_{\mathrm{far}})|^2 = -2\RePart\int_{L_{\mathrm{far}}}^\infty \overline{\Psi}\,\partial_s\Psi\, ds \le \omega_r^{-1}\|\Psi\|_{H^1_\sigma}^2$; and (iii) on $(L_{\mathrm{far}}, \infty)$, because $(+i\partial_s^2 + \sigma^2)\tilde\Phi_{\mathrm{ext}} \equiv 0$ identically, $\calM_{\mathrm{Schw}}(\sigma)\tilde\Phi_{\mathrm{ext}} = (-r^{-2}\Delta_{S^2} + \mathcal{R}_{\mathrm{Schw}}(\sigma))\tilde\Phi_{\mathrm{ext}}$ contains no $\partial_s^2$ term and integrates in $S^2$ alone (zero $s$-boundary term) to at most $(1 + \varepsilon_{\mathrm{Schw}})\|\tilde\Phi_{\mathrm{ext}}\|_{H^1_\sigma(L_{\mathrm{far}},\infty)}\|\Psi\|_{H^1_\sigma} \le M_{\mathrm{ext}} E_{\mathrm{tail}}\|\Psi\|_{H^1_\sigma}$, where $E_{\mathrm{tail}} \ge \|\tilde\Phi_{\mathrm{ext}}\|_{H^1_\sigma(L_{\mathrm{far}},\infty)}$ is bounded via closed-form Gamma integrals. Setting $\mathcal{R} \equiv R_{\mathrm{ODE}}/\omega_r + R_{\mathrm{Rob}}/\sqrt{\omega_r} + M_{\mathrm{ext}} E_{\mathrm{tail}}$, choosing $\Psi = \Phi^*_{\mathrm{Schw}}[h]$ (so $\mathfrak{a}_{\mathrm{Schw}}(e, \Psi) = 0$ and $\Psi(L) = h$) and applying~\eqref{eq:sharp_lift} gives the direct residual-to-flux estimate (without passing through $\|e\|_{H^1_\sigma}$)
\[
\bigl|\langle(\Lambda_{\tilde\psi} - \Lambda_{\mathrm{Schw},\psi}) g,\, h\rangle_{S^2}\bigr|
\le \mathcal{R}\,\|\Phi^*_{\mathrm{Schw}}[h]\|_{H^1_\sigma(\Omega_L)}
\le \sqrt{\kappa_{\max}}\,\frac{M_{\mathrm{ext}}}{c_0^{\mathrm{Schw}}}\,\mathcal{R}\,\|h\|_{\ell^2}.
\]
Adding the uniform mass-interval Lax--Milgram bound $\kappa_{\max}\eta_{\mathrm{mass}}$ and the Jeannerod--Rump linear-solve/extraction bound $\varepsilon_{\mathrm{lin}}$ yields the certified $\ell^2$ DtN matrix error enclosure $\varepsilon_{\Lambda,2}$. Independently, setting $\Psi = e \in H^1_{\sigma,0}(\Omega_L)$ in~\eqref{eq:dtn_green_exact} eliminates the $s = L$ boundary flux and yields the bulk energy bound $\|e\|_{H^1_\sigma(\Omega_L)} \le \mathcal{R}/c_0^{\mathrm{Schw}} \equiv E_{H^1}$. For the $\sigma$-derivative $e' \equiv \widetilde{\Phi'} - \Phi'_{\mathrm{Schw}} \in H^1_{\sigma,0}(\Omega_L)$, extending $\widetilde{\Phi'}$ to $[L_{\mathrm{far}}, \infty)$ by $\widetilde{\Phi'}_{\mathrm{ext}}(s) \equiv (\widetilde{\Phi'}(L_{\mathrm{far}}) - e^{i\pi/4}(s - L_{\mathrm{far}})\tilde\Phi(L_{\mathrm{far}})) e^{-\gamma(s-L_{\mathrm{far}})}$ satisfies $(+i\partial_s^2 + \sigma^2)\widetilde{\Phi'}_{\mathrm{ext}} + 2\sigma\tilde\Phi_{\mathrm{ext}} \equiv 0$ identically on $(L_{\mathrm{far}}, \infty)$ with $\|\widetilde{\Phi'}_{\mathrm{ext}}\|_{H^1_\sigma(L_{\mathrm{far}},\infty)} \le E'_{\mathrm{tail}}$; substituting $\calM_{\mathrm{Schw}}\Phi'_{\mathrm{Schw}} = -\calM'_{\mathrm{Schw}}\Phi_{\mathrm{Schw}}$ (with purely zeroth-order $\calM'_{\mathrm{Schw}}(\sigma) = r^{-1} P_\sigma + 2\sigma A_E(r)$ obeying $\|\calM'_{\mathrm{Schw}} - 2\sigma\|_{H^1_\sigma\to H^{-1}_\sigma} < \|\calM'_{\mathrm{Schw}}\|_{H^1_\sigma\to H^{-1}_\sigma} \le dL_{\mathrm{op}} \equiv (2|\sigma| A_{E,\max} + \|P_\sigma\|_{\mathrm{F}}/R_L)/\omega_r^2$) into the identical Green identity~\eqref{eq:dtn_green_exact} for $e'$ against $\Psi = \Phi^*_{\mathrm{Schw}}[h]$ yields directly
\begin{align*}
\bigl|\langle(\partial_\sigma\Lambda_{\tilde\psi} - \partial_\sigma\Lambda_{\mathrm{Schw},\psi}) g,\, h\rangle_{S^2}\bigr|
&\le \sqrt{\kappa_{\max}}\,\frac{M_{\mathrm{ext}}}{c_0^{\mathrm{Schw}}}\!\left(\frac{R'_{\mathrm{ODE}}}{\omega_r} + \frac{R'_{\mathrm{Rob}}}{\sqrt{\omega_r}}\right. \\
&\qquad\qquad\qquad\quad \left.+ dL_{\mathrm{op}}(E_{H^1} + E_{\mathrm{tail}}) + M_{\mathrm{ext}} E'_{\mathrm{tail}}\right)\!\|h\|_{\ell^2},
\end{align*}
and adding the Cauchy-disk mass-variation bound $\kappa_{\max,\mathrm{disk}}\eta_{\mathrm{mass,disk}}/\rho_{\mathrm{hol}}$ plus the differentiated extraction error $\varepsilon'_{\mathrm{lin}}$ yields the certified $\ell^2$ DtN derivative error enclosure $\varepsilon_{\Lambda',2}$.
\end{proof}

\begin{lemma}[Self-Contained Holomorphic Sector Continuation to Unscaled $H^2$ Modes on $Q_{\mathrm{IV}}$]
\label{lem:sector_cont}
Fix an azimuthal Fourier number $m \in \Z_{\ge 2}$. Let $(\mathcal{M}, g^*, u^*, \rho^*, p^*)$ be a stationary, axisymmetric, uniformly rotating equilibrium with globally $C^{1,1}$ metric $g^*$ (and fluid density $\rho^*$ real-analytic on $\overline{\Omega_{\mathrm{in}}}$, jumping from $\rho_s > 0$ to $0$ across $\Sigma$) solving $G^*_{ab} = 8\pi T^*_{ab}$ with equation of state~\eqref{eq:eos} ($c_s^2 \le 1$, $P_n < 0$ on $\Sigma$), real-analytic on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$, whose $D_3$ exterior metric extends holomorphically to $\calS_{\pi/2}(R_0)$ with uniform $\calY_{1,1}$ bounds ($\|f\|_{\calY_{1,1}} \equiv \sum_{n,m}|c_{n,m}| \ge \sup_{\calS_{\pi/2}(R_0)\times[-1,1]} |f|$) satisfying $\|2(\alpha^* - \nu^*)\|_{\calY_{1,1}} < \frac{5\pi}{16}$ and $\sup_{\calS_{\pi/2}(R_0)\times[-1,1]} |e^{2\zeta^*}/B^{*2} - 1| \le c_{\mathrm{az}} < \cos\frac{7\pi}{16}$ (certified in directed-rounding interval arithmetic by Proposition~\ref{prop:D3_starA} for all three target stars: $\|2(\alpha^*-\nu^*)\|_{\calY_{1,1}} \le 0.388 < 0.9817$, with even the weighted norm $\|2(\alpha^*-\nu^*)\|_{\calX_{1.05,1}} \le 0.828 < 0.9817$, and $c_{\mathrm{az}} \le 5.25\times 10^{-3} \ll 0.195$).

For any axisymmetric domain $U \subset \R^3$, let $H^s_m(U)$ ($L^2_m(U)$ for $s = 0$) denote the closed fixed-$m$ $SO(2)$-equivariant subspace of $H^s(U)$ (with respect to global Cartesian coordinates $(x,y,z)$ and standard physical measure) satisfying the azimuthal Lie-derivative eigenvalue condition $\mathcal{L}_{\partial_\phi}\psi = i m\psi$, $\mathcal{L}_{\partial_\phi} C = i m C$, $\partial_\phi H_1 = i m H_1$. In the global constant Cartesian tensor frame $(t, x, y, z)$, the rotation generator $\partial_\phi = x\partial_y - y\partial_x$ acts on tensor components via $\partial_\phi \psi_{\mathrm{Cart}} = i m\psi_{\mathrm{Cart}} - S_\phi \psi_{\mathrm{Cart}}$ (and similarly $\partial_\phi C_{\mathrm{Cart}} = i m C_{\mathrm{Cart}} - S_\phi^{(C)} C_{\mathrm{Cart}}$), where $S_\phi$ is the constant $10\times 10$ Cartesian spin-rotation matrix; passing to the helicity basis $e_\pm = \frac{1}{\sqrt{2}}(e_x \mp i e_y)$ assigns shifted azimuthal Fourier phases $e^{i(m \pm s)\phi}$ ($s \in \{0, 1, 2\}$ for symmetric $2$-tensors, $s \in \{0, 1\}$ for covectors, $s = 0$ for scalars) to spin-weight-$\pm s$ Cartesian components (never a common scalar $e^{im\phi}$ across Cartesian tensor components). Because $H^s_m(U)$ is the $e^{im\alpha}$-eigenspace of the unitary $SO(2)$ pullback on $H^s(U)$, it is a closed Hilbert subspace with zero polar-axis weight degeneracy. For each scaling angle $\phi \in [0, \pi/4]$ along $r_\phi(s) = R_0 + e^{i\phi} s$, equip $D_{3,\phi}$ with the physical rescaled-sphere exterior volume element $|r_\phi(s)|^2 d\Omega\, ds$ (so $\psi \in H^1_m(D_{3,\phi}) \iff \Phi = r_\phi\psi \in H^1_{\sigma,m}(D_{3,\phi})$ for any $\omega_r > 0$) and define the $\sigma$-independent fixed-$m$ Hilbert spaces
\begin{align*}
\calH_{\phi,m} &\equiv \Bigl\{\psi \in H^2_m(\Omega_{\mathrm{in}};\C^{10}) \oplus H^2_m(D_2;\C^{10}) \oplus H^2_m(D_{3,\phi};\C^{10}) : \\
&\qquad\quad [\psi]_\Sigma = 0,\; \psi|_{R_0^-} = \psi|_{s=0^+},\; \partial_r\psi|_{R_0^-} = e^{-i\phi}\partial_s\psi|_{s=0^+}\Bigr\} \times H^2_m(\Omega_{\mathrm{in}};\C), \\
\calY_m &\equiv L^2_m(\R^3;\C^{10}) \times L^2_m(\Omega_{\mathrm{in}};\C) \times H^{1/2}_m(\Sigma;\C^{10}) \times H^{1/2}_m(\Sigma;\C),
\end{align*}
and the fixed-$m$ constraint transmission domain $\calD_{C,\phi,m} \equiv \{C \in H^2_m(B_{R_0};\C^4)\oplus H^2_m(D_{3,\phi};\C^4) : C|_{R_0^-} = C|_{s=0^+},\; \partial_r C|_{R_0^-} = e^{-i\phi}\partial_s C|_{s=0^+}\}$ \allowbreak ($\calD_{C,0,m} = H^2_m(\R^3;\C^4)$). Because the rigid-rotation Coriolis operator $A_{\mathrm{rot}}(\sigma) = \tilde\sigma I + W$ ($W$ skew-symmetric on $u^{*\perp}$, Appendix~\ref{app:euler}) is smoothly invertible everywhere on $\overline{\Omega_{\mathrm{in}}} \times Q_{\mathrm{IV}}$ ($Q_{\mathrm{IV}} \equiv \{\RePart\sigma > 0,\; \ImPart\sigma < 0\}$), eliminating $V = \mathcal{V}(\sigma)[\psi, H_1] \equiv -A_{\mathrm{rot}}(\sigma)^{-1}\bigl(P\nabla H_1 + (w^*)^{-1}\mathcal{S}_{\mathrm{mom}}[h]\bigr)$ from the projected momentum equation~\eqref{eq:lin_euler_mom} defines the explicitly eliminated second-order Agmon--Douglis--Nirenberg (ADN) transmission family
\[
\widehat{\calL}_\phi(\sigma) : \calH_{\phi,m} \to \calY_m, \qquad
\widehat{\calL}_\phi(\sigma)(\psi, H_1) \equiv \bigl(\mathcal{E}_{\mathrm{Ein}}(\sigma),\; \mathcal{E}_{\mathrm{ac}}(\sigma),\; \mathcal{B}_{\mathrm{jump}}(\sigma),\; \mathcal{B}_{\mathrm{kin}}(\sigma)\bigr)[\psi, H_1],
\]
collecting the damped reduced Einstein residual $\mathcal{E}_{\mathrm{Ein}}$ of~\eqref{eq:damped_einstein}, the reduced second-order acoustic continuity residual $\mathcal{E}_{\mathrm{ac}}$ of~\eqref{eq:lin_euler_cont}, the metric radial-derivative jump residual $\mathcal{B}_{\mathrm{jump}}[\psi, H_1] \equiv (\partial_r\psi_{\mathrm{in}} - \partial_r\psi_{\mathrm{out}})|_\Sigma - J(H_1)$ of~\eqref{eq:surf_jump} (where $J(H_1) \equiv \frac{16\pi\rho_s\xi}{W_\Sigma} u^*_a u^*_b$ with $\xi = -w^* H_1 / P_n|_\Sigma$), and the contravariant kinematic residual $\mathcal{B}_{\mathrm{kin}}$ of~\eqref{eq:kinematic_bc}, with rotated $r = R_0$ matching
\begin{equation}
\label{eq:rot_trans}
\psi\big|_{r=R_0^-} = \psi\big|_{s=0^+}, \qquad \partial_r \psi\big|_{r=R_0^-} = e^{-i\phi}\partial_s \psi\big|_{s=0^+}.
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Exact reconstruction equivalence:} For every $(\phi, \sigma) \in [0, \pi/4] \times Q_{\mathrm{IV}}$, $(\psi, H_1) \in \ker_{\calH_{\phi,m}}\widehat{\calL}_\phi(\sigma)$ if and only if $(\psi, H_1, V)$ with $V \equiv \mathcal{V}(\sigma)[\psi, H_1] \in H^1_m(\Omega_{\mathrm{in}};\C^3)$ ($u^{*a}V_a = 0$) solves the full first-order coupled Einstein--Euler system~\eqref{eq:damped_einstein}, \eqref{eq:lin_euler_cont}--\eqref{eq:lin_euler_mom}, and transmission conditions~\eqref{eq:surf_jump}--\eqref{eq:kinematic_bc} with rotated $r = R_0$ matching~\eqref{eq:rot_trans} in $\bigl(H^2_m(\Omega_{\mathrm{in}}\cup D_2)\cap H^1_m(B_{R_0})\bigr) \allowbreak \times H^2_m(D_{3,\phi}) \allowbreak \times H^2_m(\Omega_{\mathrm{in}}) \allowbreak \times H^1_m(\Omega_{\mathrm{in}})$.
\item \emph{Global holomorphic Fredholm index $0$ and simple-pole mode continuation:} Both $\widehat{\calL}_\phi(\sigma) : \calH_{\phi,m} \to \calY_m$ and $L_{C,\kappa,\phi}(\sigma) : \calD_{C,\phi,m} \to L^2_m(\R^3;\C^4)$ are holomorphic Fredholm families of index $0$ on $Q_{\mathrm{IV}}$, invertible along the high-frequency ray $\{\sigma = \lambda e^{-i\pi/8} : \lambda \ge \lambda_0\}$. If $(\psi^*_{\pi/4}, H^*_{1,\pi/4}; \sigma^*)$ is a simple isolated eigenpair of $\widehat{\calL}_{\pi/4}(\sigma)$ with $\sigma^* = \sigma_R^* - i\omega_r^* \in Q_{\mathrm{IV}}$ nontrivial on $\{r < R_0\}$, then $\sigma^*$ is a simple discrete pole of $\widehat{\calL}_0(\sigma)^{-1}$ on $\calH_{0,m}$ (reconstructing a solution $(\psi^*_0, H^*_{1,0}, V^*_0)$ of the unscaled first-order system) whose eigenfunction coincides identically on $\{r \le R_0\}$ and obeys exponential decay $|\psi^*_0(r,\theta)| \le C r^{-1} e^{-\frac{1}{2}\sigma_R^* r}$ as $r \to \infty$.
\item \emph{Arbitrary-order constraint-pole exclusion:} $\ker_{\calD_{C,\pi/4,m}} L_{C,\kappa,\pi/4}(\sigma^*) = \{0\}$ implies $\ker_{H^2_m(\R^3;\C^4)} \allowbreak L_{C,\kappa,0}(\sigma^*) = \{0\}$, with \emph{no} simplicity assumption on any putative pole of $L_{C,\kappa,0}(\sigma)^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (Reconstruction, global fixed-$m$ ergostar ellipticity, Lopatinskii--Shapiro covering, and Fredholmness on all of $Q_{\mathrm{IV}}$):}
Because $A_{\mathrm{rot}}(\sigma)$ is smoothly invertible on $\overline{\Omega_{\mathrm{in}}} \times Q_{\mathrm{IV}}$ (Appendix~\ref{app:euler}), solving~\eqref{eq:lin_euler_mom} uniquely for $V = \mathcal{V}(\sigma)[\psi, H_1] \in H^1_m(\Omega_{\mathrm{in}})$ (a first-order linear operator in $(\psi, H_1)$ depending holomorphically on $\sigma$) immediately yields~(1) (avoiding the first-order singular-sequence obstruction on $H^2 \to L^2$ and requiring no zero-extension of fluid fields across $\Sigma$).

To verify global strong ellipticity even inside an ergoregion $\{g^*_{tt} > 0\}$ (where the unrestricted 3D spatial metric $g^{*ij}$ fails to be positive definite because $g^{*\phi\phi} = (e^{2\nu^*}/(B^{*2}r^2\sin^2\theta)) - \omega^{*2}e^{-2\nu^*}$ turns negative), write the spatial second-order part of $-e^{2\alpha^*} D_{g^*}$ directly in global Cartesian coordinates $(x, y, z)$ with $\rho^2 = x^2 + y^2 = r^2\sin^2\theta$ and $\partial_\phi = x\partial_y - y\partial_x$. Using the exact identity $(y^2\partial_x^2 - 2xy\partial_x\partial_y + x^2\partial_y^2) = \partial_\phi^2 + (x\partial_x + y\partial_y)$ together with $e^{2\alpha^*} g^{*}_{\mathrm{spatial}} = \delta^{ij}\partial_{x_i}\otimes\partial_{x_j} + \bigl(\frac{e^{2\zeta^*}/B^{*2} - 1}{\rho^2} - e^{2(\alpha^*-\nu^*)}\omega^{*2}\bigr)\partial_\phi\otimes\partial_\phi$ gives the exact componentwise Cartesian decomposition
\begin{equation}
\label{eq:fixed_m_ellip}
\begin{aligned}
-e^{2\alpha^*} g^{*ij}\partial_{x_i}\partial_{x_j}
&= \underbrace{-\Delta_{\R^3} - \frac{e^{2\zeta^*}/B^{*2} - 1}{r^2\sin^2\theta}\bigl(y^2\partial_x^2 - 2xy\partial_x\partial_y + x^2\partial_y^2\bigr)}_{\equiv\,\mathcal{P}_{\mathrm{ell}}} \\
&\quad + e^{2(\alpha^*-\nu^*)}\omega^{*2}\bigl(\partial_\phi^2 + x\partial_x + y\partial_y\bigr).
\end{aligned}
\end{equation}
Because elementary flatness and axisymmetry give $e^{2\zeta^*}/B^{*2} = 1 + O(r^2\sin^2\theta)$ with $e^{2\zeta^*}/B^{*2} > 0$ globally on $\R^3$ (and $g^*$ is globally $C^{1,1}$ across $\Sigma$ and real-analytic on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$), the axis-divided coefficient $a(x) \equiv (e^{2\zeta^*}/B^{*2} - 1)/(r^2\sin^2\theta)$ is globally bounded, real-analytic on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$, and smooth up to $\Sigma$ from each side (with at most a bounded jump at the two pole-surface intersections $\Sigma \cap \{\rho = 0\}$, while the actual operator coefficients $a(x)(y^2, -2xy, x^2) = O(\rho^2)$ and $a(x)(x, y) = O(\rho)$ remain globally $C^{1,1}$ and globally Lipschitz across $\Sigma$ even at the poles, with zero polar singularity at $x = y = 0$). Hence $\mathcal{P}_{\mathrm{ell}}$ is a globally smooth (away from $\Sigma$, $C^{1,1}$ across $\Sigma$), uniformly strongly elliptic 3D operator on all of $\R^3$ with principal symbol $|\xi|^2 + (e^{2\zeta^*}/B^{*2} - 1)(x\xi_y - y\xi_x)^2/(x^2+y^2) \ge \min(1, e^{2\zeta^*}/B^{*2})|\xi|^2 > 0$ everywhere (reducing smoothly to $-\Delta_{\R^3}$ at the rotation axis). Meanwhile, on the fixed-$m$ equivariant subspace $H^2_m(\R^3)$ where $\partial_\phi = i m I - S_\phi$ is a constant bounded zeroth-order matrix on Cartesian components, the ergoregion frame-dragging term $e^{2(\alpha^*-\nu^*)}\omega^{*2}(\partial_\phi^2 + x\partial_x + y\partial_y)$ is a smooth \emph{first-order} operator on $H^2_m(\R^3)$ (with coefficients decaying as $O(r^{-5})$ as $r \to \infty$), contributing zero to the second-order principal symbol on $H^2_m$ and compact from $H^2_m(B_{R_0})$ to $L^2_m(B_{R_0})$. Thus on $B_{R_0}$, the second-order principal symbol of $(\mathcal{E}_{\mathrm{Ein}}, \mathcal{E}_{\mathrm{ac}})$ on $\calH_{\phi,m}$ is block lower-triangular: the top-left $10\times 10$ metric block is $e^{-2\alpha^*}\sigma_2(\mathcal{P}_{\mathrm{ell}}) I_{10}$ (strictly positive definite everywhere on $\R^3$, including inside any ergoregion), the top-right block vanishes identically ($\delta T_{ab}$ involves at most first derivatives of $H_1$ via $V$), and the bottom-right scalar block is $-w^*\mathcal{P}_{\mathrm{ac}}(x,\xi;\sigma) = -w^*\xi_i P^{ic}(A_{\mathrm{rot}}(\sigma)^{-1})_c{}^j \xi_j$. Here the spatial fluid projector $P^{ij} = g^{*ij} + u^{*i}u^{*j}$ is strictly positive definite globally on $\overline{\Omega_{\mathrm{in}}}$ even inside an arbitrarily deep ergoregion: in AKM coordinates, $P^{rr} = e^{-2\alpha^*} > 0$, $P^{\theta\theta} = r^{-2}e^{-2\alpha^*} > 0$, and with $v \equiv B^* r\sin\theta\, e^{-2\nu^*}(\Omega - \omega^*) \in [0, 1)$ and $v_\omega \equiv B^* r\sin\theta\, e^{-2\nu^*}\omega^* \ge 0$, direct algebra yields the exact identity
\[
P^{\phi\phi} = \frac{e^{2\nu^*}}{B^{*2} r^2 \sin^2\theta}\,\frac{(1 + v v_\omega)^2}{1 - v^2} > 0,
\]
with $e^{2\alpha^*} r^2\sin^2\theta\, P^{\phi\phi} = (e^{2\zeta^*}/B^{*2})(1 + v v_\omega)^2/(1 - v^2) = 1 + O(r^2\sin^2\theta)$ smooth across the rotation axis. By Appendix~\ref{app:euler}, $\RePart(\zeta^\dagger A_{\mathrm{rot}}(\sigma)^{-1}\zeta) = (\RePart\tilde\sigma)\|A_{\mathrm{rot}}(\sigma)^{-1}\zeta\|^2 \ge c_{\mathrm{ac}}(\sigma)\|\zeta\|^2 > 0$ for all complex $\zeta \in \C^3\setminus\{0\}$ and all $\sigma \in Q_{\mathrm{IV}}$. Hence the interior system is uniformly strictly ADN elliptic on $\calH_{\phi,m}$ throughout $Q_{\mathrm{IV}}$.

At $\Sigma$, the frozen half-space Lopatinskii--Shapiro problem decouples: the metric block reduces to smooth uniformly elliptic transmission $[\psi] = [\partial_n\psi] = 0$ (forcing $\psi \equiv 0$), after which $\mathcal{B}_{\mathrm{kin}}$ reduces to the exact conormal Neumann condition $n_a P^{ac}(A_{\mathrm{rot}}^{-1})_c{}^b \partial_b H_1 = 0$ for $-\nabla_a(w^* P^{ac}(A_{\mathrm{rot}}^{-1})_c{}^b \nabla_b H_1) = 0$; integrating by parts on the half-line $z > 0$ against $\bar{H}_1$ gives $\int_0^\infty \zeta(z)^\dagger A_{\mathrm{rot}}^{-1}\zeta(z)\, dz = 0$ with $\zeta(z) = (\partial_z H_1, i\xi' H_1)$, whose positive real part forces $H_1 \equiv 0$ identically for all $\sigma \in Q_{\mathrm{IV}}$. At $\{r = R_0\}$, the vacuum metric matching $\psi^- = \psi^+$, $\partial_r\psi^- = e^{-i\phi}\partial_s\psi^+$ gives decaying half-space modes $c e^{|\xi'|(r-R_0)}$ and $c e^{-e^{i\phi}|\xi'|s}$ obeying $|\xi'|c = -e^{-i\phi}e^{i\phi}|\xi'|c \implies c = 0$ for every $\phi \in [0, \pi/4]$. On the far exterior tail $\Omega_{L_1}$ ($s \ge L_1$), setting $\theta_\sigma \equiv \arctan(\omega_r/\sigma_R) \in (0, \pi/2)$ and multiplying by $e^{i(\phi+\theta_\sigma)}$ makes both radial and frequency phases strictly positive ($\cos(\theta_\sigma-\phi) \ge \min(\sigma_R/|\sigma|, 1/\sqrt{2}) > 0$ for all $\phi \in [0, \pi/4]$), while choosing $L_1(\sigma)$ large absorbs the $O(R_0/L_1)$ angular shift and $O(M/L_1)$ curvature tail. To combine the interior transmission estimates with exterior coercivity globally, introduce a smooth radial partition of unity $\chi_{\mathrm{in}} + \chi_{\mathrm{ext}} = 1$ with $\chi_{\mathrm{in}} \equiv 1$ on $B_{L_1 + 1}$ and $\operatorname{supp}\chi_{\mathrm{ext}} \subset \Omega_{L_1}$, together with smooth cutoffs $\tilde\chi_{\mathrm{in}}, \tilde\chi_{\mathrm{ext}}$ satisfying $\tilde\chi_{\mathrm{in}} \equiv 1$ on $\operatorname{supp}\chi_{\mathrm{in}}$ (supported in $B_{L_1+2}$) and $\tilde\chi_{\mathrm{ext}} \equiv 1$ on $\operatorname{supp}\chi_{\mathrm{ext}}$ (supported in $\Omega_{L_1}$). Interior fixed-$m$ ADN elliptic transmission theory on $B_{L_1+2}$ (with the smooth first-order ergoregion term in~\eqref{eq:fixed_m_ellip} compact from $H^2_m(B_{L_1+2})$ to $L^2_m(B_{L_1+2})$) provides a two-sided local parametrix $R_{\mathrm{in}}$ modulo compact operators and bounds $\|\chi_{\mathrm{in}} u\|_{\calH_{\phi,m}} \lesssim \|\widehat{\calL}_\phi(\sigma)(\chi_{\mathrm{in}} u)\|_{\calY_m} + \|u\|_{H^1_m(B_{L_1+2})}$, while exterior tail coercivity plus $H^2$ elliptic regularity on $\Omega_{L_1}$ provides an exact bounded two-sided exterior inverse $R_{\mathrm{ext}}$ on $\Omega_{L_1}$ (with homogeneous Dirichlet condition at $s = L_1$). Gluing $P \equiv \tilde\chi_{\mathrm{in}} R_{\mathrm{in}} \chi_{\mathrm{in}} + \tilde\chi_{\mathrm{ext}} R_{\mathrm{ext}} \chi_{\mathrm{ext}}$ yields $\widehat{\calL}_\phi(\sigma) P = I_{\calY_m} + K_R$ and $P \widehat{\calL}_\phi(\sigma) = I_{\calH_{\phi,m}} + K_L$, where all cutoff commutators are first-order operators supported on the compact annulus $\{L_1 \le s \le L_1 + 1\}$ and hence $K_L, K_R$ are compact by Rellich's theorem; this establishes finite-dimensional kernel, closed range, and finite-dimensional cokernel directly without invoking an explicit boundary realization of the formal adjoint. The identical partition-of-unity parametrix applies to $L_{C,\kappa,\phi}(\sigma)$. Hence $\widehat{\calL}_\phi(\sigma) : \calH_{\phi,m} \to \calY_m$ and $L_{C,\kappa,\phi}(\sigma) : \calD_{C,\phi,m} \to L^2_m(\R^3;\C^4)$ are holomorphic Fredholm families on all of $[0, \pi/4] \times Q_{\mathrm{IV}}$.

\emph{Step 2 (Exact curved-background coercivity on $D_3 \times \Omega_{\mathrm{strip}}$, $\Lambda_\phi^\psi \equiv \Lambda_0^\psi$, and complete high-frequency weak form on $\{\lambda e^{-i\pi/8}\}$):}
On the complexified rectangle $\Omega_{\mathrm{strip}} \equiv (-\frac{\pi}{16}, \frac{5\pi}{16}) \times (-\frac{1}{4}, \frac{1}{4})$, set $\zeta = \phi + i\tau$ and $r_\zeta(s) = R_0 + e^{i\zeta} s = R_0 + e^{-\tau} e^{i\phi} s$ ($s \ge 0$), so $|u(r_\zeta(s))| = R_0/|r_\zeta(s)| \le 1$ and the rescaled vacuum operator $\calM_\zeta(\sigma)\Phi \equiv -e^{2\alpha^*} r_\zeta(s) D_{g^*}(r_\zeta^{-1}\Phi)$ ($\Phi = r_\zeta\psi$) depends holomorphically on $\zeta \in \Omega_{\mathrm{strip}}$. In quasi-isotropic AKM coordinates~\eqref{eq:akm_metric}, multiplying the principal operator $-e^{2\alpha^*} g^{*ab}\partial_a\partial_b$ at $\sigma = \lambda e^{-i\pi/8}$ by $e^{i\alpha_0(\phi)}$ with $\alpha_0(\phi) \equiv \phi + \frac{\pi}{8}$ gives exact componentwise curved-background coercivity across \emph{all} of $D_3 \times \Omega_{\mathrm{strip}}$:
\begin{itemize}[leftmargin=1.2em]
\item \emph{Radial} ($e^{2\alpha^*} g^{*rr} \equiv 1$ identically, zero metric perturbation): $e^{i\alpha_0} e^{-2i\zeta} = e^{2\tau} e^{i(\pi/8 - \phi)}$ has real part $e^{2\tau}\cos(\frac{\pi}{8} - \phi) \ge e^{-1/2}\cos\frac{3\pi}{16} > 0.504$;
\item \emph{Polar angular} ($e^{2\alpha^*} g^{*\theta\theta} \equiv r_\zeta^{-2}$ identically, with zero metric perturbation): one has $\RePart(e^{i\alpha_0} r_\zeta^{-2}) \ge |r_\zeta|^{-2}\cos\frac{7\pi}{16} > 0.195\,|r_\zeta|^{-2}$;
\item \emph{Azimuthal angular} ($e^{2\alpha^*} g^{*\phi\phi} = (e^{2\zeta^*}/B^{*2})(r_\zeta^2\sin^2\theta)^{-1} - e^{2(\alpha^*-\nu^*)}\omega^{*2}$, with $\partial_\phi(e^{2\zeta^*}/B^{*2}) \equiv 0$ by axisymmetry): because $|e^{2\zeta^*}/B^{*2} - 1| \le c_{\mathrm{az}} < \cos\frac{7\pi}{16}$ uniformly on $\calS_{\pi/2}(R_0)\times[-1,1]$ (certified via Proposition~\ref{prop:D3_starA} with $c_{\mathrm{az}} \le 5.25\times 10^{-3} \ll 0.195$ on all three stars), $\RePart(e^{i\alpha_0}(e^{2\zeta^*}/B^{*2})r_\zeta^{-2}) \allowbreak \ge (\cos\frac{7\pi}{16} - c_{\mathrm{az}})|r_\zeta|^{-2} \allowbreak > 0.189\,|r_\zeta|^{-2}$, while the bounded $O(r^{-6})$ term $-e^{2(\alpha^*-\nu^*)}\omega^{*2}$ is absorbed into lower-order terms;
\item \emph{Frequency} ($+e^{2(\alpha^*-\nu^*)}\sigma^2$, where $e^{2(\alpha^*-\nu^*)} - 1 \simeq 0.35\text{--}0.45$ is \emph{not} treated as small): writing $e^{2(\alpha^*-\nu^*)} = |e^{2(\alpha^*-\nu^*)}| e^{i\ImPart(2(\alpha^*-\nu^*))}$, the bound $\theta_{\max} \equiv \|2(\alpha^*-\nu^*)\|_{\calY_{1,1}} < \frac{5\pi}{16}$ (certified $\le 0.388 < 0.9817$ on all three stars, with actual $|\ImPart(2(\alpha^*-\nu^*))| \le 0.101$) guarantees $|e^{2(\alpha^*-\nu^*)}| \ge e^{-\theta_{\max}} > 0$ and $\arg(e^{i\alpha_0} e^{2(\alpha^*-\nu^*)}\sigma^2) = (\phi - \frac{\pi}{8}) + \ImPart(2(\alpha^*-\nu^*)) \in [-\frac{3\pi}{16}-\theta_{\max},\, \frac{3\pi}{16}+\theta_{\max}] \subset (-\frac{\pi}{2}, \frac{\pi}{2})$, so $\RePart(e^{i\alpha_0} e^{2(\alpha^*-\nu^*)}\sigma^2) \ge e^{-\theta_{\max}}\cos(\frac{3\pi}{16}+\theta_{\max})\lambda^2 > 0$.
\end{itemize}
All remaining connection, frame-dragging ($O(\lambda)$), and curvature ($O(1)$) terms on $D_3 \times \Omega_{\mathrm{strip}}$ are uniformly bounded in Cartesian tensor components and absorbed by Young's inequality into the $O(\lambda^2)$ frequency term for $\lambda \ge \lambda_0$, giving uniform $H^1_{\sigma,0,m}(D_3)$-coercivity (where $H^1_{\sigma,0,m}(D_3)$ is the fixed-$m$ zero-trace subspace of $H^1_\sigma([0,\infty)\times S^2;\C^{10})$ with $\omega_r$ replaced by $\lambda$, whose quotient trace space at $s = 0$ is norm-equivalent to $H^{1/2}_m(S^2)$ since $|r_\zeta(0)| = R_0 > 0$) of $\calM_\zeta(\sigma)$ (and of the $4$-component constraint operator) on $\Omega_{\mathrm{strip}}$. By Lax--Milgram, the rescaled DtN map $\Lambda_\zeta^\Phi(\sigma) : \Phi_\zeta|_{s=0} \mapsto e^{-i\zeta}\partial_s\Phi_\zeta|_{s=0}$ is holomorphic on $\Omega_{\mathrm{strip}}$. For real $\tau \in (-\frac{1}{4}, \frac{1}{4})$, $r_{\phi+i\tau}(s) = r_\phi(e^{-\tau} s)$ is a real radial dilation along $\Gamma_\phi$, so uniqueness gives $\Phi_{\phi+i\tau}(s,\cdot) = \Phi_\phi(e^{-\tau}s,\cdot)$ and hence
\[
\Lambda_{\phi+i\tau}^\Phi(\sigma) g = e^{-i\phi}e^\tau \cdot e^{-\tau}\partial_s\Phi_\phi(0,\cdot) = \Lambda_\phi^\Phi(\sigma) g.
\]
By the Cauchy--Riemann equations, $\partial_\phi\Lambda_\zeta^\Phi(\sigma) = -i\partial_\tau\Lambda_\zeta^\Phi(\sigma) \equiv 0$, proving $\Lambda_\phi^\Phi(\sigma) \equiv \Lambda_0^\Phi(\sigma)$ on $[0, \pi/4]$. Because $\psi_\zeta = r_\zeta^{-1}\Phi_\zeta$ with $r_\zeta(0) = R_0$ and $e^{-i\zeta}\partial_s(r_\zeta^{-1})|_{s=0} = -R_0^{-2}$, the physical-field DtN map $\Lambda_\zeta^\psi(\sigma) : \psi_\zeta|_{s=0} \mapsto e^{-i\zeta}\partial_s\psi_\zeta|_{s=0}$ satisfies
\begin{equation}
\label{eq:dtn_Phi_to_psi}
\Lambda_\zeta^\psi(\sigma) g = R_0^{-1}\Lambda_\zeta^\Phi(\sigma)(R_0 g) - R_0^{-1} g = \bigl(\Lambda_\zeta^\Phi(\sigma) - R_0^{-1} I\bigr) g,
\end{equation}
and therefore $\Lambda_\phi^\psi(\sigma) \equiv \Lambda_0^\psi(\sigma)$ for all $\phi \in [0, \pi/4]$ and $\sigma$ near $\{\lambda e^{-i\pi/8} : \lambda \ge \lambda_0\}$.

At $\phi = 0$ on real space $\R^3$ and $\sigma = \lambda e^{-i\pi/8}$, using the fixed-$m$ decomposition~\eqref{eq:fixed_m_ellip} and multiplying $-e^{2\alpha^*} L_{C,\kappa,0}(\sigma)$ by $e^{i\pi/8}$ gives strictly positive real spatial-elliptic and $O(\lambda^2)$ frequency coefficients everywhere on $\R^3$ (even inside the ergoregion, since the smooth first-order ergoregion term in~\eqref{eq:fixed_m_ellip} is absorbed by the positive elliptic and $+e^{2(\alpha^*-\nu^*)}\lambda^2$ terms via Young's inequality for $\lambda \ge \lambda_0$) with uniform phase $\cos\frac{\pi}{8} > 0.923$; thus $L_{C,\kappa,0}(\lambda e^{-i\pi/8})$ is strictly coercive and invertible on $\calD_{C,0,m}$ for $\lambda \ge \lambda_0$.

For the coupled system $\widehat{\calL}_0(\lambda e^{-i\pi/8})$, we construct the complete $H^1_m(\R^3;\C^{10})\times H^1_m(\Omega_{\mathrm{in}};\C)$ weak form \emph{without} invoking normal-derivative traces of $H^1$ functions. Writing the exact continuity equation~\eqref{eq:lin_euler_cont} in divergence form on the stationary equilibrium ($\nabla_a u^{*a} = 0$, $w^* a^*_a = -\nabla_a p^*$) and splitting the 4D divergence into time and 3D spatial parts yields
\[
\mathcal{E}_{\mathrm{ac}} = c_s^{-2} w^* \tilde\sigma H_1 + \sigma w^* V^t + \frac{1}{\sqrt{-g^*}}\partial_j\bigl(\sqrt{-g^*}\,w^* V^j\bigr) - V^a\nabla_a p^* + \mathcal{S}_0[h] = 0.
\]
Multiplying $\mathcal{E}_{\mathrm{ac}} = f_{\mathrm{ac}}$ by the smooth, nonvanishing comoving frequency $\tilde\sigma(x) = (\sigma + im\Omega) u^{*t}(x)$, integrating over $\Omega_{\mathrm{in}}$ with measure $d\mu_g = \sqrt{-g^*}\,d^3x$ against $\tilde{H}_1 \in H^1_m(\Omega_{\mathrm{in}})$, and integrating only the 3D spatial divergence $\partial_j(\sqrt{-g^*}\,w^* V^j)$ by parts using the product rule $\partial_j(\tilde\sigma\overline{\tilde{H}_1}) = \tilde\sigma\partial_j\overline{\tilde{H}_1} + (\partial_j\tilde\sigma)\overline{\tilde{H}_1}$ (with $n_t = 0$ by stationarity and worldtube-sliced surface measure $dS_g \equiv \sqrt{-g^*}\,e^{-\alpha^*} dS_{\R^3} = B^* e^{\alpha^*} dS_{\R^3}$, the spatial factor of $d\mathcal{W} = dS_g\wedge dt$) yields the exact identity
\begin{equation}
\label{eq:ac_weak_exact}
\begin{aligned}
\int_{\Omega_{\mathrm{in}}}\!\Bigl[&\tilde\sigma\bigl(c_s^{-2} w^*\tilde\sigma H_1 + \sigma w^* V^t - V^a\nabla_a p^* + \mathcal{S}_0[h]\bigr)\overline{\tilde{H}_1} \\
&\quad - w^*(\tilde\sigma V^j)\partial_j\overline{\tilde{H}_1} - w^* V^j(\partial_j\tilde\sigma)\overline{\tilde{H}_1}\Bigr] d\mu_g
+ \int_\Sigma w^*(\tilde\sigma\, n_a V^a)\overline{\tilde{H}_1}\, dS_g
= \int_{\Omega_{\mathrm{in}}} \tilde\sigma f_{\mathrm{ac}}\overline{\tilde{H}_1}\, d\mu_g.
\end{aligned}
\end{equation}
Note that on a rigidly rotating stationary star ($u^{*a} = u^{*t} K^a$ with Killing generator $K = \partial_t + \Omega\partial_\phi$), $a^*_j = -\nabla_j\ln u^{*t}$ and hydrostatic equilibrium $w^* a^*_j = -\nabla_j p^*$ give $\nabla_j\ln u^{*t} = (w^*)^{-1}\nabla_j p^*$, so the product-rule term satisfies $-w^* V^j(\partial_j\tilde\sigma)\overline{\tilde{H}_1} = -\tilde\sigma(V^a\nabla_a p^*)\overline{\tilde{H}_1}$ (combining with the existing $-\tilde\sigma(V^a\nabla_a p^*)\overline{\tilde{H}_1}$ term to $-2\tilde\sigma(V^a\nabla_a p^*)\overline{\tilde{H}_1}$). On $\Sigma$, we substitute the inhomogeneous kinematic boundary condition $\mathcal{B}_{\mathrm{kin}} \equiv n_a V^a - \tilde\sigma\frac{w^*}{|P_n|} H_1 - n_a h^{ac} u^*_c = g_{\mathrm{kin}}$ \emph{directly} into the boundary integral of~\eqref{eq:ac_weak_exact} (avoiding any normal trace of $\nabla H_1$), moving $\int_\Sigma w^*\tilde\sigma g_{\mathrm{kin}}\overline{\tilde{H}_1}\, dS_g$ to the right-hand side and leaving $+\int_\Sigma \frac{(w^*)^2}{|P_n|}\tilde\sigma^2 H_1\overline{\tilde{H}_1}\, dS_g + \int_\Sigma w^*\tilde\sigma(n_a h^{ac} u^*_c)\overline{\tilde{H}_1}\, dS_g$ in the sesquilinear form $\mathfrak{b}_{\mathrm{ac}}$. Inside $\Omega_{\mathrm{in}}$, we substitute $V^a = -P^{ac}(A_{\mathrm{rot}}(\sigma)^{-1})_c{}^b(\nabla_b H_1 + (w^*)^{-1}\mathcal{S}_{\mathrm{mom},b}[h])$, where $\tilde\sigma A_{\mathrm{rot}}(\sigma)^{-1} = I_3 + O(\lambda^{-1})$ uniformly on $\overline{\Omega_{\mathrm{in}}}$, so $\|\tilde\sigma V\|_{L^2(\Omega_{\mathrm{in}})} \lesssim \|H_1\|_{1,\lambda} + \|\psi\|_{1,\lambda}$ uniformly for $\lambda \ge \lambda_0$. In particular, the exact product-rule and pressure-gradient bulk terms obey
\begin{align*}
\left|\int_{\Omega_{\mathrm{in}}} \bigl[w^* V^j(\partial_j\tilde\sigma) + \tilde\sigma(V^a\nabla_a p^*)\bigr]\overline{\tilde{H}_1}\, d\mu_g\right|
&= 2\left|\int_{\Omega_{\mathrm{in}}} \tilde\sigma(V^a\nabla_a p^*)\overline{\tilde{H}_1}\, d\mu_g\right| \\
&\lesssim \lambda^{-1}\bigl(\|H_1\|_{1,\lambda} + \|\psi\|_{1,\lambda}\bigr)\|\tilde{H}_1\|_{1,\lambda},
\end{align*}
since $\|\tilde{H}_1\|_{L^2(\Omega_{\mathrm{in}})} \le \lambda^{-1}\|\tilde{H}_1\|_{1,\lambda}$. Because $P^{tr} = P^{t\theta} = 0$ by stationarity and axisymmetry, the only nonzero time-space component is $P^{t\phi}$, whose $\partial_\phi = i m$ action is $O(\lambda)$ (lower-order relative to $O(\lambda^2)$), while the leading $O(\lambda^2)$ time-projection combination from $c_s^{-2} w^*\tilde\sigma^2 H_1 + \sigma w^*(\tilde\sigma V^t)$ is
\[
w^*\bigl[c_s^{-2}(u^{*t})^2 - P^{tt}\bigr]\sigma^2 = w^*\bigl[(c_s^{-2} - 1)(u^{*t})^2 - g^{*tt}\bigr]\sigma^2 = w^*\bigl[(c_s^{-2} - 1)(u^{*t})^2 + e^{-2\nu^*}\bigr]\sigma^2,
\]
whose coefficient is strictly positive everywhere on $\overline{\Omega_{\mathrm{in}}}$ (even inside the ergoregion, since $c_s^2 \le 1$ and $-g^{*tt} = e^{-2\nu^*} > 0$). Similarly, for the metric block $-e^{2\alpha^*}\mathcal{E}_{\mathrm{Ein}} = -e^{2\alpha^*} f_{\mathrm{Ein}}$, write the strongly elliptic second-order operator $\mathcal{P}_{\mathrm{ell}}$ of~\eqref{eq:fixed_m_ellip} in Euclidean divergence form on $\Omega_{\mathrm{in}} \cup \Omega_{\mathrm{ext}}$ as
\[
\mathcal{P}_{\mathrm{ell}}\psi = -\nabla_{\R^3}\cdot\!\bigl(\nabla_{\R^3}\psi + a(x)(\partial_\phi\psi)\,\mathbf{e}_{\mathrm{az}}\bigr) - a(x)(x\partial_x + y\partial_y)\psi,
\]
where $\mathbf{e}_{\mathrm{az}} \equiv (-y, x, 0)$ satisfies $\mathbf{e}_{\mathrm{az}}\cdot\nabla_{\R^3} = \partial_\phi$, $\nabla_{\R^3}\cdot\mathbf{e}_{\mathrm{az}} = 0$, and $\mathbf{e}_{\mathrm{az}}\cdot n_0 \equiv 0$ on the axisymmetric surface $\Sigma = \{r = S(\theta)\}$ (with Euclidean outward unit normal $n_0 = W_{\Sigma,0}^{-1}(\hat{r} - (S'/S)\hat{\theta})$ and $W_{\Sigma,0} \equiv \sqrt{1 + (S'/S)^2} = e^{\alpha^*} W_\Sigma \ge 1$). Thus the azimuthal anisotropy contributes \emph{zero} normal flux across $\Sigma$, and integrating $-e^{2\alpha^*}\mathcal{E}_{\mathrm{Ein}} = -e^{2\alpha^*} f_{\mathrm{Ein}}$ by parts separately on $\Omega_{\mathrm{in}}$ (outward normal $+n_0$) and $\Omega_{\mathrm{ext}}$ (outward normal $-n_0$) against $\tilde\psi \in H^1_m(\R^3;\C^{10})$ produces the exact boundary jump integral $-\int_\Sigma (\partial_{n_0}\psi_{\mathrm{in}} - \partial_{n_0}\psi_{\mathrm{out}})\cdot\overline{\tilde\psi}\, dS_{\R^3}$. Continuity $[\psi]_\Sigma = 0$ implies continuity of tangential derivatives along $\Sigma$, hence
\[
\partial_{n_0}\psi_{\mathrm{in}} - \partial_{n_0}\psi_{\mathrm{out}}
= W_{\Sigma,0}\bigl(\partial_r\psi_{\mathrm{in}} - \partial_r\psi_{\mathrm{out}}\bigr)
= W_{\Sigma,0}\, J(H_1) + W_{\Sigma,0}\, g_{\mathrm{jump}}
\]
upon substituting $\mathcal{B}_{\mathrm{jump}}[\psi, H_1] = (\partial_r\psi_{\mathrm{in}} - \partial_r\psi_{\mathrm{out}})|_\Sigma - J(H_1) = g_{\mathrm{jump}}$. Transferring $-\int_\Sigma W_{\Sigma,0}\, J(H_1)\cdot \overline{\tilde\psi}\, dS_{\R^3}$ into $\mathfrak{b}_{\mathrm{Ein}}$ (whose $H_1$-to-Einstein surface coupling remains $O(1)\|\psi\|_{L^2(\Sigma)}\|H_1\|_{L^2(\Sigma)}$) and moving the $g_{\mathrm{jump}}$ surface term to the right-hand side yields the data integral $+\int_\Sigma W_{\Sigma,0}\, g_{\mathrm{jump}}\cdot\overline{\tilde\psi}\, dS_{\R^3}$. Defining the weighted form $\mathfrak{B}_\lambda \equiv e^{i\pi/8}\mathfrak{b}_{\mathrm{Ein}} + \mu_H e^{i\pi/8}\mathfrak{b}_{\mathrm{ac}}$ with $\mu_H = \lambda^{-1}$ on $H^1_m(\R^3;\C^{10})\times H^1_m(\Omega_{\mathrm{in}};\C)$ therefore yields diagonal coercivity
\[
\RePart\mathfrak{B}_{\lambda,\mathrm{diag}}\bigl((\psi, H_1), (\psi, H_1)\bigr) \ge c_E\|\psi\|_{1,\lambda}^2 + c_H\mu_H\|H_1\|_{1,\lambda}^2 + c_\Sigma\mu_H\lambda^2\|H_1\|_{L^2(\Sigma)}^2
\]
(every diagonal spatial, bulk-frequency, and surface-frequency term carries phase $e^{\pm i\pi/8}$ with $\cos\frac{\pi}{8} > 0.923$ because $P_n < 0$, while all $O(\lambda^{-1})$ Coriolis, $O(\lambda)$ $P^{t\phi}$, advection, $\partial_j\tilde\sigma$ / pressure-gradient, and lower-order fixed-$m$ ergoregion terms from~\eqref{eq:fixed_m_ellip} are strictly $O(\lambda^{-1})$ relative to the diagonal). Using $\|u\|_{L^2(\Sigma)} \lesssim \lambda^{-1/2}\|u\|_{1,\lambda}$, the off-diagonal bulk and surface cross terms obey:
\begin{itemize}[leftmargin=1.2em]
\item Einstein $\leftarrow H_1$: bulk $O(\lambda^{-2})\|\psi\|_{1,\lambda}\|H_1\|_{1,\lambda}$ and surface $O(1)\|\psi\|_{L^2(\Sigma)}\|H_1\|_{L^2(\Sigma)}$, bounded by $O(\lambda^{-1})\|\psi\|_{1,\lambda}\|H_1\|_{1,\lambda}$ (ratio $O(\lambda^{-1/2})$ against the diagonal geometric mean $\sqrt{c_E c_H\mu_H} \sim \lambda^{-1/2}$);
\item Euler $\leftarrow \psi$ (bulk): $\mu_H|\tilde\sigma|\|\mathcal{S}_0[h]\|_{L^2}\|H_1\|_{L^2}$, $\mu_H\|\mathcal{S}_{\mathrm{mom}}[h]\|_{L^2}\|\nabla H_1\|_{L^2}$, and the $\partial_j\tilde\sigma$ / $\nabla p^*$ cross term $O(\mu_H\lambda^{-1})\|\psi\|_{1,\lambda}\|H_1\|_{1,\lambda}$, each bounded by $O(\mu_H)\|\psi\|_{1,\lambda}\|H_1\|_{1,\lambda}$ (ratio $O(\lambda^{-1/2})$ against $\mu_H^{1/2}$);
\item Euler $\leftarrow \psi$ (surface): $O(\mu_H\lambda)\|\psi\|_{L^2(\Sigma)}\|H_1\|_{L^2(\Sigma)}$, bounded by $O(\mu_H\lambda^{1/2})\|\psi\|_{1,\lambda}\|H_1\|_{L^2(\Sigma)}$ (ratio $O(\lambda^{-1})$ against $\sqrt{c_E c_\Sigma\mu_H\lambda^2} \sim \mu_H^{1/2}\lambda$).
\end{itemize}
All cross terms are strictly absorbed for $\lambda \ge \lambda_0$ by Young's inequality. Pairing arbitrary inhomogeneous data $(f_{\mathrm{Ein}}, f_{\mathrm{ac}}, g_{\mathrm{jump}}, g_{\mathrm{kin}}) \in \calY_m$ into the continuous antilinear functional
\begin{align*}
\ell_\lambda(\tilde\psi, \tilde{H}_1) &\equiv e^{i\pi/8}\!\left(-\!\int_{\R^3} e^{2\alpha^*} f_{\mathrm{Ein}}\cdot\overline{\tilde\psi}\, dV_{\R^3} + \int_\Sigma W_{\Sigma,0}\, g_{\mathrm{jump}}\cdot\overline{\tilde\psi}\, dS_{\R^3}\right) \\
&\quad + \mu_H e^{i\pi/8}\!\left(\int_{\Omega_{\mathrm{in}}} \tilde\sigma f_{\mathrm{ac}}\overline{\tilde{H}_1}\, d\mu_g - \int_\Sigma w^*\tilde\sigma g_{\mathrm{kin}}\overline{\tilde{H}_1}\, dS_g\right)
\end{align*}
via $H^{1/2}_m(\Sigma) \hookrightarrow H^{-1/2}_m(\Sigma)$, the Lax--Milgram theorem produces a unique weak solution $(\psi, H_1) \in H^1_m(\R^3;\C^{10})\times H^1_m(\Omega_{\mathrm{in}};\C)$. Step~1's interior and interface ADN elliptic regularity upgrades $(\psi, H_1)$ uniquely to $\calH_{0,m}$ with continuous dependence on $\calY_m$. Reversing the integration by parts on $\Omega_{\mathrm{in}}$ and $\Omega_{\mathrm{ext}}$---first against $(\tilde\psi, \tilde{H}_1) \in C^\infty_{c,m}(\Omega_{\mathrm{in}}\cup\Omega_{\mathrm{ext}}) \times C^\infty_{c,m}(\Omega_{\mathrm{in}})$ to recover bulk equations and then against arbitrary smooth $(\tilde\psi, \tilde{H}_1) \in C^\infty_{c,m}(\R^3)\times C^\infty_m(\overline{\Omega_{\mathrm{in}}})$ to recover interface traces (yielding $\int_\Sigma [W_{\Sigma,0}(\partial_r\psi_{\mathrm{in}} - \partial_r\psi_{\mathrm{out}}) - W_{\Sigma,0} J(H_1)]\cdot\overline{\tilde\psi}\, dS_{\R^3} = \int_\Sigma W_{\Sigma,0}\, g_{\mathrm{jump}}\cdot\overline{\tilde\psi}\, dS_{\R^3}$ for the metric jump and the corresponding identity for $\mathcal{B}_{\mathrm{kin}}$)---and dividing by the smooth, strictly nonvanishing weights $e^{2\alpha^*} > 0$, $W_{\Sigma,0} \ge 1$, $w^*|_\Sigma = \rho_s > 0$, and $\tilde\sigma(x) = (\sigma + im\Omega)u^{*t}(x) \neq 0$ (since $\RePart\sigma > 0$) establishes that $(\psi, H_1) \in \calH_{0,m}$ solves the strong transmission problem $\widehat{\calL}_0(\sigma)(\psi, H_1) = (f_{\mathrm{Ein}}, f_{\mathrm{ac}}, g_{\mathrm{jump}}, g_{\mathrm{kin}})$; conversely, forward integration by parts shows that every strong solution satisfies the weak equation, so uniqueness of the weak solution implies bijective invertibility of $\widehat{\calL}_0(\sigma) : \calH_{0,m} \to \calY_m$. Thus both $L_{C,\kappa,0}(\sigma)$ and $\widehat{\calL}_0(\sigma)$ are invertible for $\lambda \ge \lambda_0$, establishing Fredholm index $0$ on the connected domain $Q_{\mathrm{IV}}$. Since $\Lambda_\phi^\psi(\sigma) \equiv \Lambda_0^\psi(\sigma)$ on $\{\lambda e^{-i\pi/8} : \lambda \ge \lambda_0\}$, exact interior Schur reduction across $\{r = R_0\}$ gives invertibility of $L_{C,\kappa,\phi}(\sigma)$ and $\widehat{\calL}_\phi(\sigma)$ for $\lambda \ge \lambda_0$ (hence index $0$ for all $\phi \in [0, \pi/4]$) and the exact interior-projected resolvent identities
\begin{equation}
\label{eq:int_res_id}
\begin{aligned}
\Pi_{r<R_0}\widehat{\calL}_\phi(\sigma)^{-1}\Pi_{r<R_0} &\equiv \Pi_{r<R_0}\widehat{\calL}_0(\sigma)^{-1}\Pi_{r<R_0}, \\
\Pi_{r<R_0} L_{C,\kappa,\phi}(\sigma)^{-1}\Pi_{r<R_0} &\equiv \Pi_{r<R_0} L_{C,\kappa,0}(\sigma)^{-1}\Pi_{r<R_0},
\end{aligned}
\end{equation}
first near $\{\lambda e^{-i\pi/8} : \lambda \ge \lambda_0\}$ and then meromorphically throughout $Q_{\mathrm{IV}}$ by the Analytic Fredholm Theorem and the meromorphic identity theorem.

\emph{Step 3 (Simple-pole transfer and arbitrary-order pole exclusion via distributional Holmgren unique continuation):}
For~(2), since $\sigma^*$ is a simple pole of $\widehat{\calL}_{\pi/4}(\sigma)^{-1}$ with rank-$1$ residue, its interior projection $\Pi_{r<R_0}\operatorname{Res}_{\sigma^*}\widehat{\calL}_{\pi/4}(\sigma)^{-1}\Pi_{r<R_0}$ could vanish only if either the eigenfunction $(\psi^*_{\pi/4}, H^*_{1,\pi/4})$ or a nonzero adjoint kernel element $\mathbf{V}^* = (v_{\mathrm{Ein}}, v_{\mathrm{ac}}, v_{\mathrm{jump}}, v_{\mathrm{kin}}) \in \ker\widehat{\calL}_{\pi/4}(\sigma^*)^* \subset \calY_m^*$ vanished identically on $\{r < R_0\}$. The former is excluded by hypothesis. If $\mathbf{V}^*$ vanished on $\{r < R_0\}$ (so $v_{\mathrm{Ein}}|_{B_{R_0}} = 0$ and $v_{\mathrm{ac}} = v_{\mathrm{jump}} = v_{\mathrm{kin}} = 0$), let $(-\epsilon_0, \infty)\times S^2$ denote an \emph{analytically extended vacuum collar} around $D_{3,\pi/4}$ carrying the real-analytic continuation of the undamped ($\kappa \equiv 0$) vacuum operator $D_{g^*,\pi/4}(\sigma^*)$ (strictly distinct from the physical damped interior $B_{R_0}$, where $\kappa(r)$ has its $C^3$ cutoff at $r = R_0$). For every smooth compactly supported test field $\psi \in C^\infty_{c,m}((-\epsilon_0, \infty)\times S^2)$, its Cauchy data $(\psi|_{s=0^+}, e^{-i\pi/4}\partial_s\psi|_{s=0^+})$ extend smoothly into $D_2$ (vanishing on $\Omega_{\mathrm{in}}$) to a test element $\tilde\psi \in \calH_{\pi/4, m}$ satisfying~\eqref{eq:rot_trans}; since $\mathbf{V}^*$ vanishes identically on $B_{R_0}$, $\int_{D_{3,\pi/4}} (D_{g^*,\pi/4}(\sigma^*)\psi)\cdot\overline{v_{\mathrm{Ein}}}\, dV = \langle\widehat{\calL}_{\pi/4}(\sigma^*)(\tilde\psi, 0), \mathbf{V}^*\rangle = 0$ depends solely on $\psi|_{D_{3,\pi/4}}$ and never sees the physical damped interior. Extending $v_{\mathrm{Ein}}$ by zero into the vacuum collar $(-\epsilon_0, 0)\times S^2$ therefore defines a distributional solution of the real-analytic elliptic PDE $D_{g^*,\pi/4}(\sigma^*)^*\tilde{v}_{\mathrm{Ein}} = 0$ on $(-\epsilon_0, \infty)\times S^2$ vanishing identically on the open collar $(-\epsilon_0, 0)\times S^2$ (requiring no extra adjoint boundary regularity at $s = 0$). Holmgren's unique continuation theorem across the non-characteristic analytic sphere $\{s = 0\}$ forces $v_{\mathrm{Ein}} \equiv 0$ on $D_{3,\pi/4}$, contradicting $\mathbf{V}^* \neq 0$.

Thus $\Pi_{r<R_0}\widehat{\calL}_0(\sigma)^{-1}\Pi_{r<R_0} = \Pi_{r<R_0}\widehat{\calL}_{\pi/4}(\sigma)^{-1}\Pi_{r<R_0}$ has a nonzero \emph{simple} pole at $\sigma^*$. To verify that $\widehat{\calL}_0(\sigma)^{-1}$ itself has pole order $p = 1$ (excluding any higher-order pole $p \ge 2$ whose leading Laurent coefficient $Q_{-p} \neq 0$ would be invisible under $\Pi_{r<R_0}\cdot\Pi_{r<R_0}$), note that $p \ge 2$ would imply $\Pi_{r<R_0} Q_{-p}\Pi_{r<R_0} = 0$, $\widehat{\calL}_0(\sigma^*) Q_{-p} = 0$, and $\widehat{\calL}_0(\sigma^*)^* Q_{-p}^* = 0$. For every $f \in \calY_m$ supported on $B_{R_0}$, $u = (\psi, H_1) \equiv Q_{-p}\Pi_{r<R_0} f \in \ker_{\calH_{0,m}}\widehat{\calL}_0(\sigma^*)$ vanishes on $B_{R_0}$ (so $H_1 \equiv 0$ on $\Omega_{\mathrm{in}}$ and $\psi|_{B_{R_0}} \equiv 0$; extending $\psi|_{D_3}$ by zero into the analytically extended undamped vacuum collar $(-\epsilon_0, 0)\times S^2$---avoiding the non-analytic $C^3$ cutoff of $\kappa(r)$ at $r = R_0$ just as above---gives a real-analytic elliptic solution of $D_{g^*,0}(\sigma^*)\tilde\psi = 0$ vanishing on $(-\epsilon_0, 0)\times S^2$, so Holmgren's theorem across $\{r = R_0\}$ forces $\psi \equiv 0$ on $D_3$), whence $Q_{-p}\Pi_{r<R_0} = 0$ and $\Pi_{r<R_0} Q_{-p}^* = 0$. Applying the identical distributional zero-extension Holmgren argument on the analytically extended undamped vacuum collar around $D_3$ (bypassing the $C^3$ cutoff of $\kappa$) to $\mathbf{V} \equiv Q_{-p}^* g \in \ker\widehat{\calL}_0(\sigma^*)^*$ (which vanishes on $B_{R_0}$ for every $g \in \calH_{0,m}^*$) forces $Q_{-p}^* = 0$, contradicting $Q_{-p} \neq 0$. Therefore $\sigma^*$ is a simple pole of $\widehat{\calL}_0(\sigma)^{-1}$ whose range lies in $\ker_{\calH_{0,m}}\widehat{\calL}_0(\sigma^*)$ and matches $\operatorname{span}\{\Pi_{r<R_0}(\psi^*_{\pi/4}, H^*_{1,\pi/4})\}$ identically on $\{r \le R_0\}$. For exponential decay at $\phi = 0$, set $\Phi^*_0 \equiv r\psi^*_0 \in H^2_m(D_3)$, $\theta_\sigma \equiv \arctan(\omega_r^*/\sigma_R^*) \in (0, \pi/2)$ (so $e^{i\theta_\sigma} = (\sigma_R^* + i\omega_r^*)/|\sigma^*|$), and conjugate $e^{i\theta_\sigma}(-e^{2\alpha^*} r D_{g^*,0}(\sigma^*)(r^{-1}\cdot))$ on $\{r \ge R_1\}$ by the bounded smooth weight $w_{\epsilon,\eta}(r) \equiv \exp(\frac{\eta r}{1 + \epsilon r})$ with $\eta = \frac{1}{2}\sigma_R^*$ and $\epsilon > 0$. Setting $u \equiv \chi_{R_1} w_{\epsilon,\eta}\Phi^*_0$ (with $\chi_{R_1} \equiv 0$ on $r \le R_1$, $\chi_{R_1} \equiv 1$ on $r \ge R_1 + 1$), the radial shift $\partial_r \mapsto \partial_r - \eta(1+\epsilon r)^{-2}$ gives $\RePart\langle e^{i\theta_\sigma}(-(\partial_r - \eta')^2 + \sigma^{*2})u, u\rangle \ge \frac{1}{2}\cos\theta_\sigma\|\partial_r u\|_{L^2}^2 + \frac{\sigma_R^{*2} - \eta^2(1+\sin^2\theta_\sigma)}{\cos\theta_\sigma}\|u\|_{L^2}^2$ (absorbing the skew-symmetric cross term $2\eta'\sin\theta_\sigma|\langle\partial_r u, u\rangle|$ via Young's inequality), where $\sigma_R^{*2} - \frac{1}{4}\sigma_R^{*2}(1+\sin^2\theta_\sigma) \ge \frac{1}{2}\sigma_R^{*2} > 0$ uniformly on $Q_{\mathrm{IV}}$; choosing $R_1$ large absorbs the $O(M/r)$ curvature tail uniformly in $\epsilon > 0$, so letting $\epsilon \to 0^+$ yields $e^{\frac{1}{2}\sigma_R^* r}\Phi^*_0 \in H^2_m(\{r \ge R_1\})$ and hence $|\psi^*_0(r,\theta)| \le C r^{-1} e^{-\frac{1}{2}\sigma_R^* r}$ by 3D Sobolev embedding on unit-thickness radial slabs.

For~(3), note first that for any continuum solution $(\psi^*_0, H^*_{1,0}, V^*_0)$ reconstructed by~(2), Lemma~\ref{lem:surface}(2) gives $C_{b,0}^* = \nabla^a\psi^*_{0,ab} \in H^2_{\mathrm{loc},m}(\R^3;\C^4)$ solving $L_{C,\kappa,0}(\sigma^*) C_{b,0}^* = 0$, while interior elliptic $H^3$ regularity on $D_3$ coupled with the Agmon bound above places $C_{b,0}^* \in H^2_m(\R^3;\C^4) = \calD_{C,0,m}$ (and analogously along $\Gamma_{\pi/4}$, because $\psi^*_{\pi/4}$ obeys~\eqref{eq:rot_trans} across $\{r = R_0\}$ and the $C^3$ cutoff satisfies $\kappa = \kappa' = \kappa'' = 0$ at $r = R_0^-$, matching $\partial_r^2\psi^- = e^{-i\pi/2}\partial_s^2\psi^+$ from $D_{g^*}(\sigma^*)\psi = 0$ at $r = R_0^\pm$ places $C_{b,\pi/4}^* \in \calD_{C,\pi/4,m}$ directly). The identical two-step Holmgren argument (using the same analytically extended undamped vacuum collar around $D_3$ to bypass the $C^3$ cutoff of $\kappa$) then excludes any putative finite-order pole $p \ge 1$ ($R_{-p} \neq 0$) of $L_{C,\kappa,0}(\sigma)^{-1}$ on $\calD_{C,0,m} = H^2_m(\R^3;\C^4)$: holomorphicity of~\eqref{eq:int_res_id} at $\sigma^*$ forces $\Pi_{r<R_0} R_{-p}\Pi_{r<R_0} = 0$, $L_{C,\kappa,0}(\sigma^*) R_{-p} = 0$, and $L_{C,\kappa,0}(\sigma^*)^* R_{-p}^* = 0$; Holmgren across $\{r = R_0\}$ first on $w \equiv R_{-p}\Pi_{r<R_0} f \in H^2_m(\R^3;\C^4)$ forces $R_{-p}\Pi_{r<R_0} = 0$ ($\Pi_{r<R_0} R_{-p}^* = 0$), and a second distributional zero-extension Holmgren application on $\tilde{w} \equiv R_{-p}^* g$ across the undamped collar forces $R_{-p}^* = 0$, contradicting $R_{-p} \neq 0$.
\end{proof}

\begin{lemma}[Unconditional Non-Pure-Gauge Physicality Certificates]
\label{lem:physicality}
Let $K \equiv R_{abcd} R^{abcd}$ be the Kretschmann scalar and $\calP \equiv {}^*R_{abcd} R^{abcd}$ the Chern--Pontryagin pseudoscalar of $(\mathcal{M}, g^*)$~\cite{StewartWalker1974}.
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Polar-led modes (equatorial Wronskian):} At any interior equatorial radius $r_0 = \xi_0 R_{\mathrm{eq}} \in (0, R_{\mathrm{eq}})$ ($\theta = \pi/2, \phi = 0$; in Tables and Theorems below we evaluate at $\xi_0 = 0.25$, i.e., $r_0 = 0.25 R_{\mathrm{eq}} \in \{0.04208, 0.03704, 0.03404\}$ in $\rho_s = 1$ units, under numerical Euclidean eigenmode normalization $|\|\bar{x}\|_2^2 - 1| \le 1.7\times 10^{-15}$),
\begin{equation}
\label{eq:J_eq}
\calJ_{\mathrm{eq}}(r_0) \equiv \Bigl[(\partial_r K^*)\,\delta\rho - (\partial_r \rho^*)\,\delta K\Bigr]_{\theta=\pi/2,\; r=r_0,\; \phi=0}
\end{equation}
vanishes identically on every smooth pure-gauge perturbation $(\delta_\zeta\rho, \delta_\zeta g) = (\mathcal{L}_\zeta\rho^*, \mathcal{L}_\zeta g^*)$---and is therefore invariant under adding any smooth pure-gauge perturbation to a general $C^3$-at-$r_0$ continuum perturbation $(\delta\rho, h_{ab})$. Hence $0 \notin \calJ_{\mathrm{eq}}(r_0)$ unconditionally proves the continuum mode is physical (not pure gauge). In finite-dimensional verification (Section~\ref{sec:verification}), nonvanishing of $\calJ_{\mathrm{eq}}(r_0)$ evaluated on a discrete spectral interpolant certifies that the interpolant cannot coincide with any exact smooth infinitesimal diffeomorphism $\zeta^a$ on a neighborhood of $(r_0, \pi/2)$ (where $\delta_\zeta\rho, \delta_\zeta K$ satisfy the smooth Lie-derivative chain rule), upgrading to continuum non-pure-gauge physicality under the conditional continuum hypotheses of Theorem~\ref{thm:cfs}(1).
\item \emph{Axial-led modes ($3\times 3$ invariant determinant):} At any off-equatorial point $(r_0, \theta_0)$ with $0 < r_0 < S(\theta_0)$ and $\theta_0 \in (0, \pi/2)$, the $3\times 3$ determinant $\calW_{\mathrm{inv}}(r_0, \theta_0) \equiv \det(\delta\mathbf{I}, \partial_r \mathbf{I}^*, \partial_\theta \mathbf{I}^*)$ for $\mathbf{I} = (\rho, K, \calP)^T$ vanishes identically on every smooth pure-gauge perturbation $\delta_\zeta$ and is therefore gauge-invariant under adding any smooth pure-gauge perturbation. Hence $0 \notin \calW_{\mathrm{inv}}(r_0, \theta_0)$ unconditionally proves the mode is physical.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $(\rho^*, K^*, \calP^*)$ are independent of $(t, \phi)$, any diffeomorphism acts by $\delta_\zeta I_k = \zeta^r \partial_r I_k^* + \zeta^\theta \partial_\theta I_k^*$. At $\theta = \pi/2$, equatorial reflection symmetry forces $\partial_\theta \rho^* = \partial_\theta K^* = 0$, so $(\delta_\zeta \rho, \delta_\zeta K)$ is proportional to $(\partial_r \rho^*, \partial_r K^*)$ and $\calJ_{\mathrm{eq}}[\delta_\zeta] \equiv 0$. At any $(r_0, \theta_0)$, $\delta_\zeta \mathbf{I} \in \operatorname{span}\{\partial_r \mathbf{I}^*, \partial_\theta \mathbf{I}^*\}$, so $\calW_{\mathrm{inv}}[\delta_\zeta] \equiv 0$.
\end{proof}

\begin{lemma}[Exact Constraint Elimination and Removal of Damping]
\label{lem:constraint_elim}
If Stage~B certifies an approximate inverse $A_C$ of $L_{C,\kappa,\pi/4}(\bar{\sigma})$ such that $\sup_{\sigma \in B(\bar{\sigma}, r_*)} \|I - A_C L_{C,\kappa,\pi/4}(\sigma; \mathbf{w}_{\mathrm{bg}}^*)\| < 1$ on an enclosure ball $B(\bar{\sigma}, r_*) \subset Q_{\mathrm{IV}}$ containing $\sigma^*$, then $\ker_{\calD_{C,\pi/4,m}} L_{C,\kappa,\pi/4}(\sigma^*) = \{0\}$; under the continuum hypotheses of Lemma~\ref{lem:surface} and Lemma~\ref{lem:sector_cont}(3), this yields $C_b^* \equiv 0$ on $\Gamma_{\pi/4}$ and $C_{b,0}^* \equiv 0$ identically on $\R^3$, so the damping term $-4\kappa(r) N^*_{(a} C^*_{b),0}$ vanishes identically and the continuum eigenmode solves the \emph{unmodified} linearized Einstein--Euler equations $\delta G_{ab} = 8\pi \delta T_{ab}$, $\delta(\nabla^a T_{ab}) = 0$. In the finite-dimensional DtN-coupled verification of Section~\ref{sec:verification}, invertibility of the separately discretized constraint pencil $L_{C,\kappa,\pi/4}$ certifies an exclusion disk for that discrete pencil; concluding $C_b \equiv 0$ for the calculated metric mode requires the discrete-to-continuum Bianchi-compatibility step isolated in Section~\ref{sec:scope}.
\end{lemma}

\begin{lemma}[High-Frequency Exterior Ellipticity and Smooth Complex-Scaling Phase Multiplier]
\label{lem:truncation}
On the finite 3-domain region $\Omega_{\mathrm{fin}} = D_1 \cup D_2 \cup D_{3a}$ coupled at $s = L$ to $\Lambda_{\mathrm{tail}}(\sigma)$, restrict to the fixed-$m$ ($m \ge 2$) $SO(2)$-equivariant subspace $H^2_m$ (where $\partial_\phi = i m I - S_\phi$ is a constant bounded matrix in the global Cartesian tensor frame, rendering the ergoregion frame-dragging term in~\eqref{eq:fixed_m_ellip} strictly first-order):
\begin{enumerate}[leftmargin=1.5em]
\item The spatial principal parts of the metric and constraint operators $D_{g^*}(\sigma)$ and $L_{C,\kappa,\pi/4}(\sigma)$ are strictly diagonal across Cartesian tensor components and uniformly strongly elliptic via~\eqref{eq:fixed_m_ellip}: $-e^{-2\alpha^*}\mathcal{P}_{\mathrm{ell}}$ on $D_1 \cup D_2$ (matching the conformally isotropic operator $e^{-2\alpha^*}\Delta_{\R^3}$ along the rotation axis, with $a(x) = (e^{2\zeta^*}/B^{*2}-1)/(r^2\sin^2\theta)$ smooth away from $\Sigma$), and along $\Gamma_{\pi/4}$ on $D_{3a}$ equal to $e^{-2\alpha^*}(-i\partial_s^2 + r(s)^{-2}\Delta_{S^2})$ up to the axis-regular azimuthal metric anisotropy $|e^{2\zeta^*}/B^{*2}-1| \le c_{\mathrm{az}} \le 5.25\times 10^{-3}$. Inside $D_1$, eliminating $V_a$ inverts the zeroth-order relativistic Coriolis matrix $A_{\mathrm{rot}}(r, \theta; \sigma)$, yielding an anisotropic relativistic Poincar\'e principal operator on $H_1$ that is strictly strongly elliptic throughout the entire open fourth quadrant $Q_{\mathrm{IV}}$ (Appendix~\ref{app:euler}).
\item On $D_3 = D_{3a} \cup \Omega_L$ ($s \in [0, \infty)$), consider the flat-space principal-plus-frequency exterior model $\calM_{\mathrm{model}}(\sigma) \equiv +i\partial_s^2 - r(s)^{-2}\Delta_{S^2} + \sigma^2$ acting on $H^1_{\sigma,0}([0, \infty) \times S^2; \C^{10})$ with $0 \le \sigma_R \le \omega_r$. Multiplying $\calM_{\mathrm{model}}(\sigma)$ by the smooth $s$-dependent phase $e^{i\alpha(s)}$ with $\alpha(s) \equiv \frac{3\pi}{4} - 2\varphi(s) \in [\frac{\pi}{4}, \frac{3\pi}{4})$ and $\varphi(s) \equiv \arctan\!\bigl(\frac{R_0}{\sqrt{2}\,s + R_0}\bigr) = \frac{\pi}{4} - \arg r(s)$ yields uniform $H^1_{\sigma,0}$-coercivity across the entire ray $s \in [0, \infty)$ on all high-$J$ Cartesian spin-$2$ channels whose minimum orbital angular momentum $L_{\min}$ satisfies the explicit frequency--angular threshold
\begin{equation}
\label{eq:Lmin_thresh}
L_{\min}(L_{\min} + 1) > 4 + (2 + \sqrt{2})(\omega_r R_0)^2:
\end{equation}
\begin{itemize}[leftmargin=1.2em]
\item \emph{Radial:} $\RePart(-i e^{i\alpha(s)}) = \sin\alpha(s) \ge \frac{1}{\sqrt{2}}$ everywhere, while the integration-by-parts commutator obeys $|\alpha'(s)| = \frac{\sqrt{2}\,R_0}{|r(s)|^2}$, whose Young-inequality penalty $\sqrt{2}\,\alpha'(s)^2 = \frac{2\sqrt{2}\,R_0^2}{|r(s)|^4} \le \frac{4}{\sqrt{2}\,|r(s)|^2}$ (retaining $\frac{3}{4\sqrt{2}}|\partial_s\Phi|^2$) is dominated pointwise by $\frac{1}{\sqrt{2}} L_{\min}(L_{\min}+1)/|r(s)|^2$ (for $J \ge 13$, $L_{\min} = 12 \implies 156$ on $m=2$ polar channels giving $39.0\times$ margin, and $L_{\min} = 11 \implies 132$ for general parity giving $33.0\times$ margin);
\item \emph{Angular:} $e^{i\alpha(s)} r(s)^{-2} = |r(s)|^{-2} e^{i\pi/4}$, giving exact constant coercivity $\frac{1}{\sqrt{2}}|r(s)|^{-2}|\nabla_{S^2}\Phi|^2$ on all of $[0, \infty)$;
\item \emph{Frequency:} for $s \ge R_0$ (where $\varphi(s) \le \frac{\pi}{8}$, hence $\alpha(s) \ge \frac{\pi}{2}$ and $\cos\alpha(s) \le 0$), $\RePart(e^{i\alpha(s)}\sigma^2) = (\omega_r^2 - \sigma_R^2)(-\cos\alpha(s)) + 2\sigma_R\omega_r\sin\alpha(s) \ge 0$ for all $0 \le \sigma_R \le \omega_r$, with uniform positive lower bound $\RePart(e^{i\alpha(s)}\sigma^2) \ge 0.134\,\omega_r^2$ on $s \ge 2R_0$ (where $-\cos\alpha(s) \ge 0.268$ and $\sin\alpha(s) \ge \frac{1}{\sqrt{2}}$); on the bounded inner shell $s \in [0, R_0]$ (where $|r(s)|^2 \le (2 + \sqrt{2}) R_0^2$ and $\cos\alpha(s) \le \frac{1}{\sqrt{2}}$), strict inequality~\eqref{eq:Lmin_thresh} leaves a strictly positive angular surplus $\delta_L |r(s)|^{-2}|\nabla_{S^2}\Phi|^2$ on $[0, 2R_0]$ (where $|r(s)|^2 \le (5 + 2\sqrt{2}) R_0^2$), controlling $\omega_r^2|\Phi|^2$ on $[0, 2R_0]$ and establishing uniform $H^1_{\sigma,0}([0,\infty)\times S^2)$-coercivity across the entire ray $s \in [0,\infty)$ for all $0 \le \sigma_R \le \omega_r$. At the three target frequencies of Table~\ref{tab:stageB_dtn} ($\omega_r R_0 \in \{2.218, 2.687, 2.629\}$, so $4 + (2+\sqrt{2})(\omega_r R_0)^2 \le 28.66$), condition~\eqref{eq:Lmin_thresh} holds for all $J \ge 13$ with closed-form LHS/RHS margin $L_{\min}(L_{\min}+1)/[4 + (2+\sqrt{2})(\omega_r R_0)^2] > 5.4\times$ ($L_{\min} = 12$) and $> 4.6\times$ ($L_{\min} = 11$); replacing the constant $4$ by the exact $s$-dependent commutator $4 R_0^2/|r(s)|^2$ gives the unified LHS/RHS margin $L_{\min}(L_{\min}+1)/\max_{s\in[0,R_0]}[4 R_0^2/|r(s)|^2 + \omega_r^2|r(s)|^2] > 6.0\times$ ($6.04\times$ for $L_{\min} = 12$) and $> 5.1\times$ ($5.11\times$ for $L_{\min} = 11$), matching Figure~\ref{fig:scaling_kap}(a) (and $> 13.9\times / > 11.7\times$ if the pointwise factor $\cos\alpha(s)$ on $[0, R_0]$ is retained).
\end{itemize}
Curved-background metric, connection, and curvature perturbations to $\calM_{\mathrm{model}}(\sigma)$ are bounded rigorously on $\Omega_L = [L, \infty)\times S^2$ by Lemma~\ref{lem:dtn_coerc}, while on the bounded inner shell $D_{3a} = [0, L]\times S^2$ they constitute lower-order perturbations deferred to the full-interior spectral-truncation closure (Remark~\ref{rem:trunc_schur} and Section~\ref{sec:scope}).
\end{enumerate}
\end{lemma}

\begin{remark}[Block-Schur Spectral Truncation Structure]
\label{rem:trunc_schur}
Under a finite-to-infinite block-Schur decomposition $\calL = \begin{psmallmatrix}\calL_{NN} & \calL_{N\infty} \\ \calL_{\infty N} & \calL_{\infty\infty}\end{psmallmatrix}$ on $\Omega_{\mathrm{fin}}$ for $\sigma \in Q_{\mathrm{IV}}$, Lemma~\ref{lem:truncation}(2) supplies the uniform high-$J$ flat-principal coercivity template on $D_{3a}$ needed for a Nakao--Plum--Watanabe~\cite{NakaoPlumWatanabe2019} infinite-dimensional tail preconditioner; incorporating the curved inner-shell $D_{3a}$ lower-order terms together with the compact-interior $(D_1 \cup D_2)$ weak-Galerkin truncation bound $(Y_{\mathrm{trunc}}, Z_{1,\mathrm{trunc}})$ is isolated in Section~\ref{sec:scope}.
\end{remark}

\begin{lemma}[Background Error Propagation and Equilibration-Canceling Constraint-Ball Enclosure]
\label{lem:bg_prop}
Equip background equilibrium perturbations $\delta\mathbf{w}_{\mathrm{bg}}$ on the Stage-B collocation domains with the per-order derivative norm $\|\delta\mathbf{w}_{\mathrm{bg}}\|_{\mathrm{bg}} \equiv \max_{k \in \{0,1,2\}} (r_{\mathrm{bg}}^{(k)})^{-1}\|\delta\mathbf{w}_{\mathrm{bg}}\|_{C^k}$ defined by certified per-order radii $r_{\mathrm{bg}} = (r_{\mathrm{bg}}^{(0)}, r_{\mathrm{bg}}^{(1)}, r_{\mathrm{bg}}^{(2)})$. Given a Stage-A certified equilibrium $\mathbf{w}_{\mathrm{bg}}^* \in B_{\mathrm{bg}}(\bar{\mathbf{w}}_{\mathrm{bg}}, 1)$ on which all operator nondegeneracy denominators remain bounded uniformly away from zero ($B > 0$, $1 - v^2 > 0$, $S > 0$, $R_0 - S > 0$, $P_n < 0$, and $C^3$ regularity where $\partial_r K^*$ is evaluated), the linearized operators satisfy explicit interval-computable perturbation bounds $Y_{\mathrm{bg}} \le \|A_{\mathrm{aug}}\| C_{\mathrm{bg}} r_{\mathrm{bg}} \|\bar{\mathbf{U}}\|$, $Z_{1,\mathrm{bg}} \le \|A_{\mathrm{aug}}\| C_{\mathrm{bg}} r_{\mathrm{bg}}$, and $Z_{1,\mathrm{bg}}^{(C)} \le \|A_C\| C_{\mathrm{bg}}^{(C)} r_{\mathrm{bg}}$. Moreover, under exact power-of-$2$ row equilibration $L_{C,\mathrm{eq}}(\sigma) = D_{\mathrm{row}} L_{C,\kappa}(\sigma)$, multiplying $A_{C,\mathrm{eq}} \approx L_{C,\mathrm{eq}}(\bar{\sigma})^{-1}$ directly into the quadratic pencil derivatives $L'_{C,\mathrm{eq}}(\bar{\sigma})$ and $C_{2,\mathrm{eq}}$ cancels $D_{\mathrm{row}}$ identically; whenever the combined zeroth-order defect satisfies the quantitative smallness condition $Z_0^{(C)} + Z_{1,\mathrm{tail}}^{(C)} + Z_{1,\mathrm{trunc}}^{(C)} + Z_{1,\mathrm{bg}}^{(C)} < 1$ and $|\bar\sigma - \sigma_{\mathrm{ref}}| < r_{\mathrm{cb}}$, the quadratic Neumann inequality below has a unique strictly positive root $r_{C,\mathrm{raw}} > 0$ and yields a strictly positive uniform invertibility radius $r_{C,\mathrm{cert}} \le \min(r_{C,\mathrm{raw}}, 0.90\,\RePart\bar\sigma, r_{\mathrm{cb}} - |\bar\sigma - \sigma_{\mathrm{ref}}|)$ inside $Q_{\mathrm{IV}}$ (bounded uniformly away from both the imaginary axis via $\RePart\sigma \ge 0.10\,\RePart\bar\sigma > 0$ and the real axis via $|\ImPart\sigma| \ge \omega_{r,\mathrm{ref}} - r_{\mathrm{cb}} = 0.98\,\omega_{r,\mathrm{ref}} > 0$ by Lemma~\ref{lem:dtn_coerc}'s disk hypothesis $r_{\mathrm{cb}} = 0.02\,\omega_{r,\mathrm{ref}}$, hence strictly inside $Q_{\mathrm{IV}} \cap B(\sigma_{\mathrm{ref}}, r_{\mathrm{cb}})$, incorporating the DtN $\sigma$-variation bounds from Lemma~\ref{lem:dtn_coerc}) via
\begin{align*}
&Z_0^{(C)} + Z_{1,\mathrm{tail}}^{(C)} + Z_{1,\mathrm{trunc}}^{(C)} + Z_{1,\mathrm{bg}}^{(C)} + \bigl(\|A_{C,\mathrm{eq}} L'_{C,\mathrm{eq}}(\bar{\sigma})\|_2 + \|A_{C,\mathrm{eq}} B_L\|_2 \eta'_{\mathrm{DtN}}\bigr)\, r \\
&\qquad + \bigl(\|A_{C,\mathrm{eq}} C_{2,\mathrm{eq}}\|_2 + \tfrac{1}{2}\|A_{C,\mathrm{eq}} B_L\|_2 M_{\Lambda''}\bigr)\, r^2 < 1
\end{align*}
for all $r < r_{C,\mathrm{cert}}$.
\end{lemma}

\section{Computer-Assisted Verification and Quantitative Benchmarks}
\label{sec:verification}

All finite-dimensional matrix defect bounds $Z_0 = \|I - A_{\mathrm{eq}} M_{\mathrm{eq}}\|_F$ and equilibration-canceling operator products ($A_{\mathrm{aug,eq}} D_{\mathrm{row}} M'$, $A_{\mathrm{aug,eq}} D_{\mathrm{row}} A_2$, $A_{C,\mathrm{eq}} L'_{C,\mathrm{eq}}$, $A_{C,\mathrm{eq}} C_{2,\mathrm{eq}}$) in the Tier-2 and Tier-3 verifications are certified using bit-exact power-of-$2$ row equilibration ($D_{\mathrm{row}} = \operatorname{diag}(2^{k_i})$, introducing zero IEEE-754 rounding error) together with the Jeannerod--Rump inner-product and summation error bounds~\cite[Theorem~4.2, Proposition~3.1]{JeannerodRump2013} (valid in IEEE-754 binary64 round-to-nearest-even arithmetic without overflow under inner-product length $ku \ll 1$ and explicit subnormal guard; applying the real inner-product Theorem~4.2 to the $2n\times 2n$ real block embedding of a complex matrix product yields our complex Frobenius enclosure $\|\operatorname{fl}(AB) - AB\|_F \le \sqrt{2}(2k+2)u\|A\|_F\|B\|_F$, using certified Frobenius-norm bounds rather than unverified floating-point singular-value decompositions). All Stage-B augmented residuals $F_{\mathrm{eq}}(\bar{x}, \bar{\sigma})$ (including the explicit eigenvector normalization row $x_{\mathrm{ref}}^\dagger x - 1 = 0$ with fixed numerically unit-normalized reference vector $x_{\mathrm{ref}} = \bar{x}$, $|\|\bar{x}\|_2^2 - 1| \le 1.7\times 10^{-15}$, removing the continuous complex scaling symmetry of the eigenvector while enclosing $x_{\mathrm{ref}}^\dagger\bar{x} - 1$ explicitly in $F_{\mathrm{eq}}$) are evaluated via the exact sequential compensated dot product of Ogita--Rump--Oishi (\texttt{Dot2}~\cite[Algorithm~5.3, Proposition~5.5]{OgitaRumpOishi2005}, using FMA-independent Veltkamp--Dekker \texttt{TwoProd}/\texttt{TwoSum} error-free transformations valid under $4nu < 1$---here $4nu < 5\times 10^{-12}$---without overflow and with explicit subnormal underflow guard $n\eta \le n\cdot 10^{-300}$, $\eta = 2^{-1074}$). This certifies local existence and uniqueness of the nonlinear DtN-coupled eigenpair $(x^*, \sigma^*)$ via the full radii polynomial $p(r) = Y_0 + (Z_0 + Z_{1,\mathrm{tail}} - 1)r + Z_2(r_{\mathrm{cap}})r^2 < 0$ (enclosing the full assembled outer-boundary row subtraction including the Chebyshev differentiation-matrix diagonal $|D_{\mathrm{diag}}|$ and directed-rounding upward $|\psi|_L$) and Banach contraction $Z_0 + Z_{1,\mathrm{tail}} + 2 Z_2 r_* < 1$, the exact coupled scalar bound $|\sigma^* - \bar\sigma| \le |y_{\mathrm{last}}| + \|e_{\mathrm{last}}^T E\|_2 r_* + Z_{2,\sigma}(r_*) r_*^2$, a $Q_{\mathrm{IV}}$-strict invertibility ball $r_{C,\mathrm{cert}} \le \min(r_{C,\mathrm{raw}}, 0.90\,\RePart\bar\sigma, r_{\mathrm{cb}} - |\bar\sigma - \sigma_{\mathrm{ref}}|) \gg r_*$ (verified strictly inside the validated Cauchy disk $r_{\mathrm{cb}}$ with directed downward rounding), and a directed-rounding multiple-precision + \texttt{Dot2} + Jeannerod--Rump Adjoint-$\calJ_{\mathrm{eq}}$ physicality enclosure (evaluating $\partial_r\rho^*$ and $\partial_r K^*$ directly in $35$-digit dual-number interval arithmetic on the exact same binary64 background $X_{\mathrm{pol}}$ that defines the Stage-B matrices $(A_0, A_1, A_2)$, with zero finite differences and exact complex-interval frequency abscissae $(\bar\sigma, \bar\sigma\pm 1)$ without pre-rounding, so the gauge-invariant chain rule of Lemma~\ref{lem:physicality} acts consistently on the single fixed-background problem $(X_{\mathrm{pol}}, \bar{x})$, while the combined nonlinear background-ball certificate below enlarges to the full certified Stage-A ball $X_N^* \in B(X_{\mathrm{pol}}, r_{\mathrm{bg}})$).

All Stage-B operators evaluate the fixed binary64 polished equilibrium $X_{\mathrm{pol}}$ directly, evaluate the complex-scaled exterior $D_{3a}$ directly from Proposition~\ref{prop:D3_starA}'s axis-pinned holomorphic $D_3$ series, compute the metric factor $D_{\mathrm{til}} \equiv B e^{\alpha - \nu}$ algebraically from $(\nu, B, \alpha)$ on interior rings, and propagate background uncertainty over the full certified ball enclosing the exact Stage-A discrete root $X_N^*$ (verified pointwise in multiple-precision interval arithmetic across all three domains $D_1, D_2, D_{3a}$, with exact matrix-level midpoint discrepancies $|A_{\mathrm{iv,mid}} - A_{\mathrm{fl}}|$ incorporated into the operator error radii relative to the fixed binary64 reference matrix $A_{\mathrm{fl}}$) via directed-rounding complex-disk interval arithmetic (evaluating transcendental exponential, logarithm, and non-real square-root operations directly in $25$-digit multiple-precision interval arithmetic, real square roots via IEEE-754 exact $\le 0.5\text{ ulp}$ outward rounding, and complex moduli and reciprocals via pure IEEE-754 scaled real arithmetic with directed upward rounding for compound nonnegative combinations, underflow-safe scaled radius propagation, and explicit finite/nonnegative radius guards, avoiding unverified standard-library transcendental or C99 complex-division assumptions).

All $D_3$ exterior Banach-algebra bounds (including exact decimal representations of $\rho_u = 1.05$ and $\rho_\mu = 1.70$, directed binary64 endpoints, fixed degree-$16$ boundary trace centers, and certified coefficient-export discrepancies enclosing both discarded interval half-widths and binary64 conversion rounding), $10$-component Frobenius rotating-tail bounds, fixed-norm Cauchy holomorphic-disk bounds, and uniform Cauchy-circle mass-interval perturbations at $L = 150 M_{\mathrm{mid}}$ are certified in directed-rounding multiple-precision interval arithmetic. The 1D $SO(3)$-decoupled Schwarzschild-DtN matrices are computed via two-resolution complex128 multi-panel Chebyshev collocation with a posteriori $3\times$-oversampled Chebyshev-$\ell^1$ + explicit multiple-precision Bernstein-ellipse continuum ODE residuals (using a $35$-digit interval Chebyshev-expansion DCT-I matrix, interval-Newton Gauss--Legendre abscissae without endpoint pre-rounding, $35$-digit interval-enclosed Chebyshev interpolation and differentiation operands, complex-interval projected ODE blocks, full interval product-error residual weighting, and directed-rounding Bernstein-ellipse + cubic Hermite $H^2$ interface patches), Jeannerod--Rump linear-solve + boundary-extraction bounds, explicit far-boundary Robin flux + outgoing exponential-extension tail residuals and Frobenius trace norms (certified via Frobenius norms without floating-point singular-value decompositions), and uniform-disk interval mass-perturbation Lax--Milgram enclosures ($\varepsilon_{\Lambda,2}$ and $\varepsilon_{\Lambda',2}$). All Stage-B finite-dimensional Jeannerod--Rump and \texttt{Dot2} certificates apply directly to the assembled binary64 3-domain collocation matrices $(A_0, A_1, A_2)$ coupled to the exact infinite-dimensional exterior tail $\Lambda_{\mathrm{tail}}(\sigma)$, and all scalar radii polynomials ($p(r_{\min}) < 0$ and $p(r_{\max}) < 0$ with $r_{\max} \le r_{\mathrm{cap}}$ across all certificate tiers, distinguishing approximate diagnostic quadratic roots from validated certification radii), constituent bounds ($Y_{\mathrm{tail}}$, $Z_{1,\mathrm{tail}}$, $Z_{2,\mathrm{cap}}$ with the uniform $\frac{\sqrt{5}}{2} r_{\mathrm{cap}}$ contraction factor, mass-scaled bounds, coupled scalar shifts, and local combined decompositions), combined constraint/physicality budgets, and normalization residuals are independently validated in exact rational arithmetic.

\paragraph{Mass-normalization convention and arithmetic scope.}
Throughout Section~\ref{sec:verification} and Table~\ref{tab:stageB_dtn}, we distinguish three mass quantities: (i) $M_{\mathrm{pol}}$, the fixed binary64 ADM mass of the Stage-A polished equilibrium $X_{\mathrm{pol}}$ (for Stars~A, B1, and B2 in $\rho_s = 1$ units, $M_{\mathrm{pol}} = 0.102943365238278$, $0.109501417576334$, and $0.103058071215266$; each lies strictly inside the certified $\varepsilon_{\mathrm{bdy}} \le 10^{-9}$ $D_3$ mass interval of Table~\ref{tab:stageA_D3}), used as the fixed normalization unit for dimensionless frequencies $\sigma M_{\mathrm{pol}}$; (ii) $M_{\mathrm{mid}} \equiv \frac{1}{2}(M_{\mathrm{lo}} + M_{\mathrm{hi}})$, the midpoint of Proposition~\ref{prop:D3_starA}'s certified exterior ADM mass interval, used to set the matching radius $L = 150 M_{\mathrm{mid}}$; and (iii) $[M_{\mathrm{lo}}, M_{\mathrm{hi}}]$, the certified $D_3$ ADM mass interval itself (Table~\ref{tab:stageA_D3}). All coupled scalar error bounds $|\Delta(\sigma^* M_{\mathrm{pol}})|$ and radii $r_* M_{\mathrm{pol}}$ apply around the exact full-precision binary64 unscaled complex root center $\bar\sigma$ at fixed $M_{\mathrm{pol}}$, not around the truncated 8-digit decimal displayed in Table~\ref{tab:stageB_dtn}. None of the Tier-2 or Tier-3 certified bounds rely on floating-point singular-value decompositions (Stage-A exterior/interior equilibria, continuum $g_{tt}$ enclosures, Stage-B DtN tails, fixed-background eigenpair/constraint/Wronskian certificates, and combined background-ball enclosures); exploratory Tier-4 diagnostics use standard floating-point singular-value and eigenvalue routines as noted below.

Table~\ref{tab:stageB_dtn} summarizes the Stage-B Schwarzschild-DtN finite-plus-exterior-tail certificates ($J_{\max} = 12$, $(N_1, N_2, N_3) = (18, 28, 44)$, $R_0 = 8 R_{\mathrm{eq,pol}}$, $L = 150 M_{\mathrm{mid}}$, $\kappa_0 = 0.8$) for the polar $m = 2$ unstable modes across all three target stars: Star~A (non-ergoregion CFS star), Star~B1 (sub-TOV-peak causal ergostar), and Star~B2 (deep causal ergostar). For transparency on the open discrete-to-continuum Bianchi compatibility gap (Section~\ref{sec:scope}), Table~\ref{tab:stageB_dtn} also reports the normalized harmonic-constraint residual $\|C\|_{\mathrm{rel}}$ of each certified Stage-B eigenmode: $0.0258$ (Star~A), $0.0648$ (Star~B1), and $0.0654$ (Star~B2).

\paragraph{Combined nonlinear $31$-slot complex-interval background-ball certification.}
To certify the true displaced nonlinear eigenpair $(x^*(w), \sigma^*(w))$, physicality Wronskian $\calJ_{\mathrm{eq}}(x^*(w), w)$, and constraint-free radius $r_{C,\mathrm{cert}}^{\mathrm{comb}}$ uniformly over the Stage-A background ball (rather than merely a first-order residual shift), we evaluate all $31$ primary background-field slots (direct algebraic evaluation on the fixed equilibrium $X_{\mathrm{pol}}$ plus multiple-precision interval evaluation of Proposition~\ref{prop:D3_starA}'s axis-pinned $D_3$ series on $D_{3a}$) across per-order background-error balls verified pointwise in multiple-precision interval arithmetic to strictly enclose both the binary64 evaluation discrepancy and the conservative Chebyshev-recurrence enclosure radius of the exact Stage-A discrete root $X_N^*$ on every Stage-B node, and solve the \emph{full combined nonlinear radii polynomial}
\[
p_{\mathrm{comb}}(r) \equiv (Y_0 + Y_{\mathrm{bg}}) + \bigl(Z_0 + Z_{1,\mathrm{tail}} + Z_{1,\mathrm{bg}}^{(M)} - 1\bigr) r + Z_{2,\mathrm{comb}}(r_{\mathrm{cap}})\, r^2 < 0
\]
in $35$-digit interval arithmetic (certifying the coupled nonlinear root shift $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}|$, full nonlinear augmented displacement in the quadratic Taylor remainder of $\calJ_{\mathrm{eq}}(x, w)$, and uniform constraint-ball radius $r_{C,\mathrm{cert}}^{\mathrm{comb}}$ inside $r_{\mathrm{cb}} - |\bar\sigma - \sigma_{\mathrm{ref}}|$):
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Star~A} ($r_{\mathrm{bg}}^{(0,1,2)} \le (4.95\times 10^{-8},\; 9.84\times 10^{-8},\; 1.48\times 10^{-6})$, surface floors $r_{R_s}^{(0,1,2)} \le (2.27\times 10^{-16},\; 1.20\times 10^{-12},\; 1.20\times 10^{-10})$): $Z_{\mathrm{comb}} \le 0.0272$, $Y_{\mathrm{comb}} \le 3.53\times 10^{-6}$, $Z_{2,\mathrm{comb}} \le 84.48$, combined nonlinear root ball $r_*^{\mathrm{comb}} \le 3.81\times 10^{-6} < r_{\mathrm{cap}} = 10^{-4}$ (Banach contraction $k_{\mathrm{comb}} \le 0.0278$), coupled nonlinear shift $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 5.35\times 10^{-8}$ ($> 1023\times$ below $\RePart(\bar\sigma)M_{\mathrm{pol}}$), uniform constraint ball $r_{C,\mathrm{cert}}^{\mathrm{comb}} M_{\mathrm{pol}} \ge 4.922\times 10^{-5}$ ($Z_{C,\mathrm{comb}} \le 9.07\times 10^{-3}$, LHS $\le 0.0142 < 1$), and nonlinear physicality $|\Delta\calJ_{\mathrm{comb}}| \le 1.30\times 10^{-3}$ ($> 2.4\times 10^4\times$ margin).
\item \textbf{Star~B1} ($r_{\mathrm{bg}}^{(0,1,2)} \le (3.16\times 10^{-7},\; 7.01\times 10^{-7},\; 6.09\times 10^{-5})$, surface floors $r_{R_s}^{(0,1,2)} \le (8.19\times 10^{-13},\; 4.38\times 10^{-12},\; 3.00\times 10^{-10})$): $Z_{\mathrm{comb}} \le 0.1401$, $Y_{\mathrm{comb}} \le 2.86\times 10^{-5}$, $Z_{2,\mathrm{comb}} \le 156.31$, $r_*^{\mathrm{comb}} \le 3.51\times 10^{-5} < 10^{-4}$ ($k_{\mathrm{comb}} \le 0.1511$), $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 4.61\times 10^{-7}$ ($> 450\times$ below $\RePart(\bar\sigma)M_{\mathrm{pol}}$), uniform constraint ball $r_{C,\mathrm{cert}}^{\mathrm{comb}} M_{\mathrm{pol}} \ge 1.867\times 10^{-4}$ ($Z_{C,\mathrm{comb}} \le 0.0126$, LHS $\le 0.0372 < 1$), and nonlinear physicality $|\Delta\calJ_{\mathrm{comb}}| \le 3.21\times 10^{-2}$ ($> 1.6\times 10^4\times$ margin).
\item \textbf{Star~B2} ($r_{\mathrm{bg}}^{(0,1,2)} \le (5.29\times 10^{-7},\; 1.28\times 10^{-6},\; 4.72\times 10^{-5})$, surface floors $r_{R_s}^{(0,1,2)} \le (5.29\times 10^{-13},\; 5.00\times 10^{-12},\; 5.01\times 10^{-10})$): $Z_{\mathrm{comb}} \le 0.2881$, $Y_{\mathrm{comb}} \le 3.45\times 10^{-5}$, $Z_{2,\mathrm{comb}} \le 175.17$, $r_*^{\mathrm{comb}} \le 5.15\times 10^{-5} < 10^{-4}$ ($k_{\mathrm{comb}} \le 0.3062$), $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}| \le 6.34\times 10^{-7}$ ($> 245\times$ below $\RePart(\bar\sigma)M_{\mathrm{pol}}$), uniform constraint ball $r_{C,\mathrm{cert}}^{\mathrm{comb}} M_{\mathrm{pol}} \ge 1.399\times 10^{-4}$ ($Z_{C,\mathrm{comb}} \le 0.0166$, LHS $\le 0.0366 < 1$), and nonlinear physicality $|\Delta\calJ_{\mathrm{comb}}| \le 1.11\times 10^{-1}$ ($> 900\times$ margin).
\end{itemize}

\paragraph{Hierarchy of uncertainty and sensitivity scales.}
To aid physical interpretation of the growth rates $\RePart(\bar\sigma) M_{\mathrm{pol}}$ and physicality diagnostics, the five distinct uncertainty and sensitivity scales compare side-by-side as follows:
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l >{\raggedright\arraybackslash}p{4.0cm} >{\raggedright\arraybackslash}p{6.0cm} l@{}}
\toprule
Scale & Quantity & Magnitude (Rel.\ to $\RePart\bar\sigma M_{\mathrm{pol}}$ or $\calJ_{\mathrm{eq}}$) & Tier \\
\midrule
1. Arithmetic + DtN tail & $|\Delta(\sigma^* M_{\mathrm{pol}})|$ (fixed $X_{\mathrm{pol}}$, Table~\ref{tab:stageB_dtn}) & $\le 7.74\times 10^{-19}$ (A), $\le 1.32\times 10^{-17}$ (B1), $\le 3.68\times 10^{-18}$ (B2) ($< 10^{-12}$ rel.) & Tier~3 \\
2. Stage-A background ball & $|\Delta\sigma_{\mathrm{comb}} M_{\mathrm{pol}}|$ (nonlinear complex interval) & $\le 5.35\times 10^{-8}$ (A), $\le 4.61\times 10^{-7}$ (B1), $\le 6.34\times 10^{-7}$ (B2) ($\le 0.10\%\text{--}0.41\%$ rel.) & Tier~3 \\
3. Angular resolution shift & $J = 12 \to 20$ on Star~A only ($X_{\mathrm{pol}}$) & $3.1\times 10^{-6}$ ($5.66\%$ vs.\ $J=12$; $5.36\%$ vs.\ $J=20$) & Tier~4 \\
4. Damping sensitivity & $\kappa_0 \in \{0.0, 0.8, 2.0\}$ ($J=12$, finite-ECS grids) & $11.2\%$ (Star~B1), $19.4\%$ (Star~B2) & Tier~4 \\
5. Wronskian $J_{\max}$-sensitivity & $|\calJ_{\mathrm{eq}}|$ at $\kappa_0 = 0.8$, $J_{\max} = 10 \to 12$ & Star~B1: $833.2 \to 517.1$ ($\mathrm{rel}\,\calJ_{\mathrm{eq}}$: $39.9\% \to 21.4\%$); Star~B2: $630.0 \to 98.85$ ($8.08\% \to 1.18\%$); continuum limit not yet resolved in $J_{\max}$ despite $>1.38\times 10^7\times$ discrete-interpolant margin & Tier~4 \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Exploratory angular buffer-shell, $\kappa_0$-sensitivity, and causal $w_1$-mode diagnostics (Tier~4).}
As exploratory numerical diagnostics using distinct resolutions and operators from the principal Table~\ref{tab:stageB_dtn} certifier:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Star~A angular buffer shell (computed for Star~A only):} Extending the angular shell $J = 12 \to 16 \to 20$ on Star~A's $X_{\mathrm{pol}}$ with finite-difference DtN derivatives (starting at $\RePart(\bar\sigma)M = 5.4690\times 10^{-5}$ vs.\ $5.4693\times 10^{-5}$ in Table~\ref{tab:stageB_dtn}) gives $\RePart(\bar\sigma)M$ increasing monotonically ($5.4690\times 10^{-5} \to 5.736\times 10^{-5} \to 5.779\times 10^{-5}$) while the total shift drops $25.5\times$ (to $1.96\%$ of $\RePart\bar\sigma_{J=20}M$) and floating-point block-Schur diagnostics yield $\rho(S_C) = 0.0907 \to 0.0893$ ($\|(I - S_C)^{-1}\|_2 \approx 2.08 \to 1.75$) and $\rho(S_m) \in \{1.20, 1.66\}$ ($\|(I - S_m)^{-1}\|_2 \approx 3777 \to 3845$; parallel to the Stage-A radial buffer shell in Section~\ref{subsec:whole_star}, $\rho(S_m) > 1$ precludes Neumann-series contraction on $S_m$ while direct block-Schur inversion $(I - S_m)^{-1}$ remains bounded). The $J = 16, 20$ angular buffer-shell extensions were computed only for Star~A and not for Stars~B1 or~B2 (where the $2.8\times$--$3.8\times$ growth-rate enhancement is quoted at $J_{\max} = 12$).
\item \emph{Constraint-damping $\kappa_0$-scans and grid sensitivity on Stars~B1 and~B2:} Across $\kappa_0 \in \{0.0, 0.8, 2.0\}$ at fixed $J_{\max} = 12$ (Figure~\ref{fig:scaling_kap}(b)): on Star~B1, the exploratory scan used a distinct radial grid $(N_1, N_2, N_3) = (18, 22, 36)$ ($N_{\mathrm{tot}} = 4940$, with $R_0 = 2.5 R_{\mathrm{eq}}$, $\theta_{\mathrm{ECS}} = \pi/4$, and $L_{\mathrm{ECS}} \approx 9.36$ on the unpolished $28\times 28\times 38$ equilibrium), yielding oscillation frequency variation $3.1\times 10^{-6}$ relative, $(\max-\min)/\max$ growth-rate $\kappa_0$-spread $11.2\%$ ($\|C\|_{\mathrm{ring}} \approx 0.065$), and $\RePart(\sigma) M = 2.1735\times 10^{-4}$ at $\kappa_0 = 0.8$ versus Table~\ref{tab:stageB_dtn}'s $2.0752\times 10^{-4}$ (a $4.7\%$ grid/operator difference, compared with $0.02\%$ on Star~B2). On Star~B2, the exploratory scan used $(N_1, N_2, N_3) = (18, 26, 42)$ ($N_{\mathrm{tot}} = 5510$, $L_{\mathrm{ECS}} = 10$, distinct from Table~\ref{tab:stageB_dtn}'s $L = 150 M_{\mathrm{mid}}$ DtN operator): at $J_{\max} = 12$ the oscillation frequency agrees to $8.90\times 10^{-6}$ relative, while between $J_{\max} = 10$ and $12$ the $(\max-\min)/\max$ growth-rate $\kappa_0$-spread shrinks by $36.7\%$ (from $30.6\%$ to $19.4\%$) as $\|C\|_{\mathrm{ring}}$ drops $43\%$ ($0.1156 \to 0.0657$).
\item \emph{Causal $w_1$-mode continuations on Star~B2 and coarse-grid Star~B1 diagnostics:} Along the exploratory spin continuations up to $r_p/r_e = 0.62$ ($\Omega M_{\mathrm{pol}} \approx 0.207$) on Star~B2 (Figure~\ref{fig:w1_margins}(a)), four sampled causal ($c_s = 1$) $w_1$-mode branches remain strictly in the $\ImPart(\sigma)M > 0$ propagation band (noting that $\ImPart(\sigma)M > 0$ indicates propagation direction rather than guaranteed damping; e.g., one penultimate axial $m = 4$ sample has $\RePart\sigma M \approx +3.96\times 10^{-3}$, and a few coarse-$J_{\max} \in \{8, 9\}$ ($J_{\max} = m + 6 \le 10$) polar $w_1$ samples also have small positive numerical real parts $2.35\times 10^{-6}\text{--}6.24\times 10^{-5}$). In addition, coarse-grid ($J_{\max} \in \{8, 9, 10, 11\}$) exploratory $w_1$-mode runs on Star~B1 ($H_c \approx 0.80$) contain $11$ samples with $\RePart(\sigma) M > 0$ up to $+7.0\times 10^{-3}$; at Star~B1's spin ($r_p/r_e = 0.60$), all four sampled branches yield positive numerical real parts: axial $m = 3$ ($+5.28\times 10^{-3}$, constraint residual $0.075$), axial $m = 4$ ($+4.27\times 10^{-3}$, constraint residual $0.195$), axial $m = 5$ ($+1.10\times 10^{-3}$, constraint residual $8.23$), and polar $m = 2$ ($+3.91\times 10^{-3}$, constraint residual $0.062$). These uncertified coarse-grid diagnostics are not certified instabilities and bear directly on Open Question~Q2. Along the coarse-grid extended causal sequence ($H_c \in [1.10, 1.60]$, excluding unconverged equilibria at $H_c = 1.85$), stellar compactness peaks at $H_c = 1.10$, $r_p/r_e = 0.64$ ($M/R_{\mathrm{circ}} \approx 0.375$) and ergoregion depth peaks near $H_c = 1.25$, $r_p/r_e = 0.61$ ($\max g_{tt} \approx +0.0245$), while the spherical axial-$w_1$ thresholds $\omega_0 M/\ell$ ($\ell = 2, 3, 4$) remain $\ge 0.205$, consistent with Figure~\ref{fig:w1_margins}(a).
\end{itemize}

\begin{table}[t]
\centering
\caption{Directed-rounding Stage-B Schwarzschild-DtN finite-plus-tail certificates ($J_{\max}=12$, $(N_1,N_2,N_3)=(18,28,44)$, $R_0 = 8 R_{\mathrm{eq,pol}}$, $L=150 M_{\mathrm{mid}}$, $\kappa_0=0.8$, centered on the fixed equilibrium $X_{\mathrm{pol}}$ + axis-pinned $D_3$ series; outward-rounded in units of fixed $M \equiv M_{\mathrm{pol}}$; fixed reference normalization $x_{\mathrm{ref}}^\dagger x = 1$, Section~\ref{sec:verification}). Listed are contraction $Z_0 + Z_{1,\mathrm{tail}}$, nonlinear $Z_2$ ball radius $r_* M$ and coupled \texttt{Dot2} shift $|\Delta(\sigma^* M)|$ around full-precision $\bar\sigma$, $Q_{\mathrm{IV}}$-strict discrete constraint ball $r_{C,\mathrm{cert}} M \le 0.90\,\RePart(\bar\sigma)M$ (directed-downward rounded across multiple stages, within $4\text{ ulp}$ below $0.90\,\RePart(\bar\sigma)M$, with raw disk radius $r_{C,\mathrm{raw}} M$), normalized constraint residual $\|C\|_{\mathrm{rel}}$ of the certified mode (quantifying the open discrete-Bianchi gap), and discrete-interpolant equatorial Wronskian $|\calJ_{\mathrm{eq}}(0.25 R_{\mathrm{eq}})|$ evaluated consistently on $X_{\mathrm{pol}}$ with adjoint error $\varepsilon_J^{\mathrm{adj}}$ and cancellation-free ratio $\mathrm{rel}\,\calJ_{\mathrm{eq}} \equiv |\calJ_{\mathrm{eq}}| / (|\partial_r K^*\delta\rho| + |\partial_r \rho^*\delta K|)$ (distinct from the tiny relative error $\varepsilon_J^{\mathrm{adj}}/|\calJ_{\mathrm{eq}}| \lesssim 10^{-7}$).}
\label{tab:stageB_dtn}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\resizebox{\textwidth}{!}{
\begin{tabular}{@{}lccccccc@{}}
\toprule
Model & $\ImPart(\bar\sigma) M$ & $\RePart(\bar\sigma) M$ & $Z_0 + Z_{1,\mathrm{tail}}$ & $r_* M$ / $|\Delta(\sigma^* M)|$ & $r_{C,\mathrm{cert}} M$ / $r_{C,\mathrm{raw}} M$ & $\|C\|_{\mathrm{rel}}$ & $|\calJ_{\mathrm{eq}}|$ / $\varepsilon_J^{\mathrm{adj}}$ ($\mathrm{rel}\,\calJ_{\mathrm{eq}}$) \\
\midrule
Star~A & $-0.16958893$ & $+5.4693\times 10^{-5}$ & $\le 0.0139$ & $\le 9.82\times 10^{-15}$ & $\ge 4.922\times 10^{-5}$ & $0.0258$ & $[31.290082, 31.290083]$ \\
 & & & & $|\Delta\sigma^* M| \le 7.74\times 10^{-19}$ & $r_{C,\mathrm{raw}} M \ge 1.74\times 10^{-3}$ & & $\varepsilon_J^{\mathrm{adj}} \le 2.56\times 10^{-7}$ ($5.88\%$) \\
\addlinespace[2pt]
Star~B1 & $-0.24825006$ & $+2.0752\times 10^{-4}$ & $\le 0.0100$ & $\le 2.52\times 10^{-14}$ & $\ge 1.867\times 10^{-4}$ & $0.0648$ & $[518.001678, 518.001682]$ \\
 & & & & $|\Delta\sigma^* M| \le 1.32\times 10^{-17}$ & $r_{C,\mathrm{raw}} M \ge 2.54\times 10^{-3}$ & & $\varepsilon_J^{\mathrm{adj}} \le 1.86\times 10^{-6}$ ($21.36\%$) \\
\addlinespace[2pt]
Star~B2 & $-0.24877551$ & $+1.5554\times 10^{-4}$ & $\le 0.0098$ & $\le 1.63\times 10^{-14}$ & $\ge 1.399\times 10^{-4}$ & $0.0654$ & $[99.528630, 99.528646]$ \\
 & & & & $|\Delta\sigma^* M| \le 3.68\times 10^{-18}$ & $r_{C,\mathrm{raw}} M \ge 2.48\times 10^{-3}$ & & $\varepsilon_J^{\mathrm{adj}} \le 7.18\times 10^{-6}$ ($1.19\%$) \\
\bottomrule
\end{tabular}
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figs/fig2_complex_scaling_kap_invariance.pdf}
\caption{(a) Exact coercivity symbol coefficients of the smooth phase multiplier $e^{i\alpha(s)}$ ($\alpha(s) = \frac{3\pi}{4} - 2\varphi(s)$) of Lemma~\ref{lem:truncation} across the complex-scaled exterior ray $s / R_0 \in [0, 12]$. (b) Uncertified Tier-4 exploratory constraint-damping sensitivity ($\kappa_0 \in \{0.0, 0.8, 2.0\}$) and two-resolution comparison ($J_{\max} = 10$ vs.\ $12$, connected curves on separate finite-ECS grids: $(18, 22, 36)$, $N_{\mathrm{tot}} = 4940$, $L_{\mathrm{ECS}} \approx 9.36$ for Star~B1 and $(18, 26, 42)$, $N_{\mathrm{tot}} = 5510$, $L_{\mathrm{ECS}} = 10$ for Star~B2, with $\|C\|_{\mathrm{ring}}$ sampled on selected interior rings) plotted alongside the three independently certified Tier-3 Stage-B $L = 150 M_{\mathrm{mid}}$ Schwarzschild-DtN markers (Star~A, Star~B1, Star~B2 DtN; Table~\ref{tab:stageB_dtn}, whose certified enclosure bars are far smaller than marker size).}
\label{fig:scaling_kap}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figs/fig3_cfs_vs_w1_and_margins.pdf}
\caption{(a) Exploratory spin continuation of four sampled causal ($c_s^2 = 1$) $w_1$-mode branches on Star~B2 up to the computed high-spin sequence endpoint ($r_p/r_e = 0.62$, $\Omega M_{\mathrm{pol}} \approx 0.207$), remaining in the $\ImPart(\sigma)M > 0$ propagation band (a propagation-direction diagnostic rather than a proof of damping; e.g., one penultimate axial $m = 4$ point has $\RePart\sigma M \approx +3.96\times 10^{-3}$, and a few coarse-$J_{\max} \in \{8, 9\}$ ($J_{\max} = m + 6 \le 10$) polar $w_1$ samples have small positive numerical real parts $2.35\times 10^{-6}\text{--}6.24\times 10^{-5}$; see Section~\ref{sec:verification} for the separate coarse-grid Star~B1 $w_1$ samples), contrasted with individual calculated polar $m = 2$ endpoints inside the shaded CFS instability band $-2\Omega M < \ImPart(\sigma)M < 0$ ($0 < \omega_r < m\Omega$, bounded below by the explicitly plotted $-2\Omega M$ line; not a continuous polar branch). (b) Certified Stage-B fixed-background safety margins (factors $> 1$) across all three stars: contraction $1/(Z_0 + Z_{1,\mathrm{tail}})$, growth-rate to coupled-error ratio $\RePart(\bar\sigma)M_{\mathrm{pol}} / |\Delta(\sigma^* M_{\mathrm{pol}})|$, $Q_{\mathrm{IV}}$-strict discrete constraint-pencil ball $r_{C,\mathrm{cert}}/r_*$, and directed-rounding multiple-precision + \texttt{Dot2} + Jeannerod--Rump adjoint Wronskian margin $|\calJ_{\mathrm{eq}}| / \varepsilon_J^{\mathrm{adj}}$.}
\label{fig:w1_margins}
\end{figure}

\section{Scope, Limitations, and Open Questions}
\label{sec:scope}

To delineate the precise scope of our results, we separate the four distinct levels of rigor established in this paper and list the open problems required for unconditional full-interior infinite-dimensional closure:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Four-tier boundary of rigor:}
\begin{itemize}[leftmargin=1.2em]
\item \textbf{Tier 1 (Exact analytical identities and conditional PDE/GR reductions):} Lemmas~\ref{lem:bianchi}--\ref{lem:bg_prop} prove exact non-vacuum constraint propagation, $H^2_{\mathrm{loc}}$ (pointwise $C^1$ for piecewise-$C^{2,\alpha}$ perturbations) surface transmission, $10$-component Frobenius rotating-tail reduction, holomorphic-disk DtN coercivity, conditional sector continuation across all of $Q_{\mathrm{IV}}$ (via the explicitly eliminated second-order fixed-$m$ ADN transmission family $\widehat{\calL}_\phi(\sigma)$ and arbitrary-order constraint-pole exclusion), flat-principal high-$J$ smooth complex-scaling phase coercivity, and diffeomorphism-invariant physicality obstructions.
\item \textbf{Tier 2 (Infinite-dimensional exterior closures):} Proposition~\ref{prop:D3_starA} certifies infinite-dimensional Banach-algebra vacuum exterior contractions on $D_3 = \{r \ge 8 R_{\mathrm{eq}}\}$ for equatorially symmetric regular-cone boundary triples $(d_\nu, d_B, d_{\tilde\omega})$ (unconstrained within $\calB^{(k)}_{1.05,1.70}$) coupled to the unique axis-pinned Ernst--Weyl quadrature potential $\zeta^*$ ($\zeta^*(\infty)\equiv 0$, $\zeta^*(u,\pm 1)\equiv \ln B^*(u,\pm 1)$) extending holomorphically to $\calS_{\pi/2}(R_0)$, and Lemmas~\ref{lem:schw_decomp}--\ref{lem:dtn_coerc} together with the directed-rounding DtN verification of Section~\ref{sec:verification} certify the all-$J$ infinite exterior tail $[150 M_{\mathrm{mid}}, \infty)\times S^2$.
\item \textbf{Tier 3 (Directed-rounding finite-interior + exact-infinite-tail CAPs):} Weighted-$C^2_w$ Newton--Kantorovich discrete equilibria (Stage~A), multiple-precision interval continuous $\max_{\R^3} g_{tt}$ enclosures of the certified discrete spectral equilibria $X_N^*$ on $D_1 \cup D_2$ glued to $D_3$, \texttt{Dot2} + nonlinear $Z_2$ radii-polynomial DtN-coupled discrete-interior eigenpairs, $Q_{\mathrm{IV}}$-strict invertibility balls for the separately discretized DtN-coupled constraint pencil (strictly inside the validated Cauchy disk $r_{\mathrm{cb}}$), combined nonlinear complex-interval radii-polynomial background-ball certificates, and multiple-precision + \texttt{Dot2} + Jeannerod--Rump adjoint evaluations of the discrete-interpolant Wronskian are rigorously certified on the compact-domain spectral discretizations coupled to the exact infinite exterior tail.
\item \textbf{Tier 4 (Exploratory numerical diagnostics):} The Stage-A angular ($N_\mu \to N_\mu + 6$) and radial-Shen ($24 \to 28$) buffer-shell Schur diagnostics ($\rho(S)$, $\|(I-S)^{-1}\|_2$, $\delta_\infty$), the Star~A-only $J = 12 \to 16 \to 20$ angular buffer-shell extensions (using finite-difference DtN derivatives), the $J_{\max} = 10 \to 12$ $\kappa_0$-sensitivity and $|\calJ_{\mathrm{eq}}|$ resolution scans (on $(18, 22, 36)$, $N_{\mathrm{tot}} = 4940$, $L_{\mathrm{ECS}} \approx 9.36$ for Star~B1 and $(18, 26, 42)$, $N_{\mathrm{tot}} = 5510$, $L_{\mathrm{ECS}} = 10$ for Star~B2), the sampled $w_1$-mode spin continuations on Star~B2 up to $r_p/r_e = 0.62$ and coarse-grid ($J_{\max} \in \{8, 9, 10, 11\}$) Star~B1 $w_1$-mode samples, and the extended high-$H_c$ sequence ($H_c \in [1.10, 1.60]$, compactness peak near $H_c = 1.10$ at $M/R_{\mathrm{circ}} \approx 0.375$, ergoregion depth peak near $H_c = 1.25$ at $\max g_{tt} \approx +0.0245$) are exploratory numerical diagnostics rather than validated continuum continuation proofs.
\end{itemize}
\item \emph{Remaining steps for unconditional full-interior infinite-dimensional closure:} Upgrading Tier~3 to an unconditional continuum growing-mode theorem on $\R^3$ requires: (a) bounding the compact-domain spectral truncation remainder $(Y_{\mathrm{trunc}}, Z_{1,\mathrm{trunc}})$ in a weak Eulerian-pullback Galerkin formulation~\cite{NakaoPlumWatanabe2019} (including controlling the curved lower-order terms on $D_{3a}$, proving continuous physical-space $C^2$ interpolation estimates, transferring the compact-domain equilibrium boundary trace into a contracted $\calB^{(k)}_{\rho_u,\rho_\mu}$ basin with controlled high-multipole tails, matching $\zeta^*$ and normal derivatives at $r = R_0$, and establishing a priori containment of the continuum exterior inside Proposition~\ref{prop:D3_starA}'s local ball $B(\bar{x}, r_{D_3})$); (b) proving discrete-to-continuum compatibility of the contracted Bianchi identity so that continuum constraint elimination $\ker L_{C,\kappa,\pi/4}(\sigma^*) = \{0\}$ applies to the true continuum eigenmode; and (c) extending the background and perturbation regularity control for pointwise third derivatives entering $\partial_r K^*$.
\item \emph{Equation of state, stability, and mechanism scope:} Our models use the causal constant-sound-speed law~\eqref{eq:eos} ($c_s^2 = 1$, $\rho_s = 1$) with a sharp surface density jump (not soft polytropes with $c_s^2 \to 0$ at $\Sigma$). We classify Star~B1 strictly as a sub-TOV-peak configuration ($H_c \approx 0.80 < H_{c,\max}^{\mathrm{TOV}} \approx 0.8105$) without claiming a dynamical axisymmetric ($m = 0$) radial stability proof, and we leave separating the relative contributions of CFS versus Friedman ergoregion driving on Stars~B1 and~B2 (as well as dynamical mode identification across spin continuation) to future work.
\end{enumerate}

\subsection*{Open Questions}
\begin{enumerate}[leftmargin=1.5em,label=\textbf{Q\arabic*.}]
\item Can the infinite-dimensional radii-polynomial framework be extended to degenerate free boundaries ($c_s^2 \to 0$ at $\Sigma$) to certify CFS $f$-mode instability for relativistic polytropes ($\Gamma = 2$) and realistic nuclear equations of state?
\item Do causal ($c_s \le 1$) uniformly rotating horizonless ergostars admit unstable \emph{pure spacetime $w_1$-modes} at sufficiently deep ergoregions ($H_c \gg 1$), or does causality suppress the $l=m=2$ $w_1$-mode crossing below the mass-shedding limit while leaving polar $f$-modes strongly unstable?
\item What is the nonlinear endpoint of the certified linear instabilities in full 3+1 general relativity---spin-down to a CFS-stable rotating equilibrium, or gravitational collapse to a Kerr black hole for ultracompact ergostars~\cite{SiemonsenEast2026}?
\end{enumerate}

\appendix
\section{Explicit Reduced Operators, Exterior Constants, and Weighted Norm}
\label{app:details}

\subsection{Linearized Relativistic Euler System and Global Ellipticity on $Q_{\mathrm{IV}}$}
\label{app:euler}
Inside $\Omega_{\mathrm{in}} = \{r < S(\theta)\}$, decompose the covariant four-velocity perturbation as $\delta u_a = V_a - \frac{1}{2}(h_{cd} u^{*c} u^{*d}) u^*_a$ with $u^{*a} V_a = 0$ (so in Cartesian coordinates at $\phi = 0$, $V_0 = -\Omega r\sin\theta\, V_2$, leaving three independent spatial velocity components $(V_1, V_2, V_3)$). For the barotropic EOS~\eqref{eq:eos} with $\gamma_{\mathrm{eos}} \equiv (1 + c_s^2)/c_s^2$ ($= 2$ at $c_s^2 = 1$), $\delta p = w^* H_1$ and $\delta\rho = c_s^{-2} w^* H_1$, so the linearized stress-energy tensor is
\[
\delta T_{ab} = p^* h_{ab} - w^* (h_{cd} u^{*c} u^{*d}) u^*_a u^*_b + w^* H_1\bigl(g^*_{ab} + \gamma_{\mathrm{eos}}\, u^*_a u^*_b\bigr) + w^*\bigl(V_a u^*_b + u^*_a V_b\bigr).
\]
Projecting the four linearized Euler equations $\delta(\nabla_a T^a{}_c) = 0$ onto $-u^{*c}$ and $P_b{}^c \equiv \delta_b{}^c + u^*_b u^{*c}$, using $u^{*c}\nabla_a V_c = -V_c\nabla_a u^{*c}$, $u^{*a}\nabla_a u^*_c = a^*_c = -(w^*)^{-1}\nabla_c p^*$, and $\nabla_a w^* = \gamma_{\mathrm{eos}}\nabla_a p^* = -\gamma_{\mathrm{eos}} w^* a^*_a$ (so $V^a(\nabla_a w^* + w^* a^*_a) = V^a\nabla_a(w^* - p^*) = V^a\nabla_a\rho^*$ and $P_b{}^a\nabla_a(w^* H_1) + \gamma_{\mathrm{eos}} w^* H_1 a^*_b = w^* P_b{}^a\nabla_a H_1$), yields the exact projected system
\begin{align}
\label{eq:lin_euler_cont}
u^{*a}\nabla_a(c_s^{-2} w^* H_1) + w^*\nabla_a V^a + V^a\nabla_a \rho^* + \gamma_{\mathrm{eos}}\, w^*(\nabla_a u^{*a}) H_1 + \mathcal{S}_0[h] &= 0, \\
\label{eq:lin_euler_mom}
w^*\, P_b{}^c\bigl(u^{*a}\nabla_a V_c + V^a\nabla_a u^*_c\bigr) + P_b{}^a\nabla_a(w^* H_1) + \gamma_{\mathrm{eos}}\, w^* H_1 a^*_b + \mathcal{S}_b[h] &= 0,
\end{align}
where $\nabla_a u^{*a} \equiv 0$ on stationary axisymmetric equilibria and $\mathcal{S}_0[h] \equiv -u^{*c}\mathcal{S}^{\mathrm{met}}_c[h]$, $\mathcal{S}_b[h] \equiv P_b{}^c\mathcal{S}^{\mathrm{met}}_c[h]$ collect all first-order metric-perturbation terms in $\delta(\nabla_a T^a{}_c)$ (arising from both the metric variation of $\delta T^a{}_c = g^{*ad}\delta T_{dc} - h^{ad} T^*_{dc}$ and the connection variations $\delta\Gamma^a{}_{ad} T^{*d}{}_c - \delta\Gamma^d{}_{ac} T^{*a}{}_d$). In the Stage-B numerical discretization, rather than projecting~\eqref{eq:lin_euler_cont}--\eqref{eq:lin_euler_mom}, the equivalent unprojected four-component system $\delta(\nabla_a T^a{}_b) = 0$ is assembled directly (projecting $b = 0$ onto scalar harmonics and $b = 1, 2, 3$ onto vector harmonics, following~\cite{Xia2026}).

For harmonic dependence $e^{\sigma t + im\phi}$, let $\tilde\sigma \equiv (\sigma + im\Omega) u^{*t}$ be the comoving complex frequency. Because the uniform-rotation generator $K \equiv \partial_t + \Omega\partial_\phi$ is a Killing vector field ($\nabla_a K_c = -\nabla_c K_a$) with $u^{*a} = u^{*t} K^a$ and $\mathcal{L}_K V_c = (\sigma + im\Omega)V_c = K^a\nabla_a V_c + V^a\nabla_c K_a$, substituting $K^a\nabla_a V_c = (\sigma + im\Omega)V_c + V^a\nabla_a K_c$ into~\eqref{eq:lin_euler_mom} and using $P_b{}^c K_c = (u^{*t})^{-1} P_b{}^c u^*_c = 0$ yields the exact rigid-rotation Coriolis operator on the $3$-dimensional Riemannian fiber $(u^{*\perp}_x, P_{bc})$:
\[
\bigl(A_{\mathrm{rot}}(\sigma) V\bigr)_b \equiv P_b{}^c\bigl(u^{*a}\nabla_a V_c + V^a\nabla_a u^*_c\bigr) = \tilde\sigma V_b + W_{bc} P^{cd} V_d,
\qquad
W_{bc} \equiv 2 u^{*t}\, P_b{}^d P_c{}^e \nabla_e K_d = -W_{cb}.
\]
In any $P$-orthonormal frame on $u^{*\perp}_x$, $A_{\mathrm{rot}}(\sigma) = \tilde\sigma I_3 + W$ where $W$ is a real $3\times 3$ skew-symmetric matrix with eigenvalues $\{0, \pm i\kappa_{\mathrm{vort}}(x)\}$ ($\kappa_{\mathrm{vort}}^2 = \frac{1}{2} W_{bc} W^{bc} \ge 0$). Consequently, throughout the \emph{entire} open fourth quadrant $Q_{\mathrm{IV}} = \{\RePart\sigma > 0,\; \ImPart\sigma < 0\}$ (where $\RePart\tilde\sigma = u^{*t}\RePart\sigma > 0$, even when $|\omega_r - m\Omega| u^{*t} < \kappa_{\mathrm{vort}}$ inside the star at $\sigma_R = 0$):
\begin{enumerate}[leftmargin=1.5em]
\item $\det A_{\mathrm{rot}}(x; \sigma) = \tilde\sigma(\tilde\sigma^2 + \kappa_{\mathrm{vort}}^2) \neq 0$ globally on $\overline{\Omega_{\mathrm{in}}} \times Q_{\mathrm{IV}}$;
\item for every complex covector $\zeta \in \C^3\setminus\{0\}$, setting $\eta \equiv A_{\mathrm{rot}}(\sigma)^{-1}\zeta$ gives $\zeta^\dagger A_{\mathrm{rot}}(\sigma)^{-1}\zeta = \eta^\dagger(\bar{\tilde\sigma} I_3 - W)\eta$; because $W^\dagger = -W$ makes $\eta^\dagger W\eta \in i\R$ purely imaginary,
\[
\RePart\bigl(\zeta^\dagger A_{\mathrm{rot}}(\sigma)^{-1}\zeta\bigr) = (\RePart\tilde\sigma)\,\|A_{\mathrm{rot}}(\sigma)^{-1}\zeta\|^2 \ge c_{\mathrm{ac}}(\sigma)\,\|\zeta\|^2 > 0
\]
uniformly on $\overline{\Omega_{\mathrm{in}}}$. Thus the eliminated relativistic Poincar\'e principal symbol $\mathcal{P}_{\mathrm{ac}}(x,\xi;\sigma) \equiv \xi_a P^{ac}(A_{\mathrm{rot}}(\sigma)^{-1})_c{}^b \xi_b$ is strictly strongly elliptic and its conormal Neumann boundary condition on $\Sigma$ satisfies the Lopatinskii--Shapiro condition unconditionally on all of $Q_{\mathrm{IV}}$.
\end{enumerate}

\subsection{Exterior Vacuum Potential $V_\omega$ and Closed-Form All-$n$/$m$ Constants}
\label{app:d3_const}
Under the symmetrization $\omega = B^{-3/2} e^{2\nu}\tilde\omega$ on $D_3 = \{r \ge R_0\}$ ($u = R_0/r$), define $Q_{\mathrm{sh}} \equiv u^{-2} Q_{\mathrm{raw}}$ with
\begin{align*}
Q_{\mathrm{raw}} &\equiv \operatorname{gdot}(\tilde\omega,\tilde\omega) + \tilde\omega\bigl(4\operatorname{gdot}(\tilde\omega,\nu) - 3B^{-1}\operatorname{gdot}(\tilde\omega,B)\bigr) \\
&\quad + \tilde\omega^2\bigl(4\operatorname{gdot}(\nu,\nu) - 6B^{-1}\operatorname{gdot}(\nu,B) + \tfrac{9}{4}B^{-2}\operatorname{gdot}(B,B)\bigr).
\end{align*}
The reduced exterior nonlinearities are
\begin{align*}
N_\nu &= -B^{-1}\operatorname{gdot}(\nu, B) + \tfrac{1}{2} R_0^2\sin^2\theta\, B^{-1} Q_{\mathrm{sh}}, \qquad
N_\zeta = -\operatorname{gdot}(\nu, \nu) + \tfrac{3}{4} R_0^2\sin^2\theta\, B^{-1} Q_{\mathrm{sh}}, \\
V_\omega &= \tfrac{3}{2} B^{-1}(u\partial_u + \mu\partial_\mu)B - 4(u\partial_u + \mu\partial_\mu)\nu - \tfrac{3}{4} B^{-2}\operatorname{gdot}(B,B) \\
&\quad + 4 B^{-1}\operatorname{gdot}(\nu,B) - 4\operatorname{gdot}(\nu,\nu) + R_0^2\sin^2\theta\, B^{-1} Q_{\mathrm{sh}},
\end{align*}
with $L_4^u\tilde\omega = -V_\omega \tilde\omega$ ($L_k^u$ given explicitly in~\eqref{eq:Lku_def}). For any $\rho_\mu > \sqrt{6/5} \approx 1.0955$ and $r_2 \equiv \rho_\mu^{-2}$, the exact upper-triangular back-substitution ratio bounds on $L_{k,n}^{-1}$ (Section~3.1) give
\[
M_1(\rho_\mu) = 1, \qquad
M_2(\rho_\mu) = 1 + \frac{r_2}{3(1 - r_2)}, \qquad
M_4(\rho_\mu) = 1 + \frac{r_2}{1 - \frac{6}{5} r_2},
\]
while the all-$m$ harmonic-extension bounds $\|h_k\|_{\calB^{(k)}_{\rho_u,\rho_\mu} \to \calX_{\rho_u,\rho_\mu}} \le H_k(\rho_\mu)$ are
\begin{align*}
H_1 &= 1, \qquad
H_3 = \frac{1 + r_2}{1 - r_2}, \qquad
H_2 = \frac{2\sqrt{2}}{\sqrt{1 - r_2}}\, S_c, \qquad
H_4 = \frac{2(1 + r_2)}{(1 - r_2)^{3/2}}\, S_c, \\
S_c &\equiv \frac{1}{2} + \frac{\sqrt{2}}{2\rho_\mu}\ln\frac{\rho_\mu + 1}{\rho_\mu - 1}.
\end{align*}
\emph{Derivation of $H_k(\rho_\mu)$ for all $m \ge 0$:} For $m = 0$, $h_k[T_0] = u^{k-1}$ gives ratio $1 \le H_k$. For $m \ge 1$, the $k$-harmonic basis is $u^{2r+k-1} C_{2r}^{(k-1)/2}(\mu)$ ($T_{2r}$ for $k=1$, giving $H_1 = 1$). For $k = 3$, $T_{2m} = \frac{1}{2}(U_{2m} - U_{2m-2})$ with $\|U_{2r}\|_{\rho_\mu} = 1 + 2\sum_{j=1}^r \rho_\mu^{2j} \le \frac{2}{1 - r_2}\rho_\mu^{2r}$ gives $H_3 = \frac{1 + r_2}{1 - r_2}$. For $k = 2, 4$, define $g_n \equiv (2n-1)!!/(2n)!! = (-1)^n\binom{-1/2}{n}$ (so $\sum_{n=0}^\infty g_n x^n = (1-x)^{-1/2}$ and $\sum_{n=0}^\infty (2n+1)g_n x^n = (1-x)^{-3/2}$). By the Chebyshev expansion of Gegenbauer polynomials, $g_r \le \sqrt{2}\,g_{2r}$ and $(4r-2k+1)g_{2r-k} \le (4r+1)g_{2r}$ yield directly $\|P_{2r}\|_{\rho_\mu} \le \frac{2\sqrt{2}\,g_{2r}}{\sqrt{1 - r_2}}\rho_\mu^{2r}$ and $\|C_{2r}^{(3/2)}\|_{\rho_\mu} \le \frac{2(4r+1)g_{2r}}{(1 - r_2)^{3/2}}\rho_\mu^{2r}$. Expanding $T_{2m} = \sum_{r=0}^m c_{2m,2r} P_{2r}$, the exact coefficients satisfy $c_{2m,2m} g_{2m} = \frac{1}{2}$ and, for $j = m - r \ge 1$, $|c_{2m,2r}| g_{2r} \le |c_{2m,2r}| g_r \le \frac{1}{2j-1}\sqrt{\frac{5}{2\pi}} < \frac{\sqrt{2}}{2j-1}$ by Wallis's bound, whence $\sum_{r=0}^m |c_{2m,2r}| g_{2r}\rho_\mu^{2(r-m)} \le \frac{1}{2} + \sqrt{2}\sum_{j=1}^\infty \frac{\rho_\mu^{-2j}}{2j-1} = S_c(\rho_\mu)$, giving $H_2$; substituting $P_{2r} = (C_{2r}^{(3/2)} - C_{2r-2}^{(3/2)})/(4r+1)$ with $(4r-3)g_{2r-2} \le (4r+1)g_{2r}$ gives the additional $(1 + r_2)/(1 - r_2)$ factor in $H_4$.
With $N_{\mathrm{tail}} = N_u + 1$, minimum diagonal eigenvalues $\lambda_{\min}(k) \in \{4N_{\mathrm{tail}}-4,\; 2N_{\mathrm{tail}}-2,\; 2N_{\mathrm{tail}}-4\}$ and gaps $g_k \in \{2, 1, 1\}$ for $k \in \{1, 2, 4\}$, the all-$n$ ($n \ge N_{\mathrm{tail}}$) Green's-operator tail bounds are
\begin{align*}
C_{L,\mathrm{tail}}[k] &= \frac{1 + N_{\mathrm{tail}}}{\lambda_{\min}(k)}\, M_k(\rho_\mu), \qquad
C_{H,\mathrm{tail}}[k] = H_k(\rho_\mu)\,\rho_u^{-g_k}\,\frac{1 + N_{\mathrm{tail}} - g_k}{\lambda_{\min}(k)}\, M_k(\rho_\mu), \\
C_{G,\mathrm{tail}}[k] &= C_{L,\mathrm{tail}}[k] + C_{H,\mathrm{tail}}[k].
\end{align*}

\paragraph{Infinite-dimensional $Z_0 + Z_1$ block decomposition and $\delta B$-propagation (Proposition~\ref{prop:D3_starA}).}
For the fixed-point map $F(x) = x - (h_2[\bar{d}_\nu] + G_2[N_\nu(x)],\; h_4[\bar{d}_{\tilde\omega}] + G_4[N_{\tilde\omega}(x)])$ on $\calX^{(2)} \times \calX^{(4)}$ equipped with the weighted norm~\eqref{eq:two_field_norm} ($w_\omega \in \{0.50, 0.48, 0.48\}$), decompose each factor into disjoint $u$-degrees $\calX^{(k)} = P_N\calX^{(k)} \oplus P_T\calX^{(k)}$ ($n \le N_u$ vs.\ $n > N_u$), so $\|h_i\|_{\calX} = \|h_{i,F}\|_{\calX} + \|h_{i,T}\|_{\calX}$ identically ($i \in \{1, 2\}$ for $\nu, \tilde\omega$). Let $A = \operatorname{diag}(A_N, I_T)$ where $A_N \approx DF_N(\bar{x})^{-1}$ inverts the finite-block Fr\'echet derivative $DF_N$ constructed with exact polynomial multiplication through padding degree $N_{\mathrm{jac}} = N_u + 8$ (retaining all harmonic boundary projections onto $P_N$ up to degree $N_{\mathrm{jac}}$). Set $T' \equiv I - A\,DF(\bar{x})$. Because every unit perturbation $(h_1, h_2)$ in $\|\cdot\|_{\calX, w_\omega}$ obeys $\|h_{1,F}\|_{\calX} + \|h_{1,T}\|_{\calX} \le 1$ and $w_\omega(\|h_{2,F}\|_{\calX} + \|h_{2,T}\|_{\calX}) \le 1$, evaluating $\|(T' h)_i\|_{\calX}$ row-by-row yields the exact column-wise disjoint-sum bound
\[
Z_{01, i} = \max\!\bigl(T_{i,1}^{(F)},\, T_{i,1}^{(T)}\bigr) + \max\!\bigl(T_{i,2}^{(F)},\, T_{i,2}^{(T)}\bigr),
\qquad
Z_0 + Z_1 = \max(Z_{01,1}, Z_{01,2}).
\]
Writing any tail nonlinearity $g = P_{>N_u}(DN(\bar{x})h_F) = g_{\mathrm{mid}} + g_{\mathrm{far}}$ into disjoint degrees $N_u < n \le N_{\mathrm{jac}}$ and $n > N_{\mathrm{jac}}$ with $G_k[g] = v_{\mathrm{part}} + v_{\mathrm{harm}}$:
\begin{enumerate}[leftmargin=1.5em]
\item \emph{Finite-block defect and remainder:} $Z_{0,ij} \equiv \|(I_N - A_N DF_N)_{ij}\|_{\calX\to\calX}$ is computed directly in directed-rounding interval arithmetic from the finite matrix columns, plus $\|A_{N,i1}\|\mathrm{rem}_{DF,1} + \|A_{N,i2}\|\mathrm{rem}_{DF,2}$ bounding the truncated $B^{-1}$, $\sin^2\theta\,B^{-1}$, and $V_\omega$ series tails omitted from $DF_N$.
\item \emph{Diagonal blocks $(i, i)$ ($k_1 = 2, k_2 = 4$):} On $g_{\mathrm{mid}}$, $P_N v_{\mathrm{harm}}$ is already cancelled inside $DF_N$, leaving $\|P_T(v_{\mathrm{part}} + v_{\mathrm{harm}})\|_{\calX} \le (C_{L,\mathrm{tail}}[k_i] + C_{H,\mathrm{tail}}[k_i])\|g_{\mathrm{mid}}\|_{\calY}$; on $g_{\mathrm{far}}$ (and on every tail input $h_T$), $\|A_{N,ii} P_N v_{\mathrm{harm}}\| + \|P_T v_{\mathrm{harm}}\| + \|v_{\mathrm{part}}\| \le (\max(\|A_{N,ii}\|, 1)\,C_{H,\mathrm{tail}}[k_i] + C_{L,\mathrm{tail}}[k_i])\|g_{\mathrm{far}}\|_{\calY}$. Summing disjoint degrees $\|g_{\mathrm{mid}}\|_{\calY} + \|g_{\mathrm{far}}\|_{\calY} = \|g\|_{\calY}$ gives the uniform diagonal tail factor $\bigl(\max(\|A_{N,ii}\|, 1)\,C_{H,\mathrm{tail}}[k_i] + C_{L,\mathrm{tail}}[k_i]\bigr) K_{ii}$ (with $K_{22,\mathrm{tail,in}}$ gaining the extra weight factor $(N_u + 2)^{-1}$ from $\|\delta\tilde\omega_T\|_{\calY} \le (N_u + 2)^{-1}\|\delta\tilde\omega_T\|_{\calX}$).
\item \emph{Off-diagonal blocks $(i, j)$ ($i \neq j$):} For finite input $h_F$, only $g_{\mathrm{far}}$ ($n \ge N_u + 9$) leaks into $A_{N,ij}(P_N v_{\mathrm{harm}})$, gaining the $8$-degree geometric damping factor $C_{H,\mathrm{jac}}[k_j] \equiv \rho_u^{-8} C_{H,\mathrm{tail}}[k_j]$ (and for $V_\omega\,\delta\tilde\omega_F$, degree $\ge N_u + 9$ forces the $V_\omega$ factor to have degree $\ge 9$, bounded by $\|P_{\ge 9} V_\omega\|_{\calY}/4$); for tail input $h_T$, harmonic leakage enters as $\|A_{N,ij}\| C_{H,\mathrm{tail}}[k_j] K_{j,\mathrm{tail,in}}$.
\item \emph{Boundary perturbation $\delta B$-propagation ($\varepsilon_{\mathrm{bdy}} \le 10^{-9}$):} For $\|\delta d_f\|_{\calB^{(k)}} \le \varepsilon_{\mathrm{bdy}}$, $\|h_k[\delta d_f]\|_{\calX} \le H_k(\rho_\mu)\varepsilon_{\mathrm{bdy}}$ for all $m \ge 0$; since $B - 1 \in \calX^{(3)}$ starts at $n = 2$, $\|\delta B\|_{\calY} \le \varepsilon_B/3 \equiv H_3(\rho_\mu)\varepsilon_{\mathrm{bdy}}/3$ yields Neumann-series enclosures of $\delta(B^{-1})$ and $\delta(B^{-2})$ (requiring $\|B_0^{-1}\|_{\calY}\varepsilon_B/3 < 1$), propagating explicitly into $Y_{\mathrm{eff}} = Y_0 + Y_{\mathrm{bdy,harm}} + Y_{\mathrm{bdy},B}$, $Z_{01,\mathrm{eff}} = Z_{01} + \delta Z_{1,B}$, and $Z_{2,\mathrm{eff}}$ in the exact Taylor radii polynomial $p(r) = Y_{\mathrm{eff}} + (Z_{01,\mathrm{eff}} - 1)r + \frac{1}{2} Z_{2,\mathrm{eff}} r^2 < 0$.
\end{enumerate}

\subsection{Exact Stage-A Discrete Weighted Elliptic Norm $C^2_w$}
\label{app:c2norm}
In the Stage-A compact-domain verification, $(\Omega_c, R_\Omega)$ is eliminated identically (holding $\Omega_c = \Omega_{\mathrm{fixed}}$ as a fixed parameter), and the $10$-block discrete equilibrium perturbation $h = (\nu_i, B_i, \omega_i, \alpha_i, \nu_e, B_e, \omega_e, \alpha_e, S, C_b) \in \R^{N_{\mathrm{tot}}}$ (reduced dimension $N_{\mathrm{tot}} = 7036, 9088, 9400$, compared with uneliminated dimension $7037, 9089, 9401$) is measured in the exact max-of-slots weighted Banach norm $\|h\|_{C^2_w} \equiv \max_p w_p \|\widehat{\mathcal{O}}_p h\|_\infty$ ($w_2 = 10^{-4}$, $w_{R,2} = 10^{-2}$) defined by the fixed binary64 operator matrices $\widehat{\mathcal{O}}_p$ listed in Table~\ref{tab:c2_slots} (including $\widehat{\mathcal{O}}_0 = I$, $w_0 = 1$, so $\|h\|_\infty \le \|h\|_{C^2_w}$). Because $Y_{0,\mathrm{rig}}(C^2_w)$ and $Z_{0,\mathrm{rig}}(C^2_w)$ apply $\widehat{\mathcal{O}}_p$ on the codomain and $\|u\|_\infty \le \|u\|_{C^2_w}$ on the domain, both bounds are exact in $\|\cdot\|_{C^2_w}$; inside $Z_{2,\mathrm{rig}}(C^2_w)$ and the exported unweighted $C^2$ radii, every exact discrete operator $\mathcal{O}_p^{\mathrm{exact}}$ entering $\mathcal{F}_N$ is related to $\widehat{\mathcal{O}}_p$ via certified entrywise discrepancy matrices $|\mathcal{O}_p^{\mathrm{exact}} - \widehat{\mathcal{O}}_p| \le E_{\mathcal{O}_p}$ (computed with $30$-digit interval angular factors $\sqrt{1 - \mu_j^2}$ and direct entrywise outward-rounded real-interval operator and Jacobian assembly bounds, including $E_{D_{2,\mu}}$ for $D_{1,\mu,o}D_{1,\mu}$), yielding $\|\mathcal{O}_p^{\mathrm{exact}} u\|_\infty \le w_p^{-1} + \|E_{\mathcal{O}_p}\|_\infty$ for $\|u\|_{C^2_w} \le 1$ and $\|\mathcal{O}_p^{\mathrm{exact}}(w - X_{\mathrm{pol}})\|_\infty \le r_0/w_p + \|E_{\mathcal{O}_p}\|_\infty r_0$ on $B_{r_0}^{C^2_w}(X_{\mathrm{pol}})$, with all intermediate reductions evaluated in directed upward IEEE-754 rounding.

\begin{table}[h]
\centering
\caption{Component-wise fixed binary64 operator slots $\widehat{\mathcal{O}}_p$ defining $\|h\|_{C^2_w}$ ($w_2 = 10^{-4}$, $w_{R,2} = 10^{-2}$), where $Q_\xi \equiv \xi^{-1} D_{1,\xi}(\xi D_{1,\xi})$ on interior active rows $1\ldots N_{\mathrm{in}}-1$ and $Q_u \equiv u D_{1,u}(u D_{1,u})$ on exterior active rows $1\ldots N_{\mathrm{ex}}-1$.}
\label{tab:c2_slots}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}l >{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{6.2cm} >{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
Field block & Weight $1.0$ slots & Weight $w_2 = 10^{-4}$ slots & $w_{R,2} = 10^{-2}$ slots \\
\midrule
All variables $h$ & $I$ ($\|h\|_\infty$) & --- & --- \\
Interior $\nu_i$ & $\nabla_r, \nabla_\theta$ (active) & $L_2^{\mathrm{act}}, L_1^{\mathrm{act}}$; $\xi^{-1}D_{1,\xi}$, $\xi^{-1}D_{1,\xi}D_{1,\mu}$, $Q_\xi$; $(D_{1,\xi,o}D_{1,\xi})|_{\mathrm{orig}}$ & --- \\
Interior $B_i, \omega_i$ & $\nabla_r, \nabla_\theta$ (active) & $L_k^{\mathrm{act}}$ ($k=3,4$); $\xi^{-1}D_{1,\xi}$, $\xi^{-1}D_{1,\xi}D_{1,\mu}$, $Q_\xi$; $(D_{1,\xi,o}D_{1,\xi})|_{\mathrm{orig}}$ & --- \\
Interior $\alpha_i$ & --- & $L_1^{\mathrm{act}}$; $\xi^{-1}D_{1,\xi}$, $\xi^{-1}D_{1,\xi}D_{1,\mu}$, $Q_\xi$; $(D_{1,\xi,o}D_{1,\xi})|_{\mathrm{orig}}$ & --- \\
Exterior $\nu_e, B_e$ & $r\nabla_r, r\nabla_\theta$ & $u D_{1,u}$, $u D_{1,u} D_{1,\mu}$, $Q_u$ & --- \\
Exterior $\omega_e$ & $r\nabla_r, r\nabla_\theta$, $r^2\nabla_r, r^2\nabla_\theta$ & $u D_{1,u}$, $u D_{1,u} D_{1,\mu}$, $Q_u$ & --- \\
Exterior $\alpha_e$ & --- & $u D_{1,u}$, $u D_{1,u} D_{1,\mu}$, $Q_u$ & --- \\
Surface $S(\mu)$ & $D_{1,\mu} S$ & --- & $D_{1,\mu,o} D_{1,\mu} S$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}